\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\PassOptionsToPackage{hyphens}{url}
\usepackage[a4paper,hmargin=0.82in,top=0.82in,bottom=0.80in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\usepackage[nameinlink,noabbrev,capitalise]{cleveref}

\newcommand{\PublicRepoURL}{\url{https://github.com/jameskurz-personal/half-integral-tsp}}
\newcommand{\ZenodoDOI}{\url{https://doi.org/10.5281/zenodo.25729512}}
\newcommand{\ZenodoVTwoDOI}{\url{https://doi.org/10.5281/zenodo.25736459}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{finitelemma}[theorem]{Finite Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\crefname{finitelemma}{Finite Lemma}{Finite Lemmas}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{appendix}{Appendix}{Appendices}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\SEP}{\mathrm{SEP}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\side}{\operatorname{side}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\cyc}{\operatorname{cyc}}
\newcommand{\TT}{\mathsf T}
\newcommand{\ZZ}{\mathsf Z}
\newcommand{\KK}{\mathcal K}
\newcommand{\RR}{\mathcal R}
\newcommand{\MM}{\mathcal M}
\newcommand{\FF}{\mathcal F}
\newcommand{\PP}{\mathcal P}
\newcommand{\third}{\tfrac13}
\newcommand{\twothirds}{\tfrac23}
\newcommand{\pr}[2]{\{#1\mid #2\}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\bx}{\mathbin{\square}}
\newcommand{\src}[1]{\textsf{#1}}
\newcommand{\clp}{\pi_{\mathrm{cl}}}
\newcommand{\Gpl}{G_{\mathrm{plane}}}

\setlist{itemsep=0pt,topsep=2pt,parsep=1pt}

\AtBeginDocument{\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}}
\allowdisplaybreaks
\title{\bfseries Half-Integral Points of the Subtour Polytope:\\
 Rounding, Nested Minimum Cuts,\\ and the Four-Thirds Conjecture}
\author{James Kurz\\[2pt]
 {\normalsize Independent Researcher}\\
 {\normalsize\texttt{james.kurz@gmail.com}\quad ORCID: \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}}}
\date{\textbf{Version 2}\quad 28 December 2026\\[3pt]
\small Version 2\quad\texttt{hexagon:2612.10617v2}\quad
\href{https://doi.org/10.5281/zenodo.25736459}{10.5281/zenodo.25736459}\\[2pt]
\small Version 1\quad\texttt{hexagon:2612.10617v1}\quad
\href{https://doi.org/10.5281/zenodo.25729513}{10.5281/zenodo.25729513}}
\hypersetup{pdfauthor={James Kurz},
 pdftitle={Half-Integral Points of the Subtour Polytope: Rounding, Nested Minimum Cuts, and the Four-Thirds Conjecture}}

\begin{document}
\maketitle
\thispagestyle{plain}
\begin{abstract}
For every half-integral point $x$ of the subtour polytope and every rational metric $c$, we give a randomized polynomial-time algorithm that returns a tour of expected cost at most $1.457122\,c\cdot x$. It samples an even edge set from two interlaced $2$-factors and then connects the components. The factor improves to $1.440180$ if every piece with at least six vertices that remains after splitting along nontrivial minimum cuts is bipartite.

At the conjectured factor $4/3$, the main question is how to join local tour distributions across nested minimum cuts. We give a sufficient condition, property $\PP$, on the simple quartic pieces, or atoms, of the cut hierarchy. An exact census verifies it through order $17$, including all $82{,}698{,}184$ atoms of order $17$. Thus every half-integral counterexample to the four-thirds conjecture contains an atom on at least $18$ vertices. At every odd order from $5$ onward, some atom requires doubled edges in this construction.

The condition also holds for infinite classes. They include the atoms of cyclic connectivity $\lambda\ge14$, the atoms on at least $22$ vertices of bicyclic connectivity $\kappa\ge20$, and the Coxeter quotients $W(K_4)\bmod 2k$, $k\ge1$, of cyclic connectivity $12$. \Cref{thm:M} gives the full list. We prove the four-thirds bound for rings of pentagons or hexagons and for certain mixed polygon rings. For mixtures of short polygons we construct perfect matchings that avoid saturating a laminar family of four-edge cuts.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The problem}
For $n\ge3$ let $\SEP(n)$ be the set of $x\ge0$ on the edges of $K_n$ with $x(\delta(v))=2$ for every vertex $v$ and $x(\delta(S))\ge2$ for every nonempty proper vertex set $S$. Minimizing $c\cdot x$ over $\SEP(n)$ is the subtour, or Held--Karp, relaxation of the symmetric traveling salesman problem. The \emph{four-thirds conjecture} says that for every metric $c$ the best tour costs at most $\frac43$ times this minimum. We say that a point $x\in\SEP(n)$ has \emph{gap at most $\rho$} if for every metric $c$ some Hamilton cycle costs at most $\rho\,c\cdot x$.

This paper is about \emph{half-integral} points, those with $2x$ integral. Schalekamp, Williamson and van Zuylen conjectured that they contain the worst case of the relaxation~\cite{SWvZ}. The conjecture asserts that the half-integral supremum equals the unrestricted supremum. Half-integral points have a clean combinatorial form. If we take $2x_e$ parallel copies of each edge $e$, we get a loopless $4$-regular $4$-edge-connected multigraph $G_x$, and every such multigraph on at least three vertices arises in this way. The bound $\frac43$ for $x$ says that there is a random connected spanning even multigraph in which every edge copy of $G_x$ has expected multiplicity at most $\frac23$ (\cref{lem:tourlaw}).

A cut of $G_x$ is \emph{nontrivial} if both shores have at least two vertices. An \emph{atom} is a simple $4$-regular $4$-edge-connected graph without nontrivial $4$-edge cuts; since all cuts are even, its nontrivial cuts have at least six edges. The smallest atoms are $K_5$ and the octahedron. Splitting $G_x$ along nontrivial $4$-edge cuts, as long as there are any, leaves doubled triangles and atoms, and the atoms do not depend on the choice and order of the cuts (\cref{lem:splitorder}).

Our first result rounds every half-integral point. The next two results give the conjectured factor for two kinds of structure, one defined by minimum cuts and the other by the cycles of half-edges. The general four-thirds conjecture remains open.

\subsection{Rounding every half-integral point}
\begin{theorem}\label{thm:main-round}
Let $x\in\SEP(n)$ be half-integral and let $c$ be a rational metric.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a distribution on tours with expected cost at most $\rho\,c\cdot x$, where
\[\rho=\frac{2968086}{2036951}<1.457122 ,\]
that can be sampled exactly in expected polynomial time. There is also a randomized algorithm, with polynomial running time in the worst case, that returns a tour of expected cost at most $\rho\,c\cdot x$.
\item If every atom with at least six vertices in a decomposition of $G_x$ along nontrivial $4$-edge cuts is bipartite, both statements hold with $\rho=\frac{17972}{12479}<1.440180$.
\end{enumerate}
In particular $x$ has gap at most $\rho$.
\end{theorem}

The bounds compare the tour with the given point $x$. They bound the ratio to the optimum of the relaxation whenever $x$ is optimal. The guarantee concerns the expected cost and not every single outcome. The proof uses certified finite computations: a polynomial inequality in six variables and a table of cyclic words. A shorter chain of certificates gives the factor $\frac{7374}{5059}<1.457601$ in (a).

Christofides' algorithm gives $\frac32$. For half-integral points there has been a line of work since 2020. Klein and Taziki prove an expected factor of $1.49776$ when the supplied half-integral solution is LP-optimal~\cite{KleinTaziki}, and preprints claim $\frac{143}{96}\approx1.48958$ in expected polynomial time~\cite{WuPengA}. The step here comes from a different random object. We sample a random \emph{even} edge set, taken from a red/blue decomposition into two $2$-factors, and then connect its components.

The cycles of the two $2$-factors meet so that their intersection graph has no $3$-edge cut. Two edges at a common vertex can then disagree with probability $\frac8{13}$ instead of $\frac12$, and two disjoint edges with probability at least $\frac{24}{169}$. The cost of the connecting edges is read off the rank of a random compression of a projection matrix. The state at a vertex is independent of the auxiliary words in the construction, so the law can be sampled exactly while moving down the minimum-cut hierarchy.

\subsection{Nested minimum cuts}
Call a cut $\delta(S)$ \emph{cyclic} if both shores contain a cycle, and \emph{bicyclic} if both shores induce connected graphs with at least two independent cycles. Let $\lambda(H)$ and $\kappa(H)$ be the minimum size of a cyclic and of a bicyclic cut of $H$, or $\infty$ if there is none. A triangle or a square makes $\lambda$ small but alone need not witness a bicyclic cut.

Two vertex sets $S,T$ \emph{cross} if $S\cap T$, $S\setminus T$, $T\setminus S$ and the complement of $S\cup T$ are all nonempty, and two cuts cross if their shores do. Choose a root $r$ and represent every $4$-edge cut of $G_x$ by its shore that avoids $r$. The shores of the $4$-edge cuts that are crossed by no other $4$-edge cut form a laminar family, the \emph{minimum-cut hierarchy}~\cite[Definitions~3--6 and Fact~4]{JKW}. Contracting the children of a set in this family and its complement gives a \emph{quotient}, which is a doubled cycle or an atom (\cref{sec:interface}).

\begin{theorem}[Four-thirds for nested pieces]\label{thm:M}
Let $x\in\SEP(n)$ be half-integral. Suppose that for some root every quotient in the minimum-cut hierarchy of $G_x$ is a doubled cycle or an atom $H$ with at least one of the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $H$ has at most $17$ vertices.
\item $H$ is the line graph of a simple graph.
\item $H$ is a Cayley graph of a finite abelian group.
\item $\lambda(H)\ge14$; or $\lambda(H)\ge12$ and $H$ has at most $51$ vertices; or $H$ is edge-transitive with $\lambda(H)\ge12$ and admits a perfect matching whose complement is $3$-edge-connected. This includes $W(K_4)\bmod 2k$ for every $k\ge1$.
\item $\kappa(H)\ge20$ and $H$ has at least $22$ vertices; or $H$ has no two hexagons sharing an edge and satisfies one of: $H$ is bipartite with $\kappa(H)\ge16$; $H$ is $4$-edge-colorable with $\lambda(H)\ge12$ and $\kappa(H)\ge14$; or $\lambda(H)\ge12$, $\kappa(H)\ge18$, and no $6$-cycle shares an edge with a $7$-cycle.
\item $H$ is a certified chain: it is joined by $6$-sums, blob to blob in a chain, from the $1{,}670$ nodes described in \cref{sec:finite}.
\item $H$ is Robertson's graph, the incidence graph of $\mathrm{PG}(2,3)$, or the $300$-vertex antipodal quotient of the $120$-cell.
\end{enumerate}
Then $x$ has gap at most $\frac43$. Pieces of different kinds may be mixed and nested to any depth.
\end{theorem}
Items (i), (vi), (vii), the Coxeter family in \cref{thm:tower} and the bounded-order case of (iv) use finite computations. Item (i) covers $91{,}182{,}184$ atoms. The proof for $\lambda\ge14$ uses a separate check of $567$ laws on $K_5$.

The theorem rests on a property $\PP$ of a single atom, which asks, for each specified root demand, for laws whose states avoid an arbitrary prescribed pairing of the four edges at each nonroot vertex. If all atoms have this property, laws for the pieces can be glued without any further compatibility condition. We know no atom without property $\PP$. Every counterexample to the bound $\frac43$ contains, for every root, an atom outside these classes.

\begin{corollary}[Anatomy of a counterexample]\label{cor:universal}
Let $x$ be a half-integral point that does not have gap at most $\frac43$. Then for every root the minimum-cut hierarchy of $G_x$ contains an atom $H$ with all of the following properties: $H$ has at least $18$ vertices; $\lambda(H)\le12$, and either $\lambda(H)\le10$ or $H$ has at least $52$ vertices; $\kappa(H)\le18$ if $H$ has at least $22$ vertices; $H$ contains an induced claw; $H$ is neither a Cayley graph of an abelian group nor a certified chain.
\end{corollary}
This holds for every counterexample, not only for a smallest one.

\subsection{Short half-cycles, rings and networks}
Suppose now that all positive entries of $x$ are $\frac12$ or $1$ and that the edges of value $\frac12$ form disjoint cycles, called \emph{polygons}. The unit edges form \emph{unit paths} between them. Without half-edges the point is a Hamilton cycle. When polygons are present, even the case of bipartite cubic support with unit paths of length one is as hard as the general half-integral problem by \cref{thm:A}.

\begin{theorem}[Polygons]\label{thm:main-poly}
Such a point $x\in\SEP(n)$ has gap at most $\frac43$ in each of the following cases, for all lengths of the unit paths.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The polygons are triangles, squares and at most two pentagons; or triangles and at most three pentagons without a $2$-corner cut separating two pentagons from one; or triangles, squares and at most three pentagons (or triangles and at most four pentagons) whose truncation $J$ has no $2$-corner cut (or only $(3,0)$ $2$-corner cuts) and laminar nontrivial $4$-corner cuts.
\item $x$ arises from a point as in the first case of \textup{(a)} by inserting, any number of times, a pair of polygons of equal size $z\in\{3,4,5,6\}$ into a unit path: one vertex of each polygon is attached to the path, and the other vertices of the two polygons are joined by unit paths according to any bijection.
\item The polygons are all pentagons, or all hexagons, and at least three of them form a ring: unit paths join only neighboring polygons, with at least one path between any two neighbors.
\item There are at least three polygons, of sizes $3,4,5,6$ in any mixture, and they form a ring in which between one and three paths join any two neighbors.
\item The support arises from a connected $4$-regular multigraph by replacing every vertex with a pair of polygons of equal size $z\in\{3,4,5,6\}$, where $z$ may vary, a single hexagon with an opposite chord, or an admissible mixed $C_4+C_6$ module (\cref{thm:hex-modules}), where loops of the multigraph are allowed and counted twice.
\item The support arises from any connected $3$-edge-colorable cubic multigraph $H$ by replacing each vertex with a single hexagon, each edge with a planar $2$-corner seam, and subdividing each edge in series with any nonnegative number of squares (\cref{thm:class1-c4c6}); in particular, every bridgeless planar cubic graph qualifies.
\end{enumerate}
In \textup{(a)} and \textup{(b)} a tour of cost at most $\frac43\,c\cdot x$ is found in deterministic polynomial time for every rational metric $c$; in \textup{(b)} the history of the insertions need not be supplied. In \textup{(f)} an explicit $3$-row good law is constructed in linear time given a $3$-edge-coloring of $H$, without search.
\end{theorem}
In (c) and (d) the cyclic order in which the paths to the two neighbors leave a polygon and the wiring between neighbors are arbitrary. Parts (b) to (e) are computer-assisted; parts (a) and (f) are proved completely by hand. In (a) the bound itself is due to Roberts~\cite{Roberts} for most mixtures with at most two pentagons; \cref{sec:prior} gives details.

\subsection{Where the methods stop}
\begin{theorem}[Sharp obstructions]\label{thm:main-limits}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For odd $k\ge5$ there are a ring of $k$ hexagons and nonnegative prices on the support for which every rule that doubles the unit paths according to a perfect matching of the natural truncation, a star for each hexagon, costs at least $2-\frac2k$ times $c\cdot x$. For $k=3$ this value is $\frac43$.
\item There is an atom on $8$ vertices with two disjoint edges that have the same color in every decomposition into a red and a blue $2$-factor, and that lie on a common cycle whenever the intersection graph has no $3$-edge cut. Give a pair of disjoint edges the score $\frac8{13}$, $\frac5{13}$ or $\frac{24}{169}$ if the two edges have different colors, lie on different cycles of one color, or lie on a common cycle. Mixing over decompositions whose intersection graph has no $3$-edge cut cannot raise the guarantee $\frac{24}{169}$ of this three-value score, which is the one behind \cref{thm:main-round}\textup{(a)}, for all atoms.
\item The count of components behind \cref{thm:M}\textup{(iv)}, which uses only the marginals of a law, is valid at the ideal rate for $\lambda\ge12$ and fails for the $300$-vertex antipodal $120$-cell quotient ($\lambda=10$). Yet that quotient itself has property $\PP$.
\item For packings of edge sets with connected complement, inclusion probabilities at least $\frac13$ on every copy imply the bound $\frac43$, and no larger common probability can be guaranteed: for prisms whose rungs are paths of $L$ doubled edges the best common marginal is exactly $\frac{L+3}{3(L+2)}$. For a fixed Eulerian orientation the directed analogue first fails on a simple graph of order $16$. An atom requiring doubling in property $\PP$ exists at every odd order $n\ge5$.
\item There is a point with nine squares for which two natural packing strengthenings of \cref{lem:trilaw} fail.
\end{enumerate}
\end{theorem}
None of these is a counterexample to the bound $\frac43$. The proofs are in \cref{sec:star,sec:limits}.

\subsection{Earlier and concurrent work}\label{sec:prior}
\Cref{tab:compare} lists the bounds that we know of as of 28 December 2026.

\begin{table}[ht]
\centering\footnotesize\renewcommand{\arraystretch}{1.12}
\caption{Bounds for half-integral points. Preprints and Lean libraries are listed as claims; we have not verified them.}\label{tab:compare}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}p{2.75cm}>{\raggedright\arraybackslash}p{5.4cm}>{\raggedright\arraybackslash}p{2.6cm}@{}}
\toprule
Source & Factor & Scope & Status\\\midrule
Karlin, Klein, Oveis Gharan~\cite{KKO20} & $1.49993$ & all half-integral & refereed\\
Gupta et al.~\cite{GuptaEtAl} & $1.4983$ & all half-integral & refereed, disputed$^{\,1}$\\
Klein, Taziki~\cite{KleinTaziki} & $1.49776$ & all half-integral, $x$ optimal & refereed\\
Kurz~\cite{KurzGeneral} & $\frac{1145}{768}\approx1.49089$ & all half-integral & preprint\\
Wu, Peng~\cite{WuPengA} & $\frac{143}{96}\approx1.48958$ & all half-integral, expected time & preprint\\
\textbf{\Cref{thm:main-round}(a)} & $\mathbf{<1.457122}$ & all half-integral & this paper\\
\midrule
Klein, Taziki~\cite{KleinTaziki} & $1.4671$ & no nontrivial minimum cut, $x$ optimal$^{\,2}$ & arXiv version\\
Kurz~\cite{KurzHalf} & $\frac{187}{128}\approx1.46094$ & no nontrivial minimum cut & preprint\\
Wu, Peng~\cite{WuPengA} & $\frac{5841}{4000}=1.46025$ & no nontrivial minimum cut & preprint\\
Wu, Peng~\cite{WuPengA} & $\frac{13}9\approx1.44444$ & the same, bipartite & preprint\\
\textbf{\Cref{thm:main-round}(b)} & $\mathbf{<1.440180}$ & each atom of order at least six is bipartite & this paper\\
\midrule
Boyd, Carr~\cite{BoydCarr} & $\frac43$ & half-triangles & refereed\\
Boyd, Seb\H{o}~\cite{BoydSebo} & $\frac{10}7\approx1.42857$ & square points & refereed\\
Roberts~\cite{Roberts} & $\frac43$ & squares, triangles, at most one pentagon; triangles and two pentagons; further families & Lean library\\
\textbf{\Cref{thm:main-poly}} & $\mathbf{\frac43}$ & short half-cycles, rings, networks & this paper\\
\midrule
Jin, Klein, Williamson~\cite{JKW} & $\frac43$ & all quotients doubled cycles & refereed\\
51mns~\cite{Mixed51} & $\frac43$ & doubled cycles and $K_5$ & preprint\\
Wu, Peng~\cite{WuPengB} & $\frac43$ & doubled cycles, order at most $7$, $K_{4,4}$ & preprint\\
Roberts~\cite{Roberts} & $\frac43-\frac2{3n}$ & quotients with two suitable Hamilton decompositions; other families & Lean library\\
\textbf{\Cref{thm:M}} & $\mathbf{\frac43}$ & doubled cycles and classes (i)--(vii) & this paper\\
\bottomrule
\end{tabular}

\smallskip
\parbox{15.6cm}{\footnotesize $^1$\,The proceedings version of~\cite{KleinTaziki} reports a small issue in the proof of~\cite{GuptaEtAl} and says that a repair appears to give $1.4990$. $^2$\,For even $n$; for odd $n$ there is an additional term $O(1/n)$.}
\end{table}

\paragraph{The library of Roberts.} We compared the statements below with Raymond Roberts' Lean~4 repository~\cite{Roberts} at its 28 December 2026 head, \texttt{7f369886} (18:28 UTC). We read the sources without compiling them. In particular, \src{RemovableCycles/README.md} reports a fractional cover of quartic graphs of minimum cut four by cycles with connected complement. Each edge has weight one and each distinct pair has joint weight at most $1/3$. These weights need not sum to one over cycles, so the result does not give the deletion probabilities in \cref{sec:prism}.
\begin{itemize}
\item \emph{Polygons.} \src{SquareFourThirds.lean} reports a proof of $\frac43$ for all square points (19 December), and \src{MixedFourThirds.lean} one for mixtures of triangles and squares (the same day), later extended to one pentagon and to triangles with two pentagons. There are also results on pentagon and hexagon expansions and on rings in which the paths between neighbors occupy intervals. New here are the case of triangles, at least two squares and exactly two pentagons, a deterministic polynomial-time algorithm, rings and networks with arbitrary interleaving and wiring, and the insertion of pairs of other sizes than five.
\item \emph{Nested cuts.} \src{RootDivisions.md} reports a nested theorem for atoms that have, at the root, two Hamilton decompositions dividing the four edges in different ways. We checked by a computer search with a single program that all atoms on at most $12$ vertices and Robertson's graph satisfy this, and his results also cover some cubic line graphs. For these atoms the bound itself follows from his work. New here are property $\PP$, which needs neither a Hamilton decomposition nor bipartiteness, the free mixing of all classes in \cref{thm:M}, and \cref{cor:universal}.
\item \emph{Degree cuts.} \src{DegreeCuts.md} reports that the interface suggested in~\cite{JKW} fails at $K_5$, and \src{UniformBound.lean} reports a reduction of the half-integral problem to bipartite $4$-regular supports. We return to these in \cref{sec:jkw,sec:bip}.
\end{itemize}

\paragraph{Subgraphs without doubled edges.} The companion paper \emph{Below Three-Halves for Half-Integral Weighted 2-Edge-Connected Spanning Subgraphs} (Kurz, 2026; DOI~\href{https://doi.org/10.5281/zenodo.25736458}{10.5281/zenodo.25736458}) rounds half-integral points to $2$-edge-connected spanning subgraphs that use each edge at most once.

\paragraph{Further related work.} Haddadan and Newman~\cite{HaddadanNewmanESA,HaddadanNewman} glue convex combinations of tours across $3$-edge cuts. Jin, Klein and Williamson show, separately, that the maximum entropy algorithm has factor $\frac{10}7$ on half-integral cycle-cut instances~\cite{JKWmaxent}. A single atom that has a Hamilton cycle has gap at most $\frac43$ by a short averaging argument~\cite{BoydSebo,HaddadanNewman}. For a random $4$-regular graph the ratio tends to $1$, because such a graph decomposes into two Hamilton cycles with high probability~\cite{KimWormald}. The content of \cref{thm:M} is that its pieces can be nested. Cook, Hougardy and Petrich~\cite{CookHP} computed the gap for all half-integral extreme points on at most $18$ vertices and found no value above $\frac43$. Their result concerns the order of $x$, whereas \cref{thm:M}(i) concerns the order of each piece. Villa, Vercesi, Barta and Mastrolilli~\cite{Villa} prove $\frac43$, half-integral or not, when some optimal solution has at most $n+6$ positive entries.

\subsection{Tour laws and conventions}\label{sec:conventions}
A \emph{tour} on a connected multigraph $G$ is an assignment of multiplicities in $\{0,1,2\}$ to the edge copies such that the resulting multigraph is connected, spanning and has all degrees even. A \emph{tour law} is a probability distribution on tours, and the \emph{load} of an edge copy is its expected multiplicity.

\begin{lemma}\label{lem:tourlaw}
Let $x\in\SEP(n)$ and let $G$ be a connected graph on the vertex set $\{1,\dots,n\}$ whose edge set is the support of $x$. Then $x$ has gap at most $\rho$ if and only if $G$ has a tour law with load at most $\rho x_e$ on every edge $e$. For half-integral $x$ this says that $G_x$ has a tour law with load at most $\rho/2$ on every edge copy.
\end{lemma}
\begin{proof}
Suppose such a law exists and let $c$ be a metric. Some tour in the support costs at most $\rho\,c\cdot x$. An Eulerian closed walk through it can be shortcut to a Hamilton cycle of no larger cost.

Conversely let $c\ge0$ be any price vector on $E(G)$, and let $\bar c$ be the shortest-path metric it induces on $\{1,\dots,n\}$ (if some distances are $0$, add $\epsilon$ to every off-diagonal distance and pass to the limit over the finite set of tours). A Hamilton cycle with $\bar c$-cost at most $\rho\,\bar c\cdot x\le\rho\,c\cdot x$ expands along shortest paths to a connected spanning even multigraph in $G$ of the same $c$-cost. Reducing multiplicities above $2$ by $2$ keeps parity and connectivity and does not increase the cost. So for every $c\ge0$ some tour $z$ has $c\cdot z\le\rho\,c\cdot x$. If $\rho x$ were not in the convex set $\conv\{\text{tours}\}+\R^{E}_{\ge0}$, a separating functional would be nonnegative and would contradict this. Splitting each edge symmetrically over its copies gives the last statement.
\end{proof}
We use the last argument repeatedly: if for every nonnegative price vector some outcome of a finite family is cheap enough, then one distribution on the family satisfies all bounds on the means at once. We refer to it as \emph{separation}.

A \emph{Finite Lemma} relies on exact checks listed in \cref{sec:verify}. For words and rings of unbounded length we also give a tail bound and an induction, respectively. The shorter rounding proof uses just the $238$ cones of \cref{rem:short} and the word table of \cref{lem:cyclewords2}. \Cref{sec:round,sec:conn,sec:poly} can be read independently.

\subsection*{Changes since Version 1}
Every theorem of Version~1 is retained, and both rounding factors are smaller.

\emph{Rounding.} The general factor drops from $1.457248$ to $1.457122$ and the bipartite factor from $1.440358$ to $1.440180$. The new proof of \cref{thm:uniform} keeps a covariance term at each vertex that Version~1 discarded. Two programs without common code check the resulting inequality. The sampler and the shorter proof of the factor $\frac{7374}{5059}$ are unchanged.

\emph{Nested cuts.} The census now reaches order $17$, so the lower bound on the largest atom in a counterexample rises from $17$ to $18$. At cyclic connectivity $12$ the bound $\frac43$ holds through order $51$. We add a matching criterion for edge-transitive atoms, its application to all even moduli in the Coxeter family, three classes with no adjacent hexagons, and the antipodal quotient of the $120$-cell. \Cref{prop:triangle} shows that no family of port laws that is symmetric in the four edges closes under a doubled triangle or a longer odd doubled cycle, although a single uniform law closes under every even one. A tree packing off the root gives the uniform demand in the second interface.

\emph{Polygons.} We add matchings that avoid laminar four-edge cuts and the resulting cases with three or four pentagons. The network results now include hexagons on edge-colored cubic graphs, opposite chords and mixed square--hexagon modules. \Cref{app:modules} collects the route, boundary and module tables.

\emph{Obstructions and verification.} We show that forbidding doubled edges fails at every odd order, and we report an exact census without doubling for orders $8$ through $14$. \Cref{sec:oriented} treats fixed orientations. \Cref{tab:finite} lists the new certificates and their second checks.

\section{Rounding every half-integral point}\label{sec:round}

This section proves \cref{thm:main-round}. A spanning tree with a parity correction pays for parity after the fact. We proceed in the opposite order: we first draw a random \emph{even} edge set $X$, which has no parity to repair, and then join its components by doubled edges. The connecting edges are cheap if $X$ has few components on every quotient of the graph, and this happens when two edges at a vertex are more likely to disagree in $X$ than independent fair coins would be. \Cref{sec:criterion} says how much disagreement is needed. \Cref{sec:colorings,sec:links} construct a law with a bias towards disagreement. \Cref{sec:rank} bounds the number of components for the uniform law, and \cref{sec:closure} mixes the two laws. \Cref{sec:sampler} shows how to sample the mixture exactly when the state at one vertex is prescribed, which is what the recursion along $4$-edge cuts in \cref{sec:assembly} requires.

\subsection{What the even set must satisfy}\label{sec:criterion}
An edge set is \emph{even} if it has even degree at every vertex, and its \emph{state} at a vertex $v$ is the set of its edges at $v$. In a $4$-regular graph a state is empty, full, or one of six pairs. Two edges \emph{disagree} in $X$ if exactly one of them belongs to $X$. For a graph with a chosen root we call the edges at the root \emph{ports} and all other edges \emph{inner}.

Fix $z\in(\frac12,\frac47]$ and put
\begin{equation}\label{eq:params}
a=\frac z4,\qquad o=\frac12-3a,\qquad\beta=\frac{1-z}4,\qquad\rho=2-z .
\end{equation}
The \emph{star law} with parameter $z$ gives probability $a$ to each of the six pairs and $o$ to each of the empty and the full state. Under it every edge is in the state with probability $\frac12$, and any two edges disagree with probability $4a=z$. Note that $\frac12+2\beta=\frac\rho2$.

\begin{lemma}[Rooted cost criterion]\label{lem:rooted}
Let $H$ be a connected graph with a root $r$ such that $H-r$ is connected, and let $X$ be a random even set. For a partition $P$ of $V(H)\setminus r$ let $m_P$ be the number of inner edges between different parts, and $c_P(X)$ the number of components after contracting the parts, using the inner edges of $X$. If
\begin{equation}\label{eq:rooted}
\E[c_P(X)-1]\le\beta\,m_P\qquad\text{for all }P,
\end{equation}
then for all inner prices $w\ge0$ a cheapest set $D$ of inner edges that connects $V(H)\setminus r$ together with the inner edges of $X$ has expected price at most $\beta\,w(E(H-r))$. If also every edge is in $X$ with probability $\frac12$, then using $X$ once and $D$ twice costs in expectation at most $\frac\rho2$ times the total inner price.
\end{lemma}
\begin{proof}
For a threshold $t$ let $P(t)$ be the partition into components of the inner edges of price at most $t$. Kruskal's algorithm, started from $X$, buys exactly $c_{P(t)}(X)-1$ edges of price above $t$. So the expected price of $D$ is
\[\int_0^\infty\E[c_{P(t)}(X)-1]\,dt\ \le\ \beta\int_0^\infty m_{P(t)}\,dt\ \le\ \beta\sum_ew_e,\]
because an edge between different parts of $P(t)$ has price above $t$. The last claim follows from $\frac12+2\beta=\frac\rho2$.
\end{proof}
Call the set of inner edges of $X$ the inner restriction of $X$. The set $D$ is a minimum spanning tree of the graph obtained from $H-r$ by contracting the components of this inner restriction, so it is computed directly. The lemma bounds the expected \emph{total} price of a connector chosen for the given prices; the expected load of a single edge may be larger than $\frac\rho2$.

\subsection{Two-factors whose cycles intersect robustly}\label{sec:colorings}
The biased law comes from a decomposition of the graph into two $2$-factors. If we walk along a cycle of such a $2$-factor and change the status of the edges at most vertices, neighboring edges disagree often. The two cycles through a vertex must then change at the same time, and this is possible with high probability only if no small set of vertices ties the cycles together.

Let $H$ be an atom. For an even set $Y$ call a vertex \emph{mixed} if it has degree $2$ in $Y$. We call a nonconstant $Y$, that is $\emptyset\ne Y\ne E(H)$, \emph{critical} if it has exactly three mixed vertices.

\begin{lemma}\label{lem:critical}
A nonconstant even set has at least three mixed vertices. If $Y$ is critical with mixed set $S$, then up to complement either $H-S$ is connected and $Y$ is a triangle on $S$, or $H-S$ has exactly two components, each vertex of $S$ sends two edges to each of them, $S$ is independent, and $Y$ consists of all edges meeting one component. Every separating set of three vertices is of the second form.
\end{lemma}
\begin{proof}
Deleting one or two vertices leaves $H$ connected: a component would have at least two vertices by simplicity, hence at least six edges to the deleted vertices, and two components need $12>8$. All edges meeting $V(H)\setminus S$ in one component of $H-S$ have the same status in $Y$. With $|S|\le2$ this forces $Y$ to be constant, including a possible edge inside $S$. Let $|S|=3$. If $H-S$ is connected, up to complement $Y$ consists of edges inside $S$, and degree $2$ at each vertex of $S$ gives the triangle. If $H-S$ is disconnected, the twelve edge ends at $S$ are exhausted by two components with six edges each, and $S$ is independent. Moving a vertex of $S$ that sends $s$ edges to one component into that component gives a cut of size $6-s+(4-s)=10-2s\ge6$, so $s\le2$, for both components.
\end{proof}

A \emph{coloring} is a partition of $E(H)$ into a red and a blue $2$-factor. Its \emph{intersection graph} $\Gamma$ has the monochromatic cycles as vertices and, for each $v\in V(H)$, an edge joining the red and the blue cycle through $v$. It is a connected bipartite multigraph with $|V(H)|$ edges. A cut of $\Gamma$ with $j$ edges corresponds to a union of monochromatic cycles that is an even set with $j$ mixed vertices. By \cref{lem:critical}, $\Gamma$ has no cut with one or two edges, and its $3$-edge cuts are the critical sets that \emph{agree} with the coloring, meaning that at each mixed vertex the two edges of $Y$ have the same color.

\begin{theorem}\label{thm:coloring}
Every atom has a coloring whose intersection graph has no $3$-edge cut, and it can be found in polynomial time.
\end{theorem}
A monochromatic cycle of length $m$ is a vertex of degree $m$ in $\Gamma$. So with such a coloring $\Gamma$ has no cut with one, two or three edges, and all monochromatic cycles have length at least $4$; in particular length $3$ does not occur.

We prove a rooted statement by induction. Let $T_0$ be a triangle of $H$ and $v_0\in T_0$. We say that a coloring \emph{respects} $(T_0,v_0)$ if $T_0$ is not monochromatic, its two edges at $v_0$ have the same color, and no critical set that is constant on $E(T_0)$ agrees with the coloring.

\begin{proposition}\label{prop:coloring}
Every atom has a coloring with which no critical set agrees, and for every triangle $T_0$ and $v_0\in T_0$ a coloring that respects $(T_0,v_0)$.
\end{proposition}

\Cref{thm:coloring} is the first statement. The proof is an induction in \cref{app:coloring}. An atom with a separating set of three vertices is split into two smaller atoms, each with a new triangle on this set, and the prescribed vertex $v_0$ makes the two colorings fit together. In the remaining atoms the critical sets are triangles and their complements, so one only has to avoid monochromatic triangles. This is done by choosing one pivot vertex in each isolated triangle with the help of a perfect matching, splitting the other vertices of the triangle, and alternating colors along Eulerian circuits.

\subsection{Even sets with prescribed marginals}\label{sec:links}
Given a coloring as in \cref{thm:coloring}, we prescribe the probability with which every single edge is chosen, and also the probability with which the status changes at every vertex. The marginals along a cycle are themselves random: two edges with different marginals must sometimes disagree, whatever their joint law is, and this gives disagreement even for edges that do not touch.

\begin{lemma}\label{lem:evenpoly}
Let $K$ be a connected loopless multigraph. The convex hull of its even edge sets is the set of all $y\in[0,1]^{E(K)}$ with
\begin{equation}\label{eq:evenpoly}
\sum_{e\in A}(1-y_e)+\sum_{e\in D\setminus A}y_e\ \ge1\qquad\text{for every cut }D\text{ and every }A\subseteq D\text{ with }|A|\text{ odd.}
\end{equation}
For a rational point $y$ of this polytope, a convex combination of at most $|E(K)|+1$ even sets with rational weights that equals $y$ in \emph{every} coordinate can be found in time polynomial in the encoding length of $y$.
\end{lemma}
\begin{proof}
Even sets satisfy~\eqref{eq:evenpoly} by parity. Conversely, let prices $c$ be given, let $N$ be the set of edges of negative price and $T$ the set of vertices of odd degree in $N$. The map $Z\mapsto Z\,\triangle\,N$ takes even sets to $T$-joins and changes the price from $c$ to $|c|$ up to the constant $c(N)$. If $y$ satisfies~\eqref{eq:evenpoly}, replace $y_e$ by $1-y_e$ on $N$. By the inequality with $A=D\cap N$ the new vector has value at least $1$ on every cut that separates $T$ oddly, so by the theorem of Edmonds and Johnson~\cite{EdmondsJohnson} it dominates a convex combination of $T$-joins. Hence the minimum price over the polytope is attained at an even set, and it is found by a minimum-weight $T$-join computation.

To separate, first check that $0\le y\le1$. Then orient every edge $e$ arbitrarily and subdivide it, giving the first half capacity $y_e$ and the second half capacity $1-y_e$. Let $T$ be the set of vertices of odd degree in the graph of all second halves. A cut that separates $T$ oddly contains an odd number of second halves. If its capacity is less than $1$, it contains at most one half of every edge, so it corresponds to a violated inequality~\eqref{eq:evenpoly}, where $A$ is the set of edges cut in their second half. Conversely every violated inequality arises in this way. So separation is a minimum odd cut computation, which Padberg and Rao~\cite{PadbergRao} solve in polynomial time. (Minimum odd cuts of $K$ itself with the capacities $y$ would not test the marked inequalities.) With separation and optimization available, the algorithmic form of Carath\'eodory's theorem of Gr\"otschel, Lov\'asz and Schrijver~\cite[Theorem~6.5.11]{GLS} gives the decomposition. Its weights form a basic solution of a system with $0,1$ columns and right side $(1,y)$, so by Cramer's rule and Hadamard's inequality they have polynomial length.
\end{proof}

\paragraph{The split graph.} Let $H$ be an atom on $h$ vertices with the coloring of \cref{thm:coloring} and intersection graph $\Gamma$. Split each vertex $v$ of $H$ into a red and a blue copy joined by a new edge, the \emph{link} of $v$, and attach the red edges to the red copies and the blue edges to the blue copies. The result $\widetilde H$ is cubic, with $2h$ cycle edges and $h$ links. Contracting all links gives $H$, and contracting all monochromatic cycles gives $\Gamma$. An even set of $H$ lifts to a unique even set of $\widetilde H$, which contains the link of $v$ if and only if the two red edges at $v$ disagree; then the two blue edges disagree as well. Conversely even sets of $\widetilde H$ project to even sets of $H$.

\begin{lemma}\label{lem:prescribe}
Give every link the marginal $\frac45$. On every monochromatic cycle whose length is not $5$ choose numbers $\chi_i\in\{-1,0,1\}$ for its edges, in cyclic order, with $|\chi_i+\chi_{i+1}|\le1$, and give the $i$-th edge the marginal $\frac12+\frac{\chi_i}5$. On cycles of length $5$ use the marginal $\frac12$. For every simultaneous choice there is a random even set of $\widetilde H$ with these marginals.
\end{lemma}
\begin{proof}
Write $p$ for the vector of marginals. We check~\eqref{eq:evenpoly} for every cut $D$ of $\widetilde H$ and every $A\subseteq D$ of odd size. Each cycle edge contributes at least $\frac3{10}$, and each link $\frac15$ or $\frac45$. A cut contains an even number of edges of every monochromatic cycle.
\begin{itemize}
\item \emph{No cycle edge.} Then $D$ is a cut of $\Gamma$. If $|D|$ is odd it is at least $5$, and the sum is at least $5\cdot\frac15$. If $|D|$ is even, $A$ and $D\setminus A$ are nonempty, and the sum is at least $\frac15+\frac45$.
\item \emph{At least four cycle edges.} The sum is at least $\frac{12}{10}$.
\item \emph{Two cycle edges and at least two links.} The sum is at least $\frac6{10}+\frac25$.
\item \emph{Two cycle edges and no link.} This would be a $2$-edge cut of $H$, which does not exist.
\item \emph{Two cycle edges $e,f$ and the link of $v$.} Take the symmetric difference of $D$ with the three edges at the red copy of $v$. The link cancels, so $\{e,f\}\,\triangle\,\{r_1,r_2\}$ is a cut of $H$, where $r_1,r_2$ are the red edges at $v$. It has $0$, $2$ or $4$ edges. If it is empty, $\{e,f\}$ is the red pair at $v$. Two edges are impossible. A $4$-edge cut of an atom is a star, and since $H$ is simple $r_1$ and $r_2$ meet only in $v$, so the star is $\delta(v)$ and $\{e,f\}$ is the blue pair at $v$. So $e,f$ are consecutive on one cycle, and the four conditions reduce to $\frac45\le p_e+p_f\le\frac65$ and $|p_e-p_f|\le\frac45$. The first says $|\chi_e+\chi_f|\le1$, and the second holds since $|p_e-p_f|\le\frac25$.\qedhere
\end{itemize}
\end{proof}

The proof uses no condition that couples words on different cycles, so the words can be chosen independently. The next lemma supplies them.
\begin{finitelemma}[Cycle words]\label{lem:cyclewords2}
For every $n\ge4$, $n\ne5$, there is a random word $\chi\in\{-1,0,1\}^n$ with $|\chi_i+\chi_{i+1}|\le1$ cyclically and
\[
\E|\chi_i-\chi_j|\ge\tfrac{12}{13}\qquad\text{for all }i,j\text{ whose cyclic distance is at least }2\text{ and different from }3 .
\]
\end{finitelemma}
\begin{proof}
\emph{Lengths up to $54$.} For each $n$ the certificate lists words with positive rational weights, cleared to integers for the check. For $n=4$ and $6\le n\le20$ they are the entries \src{skip3.mix} of \src{cycles.json}, and for $21\le n\le54$ those of \src{bridge.json}. The files use the digits $0,1,2$; subtract $1$ from each digit. (Length $5$ is excluded here; \cref{thm:bal} uses the zero word for it.) Choose a word according to the weights and rotate it uniformly. The conditions are checked directly, over all rotations. The minimum $\frac{12}{13}$ is attained for $n=13$, with the words $(-1,0,-1,1,-1,0,1,-1,1,0,1,-1,1)$ and $(-1,0,-1,1,0,-1,1,-1,0,1,-1,0,1)$ of weights $1$ and $2$. This is best possible for $n=13$: with $D_d=\sum_i|\chi_i-\chi_{i+d}|$, enumeration of the $94{,}641$ admissible labeled words gives $\max(D_2+D_5+2D_6)=48$. By averaging, for every random word one of the required expected values is at most $\frac{48}{4\cdot13}=\frac{12}{13}$.

\emph{Lengths $n\ge55$.} Consider a Markov chain on the $24$ states $(i,j,b)$ with $0\le i\le4$, $0\le j<\min(3,5-i)$, $b\in\{0,1\}$, whose output is $0$ if $i=0$ and $(-1)^b$ otherwise. From a state with $i>0$ it moves to $(i-1,j,b')$, where $b'\ne b$ if and only if $i>1$. From $(0,j,b)$ it chooses a pair $(\ell,f)$ and moves to $(\ell,\min(2,4-\ell),b+f\bmod2)$. The probabilities of $(\ell,f)=(1,0),(1,1),(2,0),\dots,(4,1)$, in this order, are the entries of row $j$ of
\[
\frac1{10^4}\begin{pmatrix}
0&0&0&0&856&7962&1182&0\\
0&0&2448&2124&984&3630&634&180\\
0&0&0&5354&2668&1235&0&743
\end{pmatrix}.
\]
The rows sum to $1$. Every zero is followed by a run of at most four nonzero outputs with alternating signs, and the adjacency condition holds. Let $\Pi$ be the transition matrix. There is no closed state sequence of length $5$, for instance, but for $55\le n<220$ one computes $\tr(\Pi^n)>0$, and for larger $n$ this holds because all $24$ column minima of $\Pi^{110}$ are positive. Choose a closed state sequence of length $n$ with probability proportional to the product of its transition probabilities and let $\chi$ be its output. With $o_a$ the output of state $a$, summing over the two arcs between the positions gives
\[
\E|\chi_i-\chi_{i+d}|=\frac{\sum_{a,a'}|o_a-o_{a'}|\,(\Pi^d)_{aa'}(\Pi^{n-d})_{a'a}}{\tr(\Pi^n)} .
\]
For $55\le n<220$ and all required $d$ this is evaluated exactly and exceeds $\frac{12}{13}$. For larger $n$ let $l_{a}$ and $u_{a}$ be the smallest and the largest entry of $\Pi^{110}$ in column $a$. All entries in column $a$ of later powers lie in $[l_a,u_a]$, because multiplication by a stochastic matrix from the left averages rows. For $n\ge220$ and $d\le\frac n2$ the exponent $n-d$ is at least $110$. So the denominator is at most $\sum_au_a$, the second factor in the numerator is at least $l_a$, and the first factor is computed exactly for $d<110$ and bounded by $l_{a'}$ for $d\ge110$. The resulting $108$ inequalities hold.
\end{proof}

\begin{theorem}[Biased even sets]\label{thm:bal}
Every atom $H$ has a random even set $L$, invariant in law under complement, in which any two edges at a common vertex disagree with probability exactly $\frac8{13}$ and any two disjoint edges with probability at least $\frac{24}{169}$.
\end{theorem}
\begin{proof}
\emph{Construction.} For every monochromatic cycle draw a word from \cref{lem:cyclewords2}, independently of the others, with the zero word on cycles of length $5$. Given the tuple $w$ of all words, let $\nu_w$ be the convex combination of even sets of $\widetilde H$ that a fixed deterministic version of \cref{lem:evenpoly} returns for the marginals of \cref{lem:prescribe}, and draw $Z$ from $\nu_w$. Then complement $Z$ on each monochromatic cycle with probability $\frac12$, independently for all cycles; this changes no link and keeps the set even. Let $L'$ be the projection to $H$. Finally let $L$ be $L'$ with probability $\frac{10}{13}$, and the set of all red edges or of all blue edges with probability $\frac3{26}$ each.

\emph{Edges with a common end.} In $L'$ two edges of equal color at $v$ disagree if and only if the link of $v$ is chosen, that is with probability $\frac45$, and two edges of different color lie on different cycles and disagree with probability $\frac12$. In $L$ the probabilities are $\frac{10}{13}\cdot\frac45=\frac8{13}$ and $\frac3{13}+\frac{10}{13}\cdot\frac12=\frac8{13}$.

\emph{Disjoint edges on a common cycle.} Two edges of a monochromatic cycle are disjoint in $H$ exactly when they are not consecutive on the cycle, because every vertex lies on one red and one blue cycle. Condition on the words. Two bits with means $p,p'$ differ with probability at least $|p-p'|$, so edges at cyclic distance at least $2$ and different from $3$ disagree with probability at least $\frac15\cdot\frac{12}{13}=\frac{12}{65}$ after averaging over the word. Suppose that three links separate the two edges along one arc of the cycle. All three are chosen with probability at least $1-3\cdot\frac15=\frac25$, and then the two edges disagree by parity. This settles distance $3$, and also length $5$, where two nonconsecutive edges are separated by three links on one side. So the probability in $L$ is at least $\frac{10}{13}\cdot\frac{12}{65}=\frac{24}{169}$.

\emph{Edges on different cycles} disagree in $L'$ with probability $\frac12$, and in $L$ with probability at least $\frac{10}{13}\cdot\frac12=\frac5{13}$.
\end{proof}
Nothing is assumed about $\nu_w$ beyond its marginals, and no independence of the links is used.

\subsection{A rank bound for uniform even sets}\label{sec:rank}
Let $X$ now be a uniformly random even set. On a quotient of the graph the number of components of $X$ is governed by the rank of a random set of edges. We compare this rank with the rank of a random principal compression of a projection matrix, whose moments can be computed because the signs of $X$ are almost independent.

Let $H$ be an atom, $r$ a root, $P$ a partition of $V(H)\setminus r$ with $k+1\ge2$ parts, $t$ of them with at least two vertices, and $m_P=2k+b$. Adding up the cuts of the parts gives $2m_P+4\ge4(k+1)+2t$, so $b\ge t$. The same count for coarser partitions and the theorem of Tutte and Nash-Williams give two edge-disjoint spanning trees of the quotient $(V(H)\setminus r)/P$. Let $F$ be the union of two such trees, so $|F|=2k$. For $S=X\cap F$ let
\[\ell(X)=\rk(S)+\rk(F\setminus S)-k,\]
where $\rk$ is the rank in the graphic matroid of the quotient. If the law of $X$ is invariant under complement, then
\begin{equation}\label{eq:deficit}
\E[c_P(X)-1]\le k-\E\rk(S)=\tfrac12\bigl(k-\E\,\ell(X)\bigr).
\end{equation}

\paragraph{Balanced projections.} Let $B_F$ be the reduced incidence matrix of $F$. For a scaling $y\in\R^F$ let $K_F(y)$ be the orthogonal projection onto the row space of $B_F\operatorname{diag}(e^{y_i/2})$. The function $\log\det(B_F\operatorname{diag}(e^{y_i})B_F^T)-\frac12\sum y_i$ is convex, bounded below because $F$ contains two disjoint trees, and has gradient $K_F(y)_{ii}-\frac12$ and bounded second derivatives. Along a minimizing sequence the gradient tends to $0$, so a subsequence of the projections converges to a projection $K_F$ of rank $k$ with diagonal $\frac12$. The matrix $\Theta=I-2K_F$ is a symmetric orthogonal matrix with zero diagonal. Put $\theta_{ij}=\Theta_{ij}^2$, so $\sum_j\theta_{ij}=1$.

Write $K_F=UU^T$ with $U^TU=I_k$, and let $U_S$ consist of the rows of $U$ in $S\subseteq F$. At a finite scaling the rank of the rows in $S$ is the graphic rank of $S$, and minors that vanish along the sequence vanish in the limit, so $\rk(U_S)\le\rk(S)$. The matrices $U_S^TU_S$ and $U_{F\setminus S}^TU_{F\setminus S}=I_k-U_S^TU_S$ have their eigenvalues in $[0,1]$. An eigenvalue of the first one in $(0,1)$ is counted in both ranks, and any other one in exactly one of them. Hence
\[\rk(S)+\rk(F\setminus S)\ \ge\ \rk(U_S)+\rk(U_{F\setminus S})=k+\Lambda,\]
where $\Lambda$ is the number of eigenvalues of $U_S^TU_S$ in $(0,1)$. Let $K_S=K_F[S,S]=U_SU_S^T$ and $V=4(K_S-K_S^2)$. Since $K_S$ has the same nonzero eigenvalues as $U_S^TU_S$, the eigenvalues of $V$ lie in $[0,1]$, exactly $\Lambda$ of them are positive, and
\begin{equation}\label{eq:Lambda}
\ell(X)\ge\Lambda=\#\{\text{positive eigenvalues of }V\},\qquad\tr V=\sum_{i\in S,\,j\notin S}\theta_{ij}.
\end{equation}
Let $D_*$ be the sum of $\theta_{ij}$ over ordered pairs of edges of $F$ that have no common end in $H$. The total over all ordered pairs is $2k$.

\begin{lemma}[First trace]\label{lem:trace}
If incident edges of $H$ disagree with probability $\zeta$ under $X$ and disjoint edges with probability at least $\frac{1-\eta}2$, then
\[\E\,\ell(X)\ge\zeta k-\tfrac14(2\zeta-1+\eta)D_* .\]
\end{lemma}
\begin{proof}
By~\eqref{eq:Lambda}, $\ell\ge\tr V$, and each unordered pair contributes $\theta_{ij}$ times its probability of disagreement: $\E\tr V\ge\frac12\bigl[(2k-D_*)\zeta+D_*\frac{1-\eta}2\bigr]$.
\end{proof}

For the uniform even set all pairs disagree with probability $\frac12$, and this gives only $\E\ell\ge\frac k2$. The next theorem recovers part of the loss.

\begin{theorem}\label{thm:uniform}
Let $C=\frac{4479}{2000}$. For the uniform random even set, $\E\,\ell(X)\ge\frac k2+\frac C{16}(D_*+2-2t)$.
\end{theorem}

\begin{proof}
\emph{Moments of the uniform law.} The product of the signs $(-1)^{\ind[e\in X]}$ over a set of edges has mean $1$ if the set is a cut and $0$ otherwise. So any three bits are independent, and four are independent unless they form a $4$-edge cut, that is, a star $\delta(v)$, in which case their sum is even.

\emph{Fourth moment.} Write $\Theta$ in block form with respect to $S$ and $F\setminus S$, with diagonal block $\Theta_S$ and off-diagonal block $\Theta'$. Then $\Theta'\Theta'^T=V$ and $\Theta_S^2=I-V$. Let $\Sigma$ be the diagonal matrix with entries $1$ on $S$ and $-1$ on $F\setminus S$. Both $\Sigma$ and $\Theta\Sigma\Theta$ are symmetric and orthogonal. Since $\Theta^2=I$, the off-diagonal block of $\Theta\Sigma\Theta$ is $2\Theta_S\Theta'$, and block multiplication gives
\[\bigl\|[\Sigma,\Theta\Sigma\Theta]\bigr\|_F^2=8\,\|2\Theta_S\Theta'\|_F^2=32\tr(V-V^2)=2\bigl(2k-\tr((\Sigma\Theta)^4)\bigr).\]
Expand the last trace in the signs of $\Sigma$. As $\Theta$ has zero diagonal, only the closed walks $i,j,i,j$ on two indices and the walks through the four distinct edges of a star survive averaging. This gives $16\,\E\tr(V-V^2)=W^+$, where
\[W^+=2k-\sum_{i,j}\theta_{ij}^2-\sum_vP_v,\]
the last sum is over vertices $v$ with $\delta(v)\subseteq F$, and $P_v$ is the sum of $\Theta_{ij}\Theta_{jl}\Theta_{lm}\Theta_{mi}$ over the $24$ orderings of $\delta(v)$.

\emph{A variational bound for the rank.} Let $G_0=\Lambda-\tr V-\tr(V-V^2)=\sum_{\nu>0}(1-\nu)^2$, summed over the positive eigenvalues $\nu$ of $V$. For every real matrix $T$ of the shape of $\Theta'$,
\begin{equation}\label{eq:var}
G_0\ge2\langle\Theta_S^2\Theta',T\rangle-\|T\|^2+\|\Theta_ST\|^2 .
\end{equation}
In an eigenbasis of $V$ the row of $\Theta'$ with eigenvalue $\nu$ has squared norm $\nu$, and the right side contributes $2(1-\nu)\langle\Theta'_\nu,T_\nu\rangle-\nu\|T_\nu\|^2\le(1-\nu)^2$ if $\nu>0$ and at most $0$ if $\nu=0$.

\emph{Conditioning on two bits.} For $i\ne j$ put
\[g_{ij}=\Theta_{ij}(1-\theta_{ij})-\sum\Theta_{ia}\Theta_{ab}\Theta_{bj},\]
summed over ordered pairs $(a,b)$ such that $\{i,a,b,j\}$ is a star contained in $F$; there is at most one such star. We claim
\begin{equation}\label{eq:cond}
\E\bigl[(\Theta_S^2\Theta')_{ij}\,\big|\,i\in S,\ j\notin S\bigr]=\tfrac14g_{ij}.
\end{equation}
The entry is $\sum_{a,b\in S}\Theta_{ia}\Theta_{ab}\Theta_{bj}$. Terms with $b=i$ contribute $\frac12\Theta_{ij}(1-\theta_{ij})$. The sum of all products with $i,a,b,j$ distinct is $-\Theta_{ij}(1-\theta_{ij})$, by $\Theta^3=\Theta$ and removing the terms $a=j$ and $b=i$. Each such term has $a,b\in S$ with conditional probability $\frac14$, except that in a star exactly one of $a,b$ is in $S$, so the probability is $0$. This proves~\eqref{eq:cond}.

\emph{Recovering the variance.} Apply~\eqref{eq:var} with $T_{aj}=t_{aj}$ deterministic. Given $i\in S$, $j\notin S$, the entry $(\Theta_ST)_{ij}$ is the sum of the terms $\Theta_{ia}t_{aj}\ind[a\in S]$. Their indicators have variance $\frac14$ and are uncorrelated, except that $\ind[a\in S]$ and $\ind[b\in S]$ are complementary when $\{i,j,a,b\}$ is a star contained in $F$. For such a pair we keep the $2\times2$ covariance block, which contributes $\frac14(\Theta_{ia}t_{aj}-\Theta_{ib}t_{bj})^2$ to the conditional variance. If only one of $a,b$ lies in $F$, the same formula with the missing term $0$ gives the individual square. We drop the squared mean. If $a,j$ share an end $v$, let $x_a=\sum_{i\in\delta(v)\cap F}\theta_{ai}$ and $q_{aj}=\frac14(1-x_a)$; this counts the $i$ outside $\delta(v)$. If $a,j$ are disjoint, let $q_{aj}=\frac14(1-\theta_{aj})$; this counts every $i\ne j$, since no star contains both $a$ and $j$. Each event $i\in S$, $j\notin S$ has probability $\frac14$. Multiplying~\eqref{eq:var} by $16$ and taking expectations gives
\begin{equation}\label{eq:G0}
16\,\E G_0\ge\sum_{a\ne j}\bigl(2g_{aj}t_{aj}-4(1-q_{aj})t_{aj}^2\bigr)+\sum_v\sum_{i\ne j\in\delta(v)\cap F}\bigl(\Theta_{ia}t_{aj}-\Theta_{ib}t_{bj}\bigr)^2,
\end{equation}
where $a,b$ are the two other edges of $\delta(v)$, with missing terms $0$. No square is charged twice, because two edges of the simple graph $H$ share at most one end. Choose $t_{aj}=\frac{g_{aj}}{4(1-q_{aj})}$ on disjoint pairs and $t_{aj}=\frac3{10}g_{aj}$, the optimal value at $q=\frac16$, on incident pairs. Each disjoint pair contributes $\frac{g_{aj}^2}{4(1-q_{aj})}=\frac{\theta_{aj}(1-\theta_{aj})^2}{3+\theta_{aj}}$, each incident pair $\frac{33-9x_a}{100}g_{aj}^2$, and each star square $\frac9{100}(\Theta_{ia}g_{aj}-\Theta_{ib}g_{bj})^2$. Since $\E\tr V=\frac k2$, we have $16(\E\Lambda-\frac k2)\ge W^++16\,\E G_0$.

\emph{Allocation to stars.} We distribute $W^++16\,\E G_0$ to the parts of $P$ that consist of a single vertex. Let $a_0=\frac{91}{100}$, $b_0=\frac{1191}{500}$, and
\[W(x)=x(1-x),\qquad H(x)=W(x)\bigl[1+(1-2x)(a_0+b_0W(x))\bigr] .\]
Then $H\ge0$ on $[0,1]$. For $x\le\frac12$ this is clear. For $x=1-t$ with $0\le t\le\frac12$ the term subtracted from $1$ in the bracket is $(1-2t)(a_0+b_0t-b_0t^2)\le a_0+(b_0-2a_0)t-2b_0t^2<1$, because $(b_0-2a_0)^2=\frac{78961}{250000}<\frac{10719}{6250}=8b_0(1-a_0)$.

Fix an edge $i\in F$ and let $A,A'$ be the sums of $\theta_{ij}$ over the edges $j$ that share its first, respectively second, end, $s=A+A'$ and $d=1-s$. In $2k-\sum\theta_{ij}^2$ the edge $i$ accounts for the products of neighbors in different groups, at least $1-A^2-A'^2-d^2$. For every disjoint $j$ we have $\theta_{ij}\le d$, and $\frac{(1-u)^2}{3+u}$ decreases on $[0,1]$, so the disjoint pairs in~\eqref{eq:G0} contribute at least $\frac{d(1-d)^2}{3+d}=\frac{ds^2}{4-s}$. These cover $H(A)+H(A')$:
\begin{equation}\label{eq:row}
1-A^2-A'^2-d^2+\frac{ds^2}{4-s}-H(A)-H(A')\ge0 .
\end{equation}
To see this, put $\nu=A-A'$ and let $s,d>0$; the boundary cases follow by continuity. For fixed $s$, the left side is an even polynomial of degree $4$ in $\nu$ whose $\nu^4$-coefficient is $-\frac58b_0(1-s)<0$, so it is concave as a quadratic function of $\nu^2$ and attains its minimum at $\nu=0$ ($A=A'=x=\frac s2$) or $\nu=s$ ($A'=0$). At $\nu=0$, cancelling the positive factor $2x(1-2x)(1-x)$ reduces~\eqref{eq:row} to $a_0+b_0W(x)\le\frac1{(1-x)(1-x/2)}$ for $x\in(0,\frac12)$. Since $\frac1{(1-x)(1-x/2)}\ge1+\frac32x+\frac74x^2$ on $[0,\frac12]$ and $(b_0-\frac32)^2<4(1-a_0)(b_0+\frac74)$, this holds. At $\nu=s$, cancelling $s(1-s)$ reduces~\eqref{eq:row} to $(1-2s)(a_0+b_0W(s))\le\frac1{1-s/4}$, which is immediate for $s\ge\frac12$, and for $s<\frac12$ follows from the first bound at $x=s$ together with $(1-2s)(1-\frac s4)\le(1-s)(1-\frac s2)$.

What remains at a single vertex $v$ are the products $\theta_{ij}\theta_{jl}$ with \emph{distinct} $i,j,l\in\delta(v)$, minus $P_v$, the incident terms and star squares of~\eqref{eq:G0} for $\delta(v)$, and the credits $H$. All of these depend only on the $4\times4$ matrix $\Theta[\delta(v)\cap F]$, padded by zeros. Terms at vertices inside larger parts are discarded; they are nonnegative, because $P_v$ is at most the corresponding sum of products $\theta_{ij}\theta_{jl}$ by the arithmetic-geometric mean inequality.

\emph{Reduction to positive degrees.} Let $\{v\}$ be a part of $P$ and call the edges in $\delta(v)\cap F$ \emph{retained}. Orient them away from $v$, changing the signs of the corresponding rows and columns of $\Theta$ together. This changes no term above. Let $M=-\Theta[\delta(v)\cap F]$, so $M_{ii}=0$ and $g_{ij}=-b_{ij}$, whence $\Theta_{ia}g_{aj}-\Theta_{ib}g_{bj}=M_{ia}b_{aj}-M_{ib}b_{bj}$. At a finite scaling the off-diagonal entries of the projection on these edges are positive multiples of voltage drops away from $v$, for a unit current that enters at $v$ and leaves at a neighbor. By the maximum principle for the weighted Laplacian the voltage is largest at $v$. So in the limit $M\ge0$ entrywise. Normalize the row of $v$ in the scaled incidence matrix, or the negative sum of the other rows if $v$ is the vertex whose row was deleted. This is a nonnegative unit vector in the row space, supported on the retained edges. Pass to a further subsequence along which it converges to a vector $e\ge0$ of norm one. Then $K_Fe=e$, hence $Me=e$.

The vector $e$ may have zeros. Let $I=\{i:e_i>0\}$ and $w_{ij}=M_{ij}e_ie_j$ for $i,j\in I$. Then $d_i:=\sum_{j\in I}w_{ij}=e_i^2$, so $M_{ij}=w_{ij}/\sqrt{d_id_j}$ on $I$. For $i\notin I$ the equation $0=\sum_jM_{ij}e_j$ gives $M_{ij}=0$ for all $j\in I$. Since $M_{ii}=0$, $|I|\ge2$, and the block of $M$ outside $I$ has size at most two. Setting this block to zero drops only nonnegative terms from the inequality below, once $C\sum_ix_i$ has been moved to its left side: every product that meets both $I$ and its complement contains a zero entry, also inside the star squares, so no term inside $I$ changes. Finally attach each slot outside $I$ to one fixed slot of $I$ by a weight $\epsilon>0$. All degrees are then positive, and as $\epsilon\to0$ the normalized matrix tends to $M$ on $I$, padded by zeros. So it suffices to prove the inequality for matrices $M_{ij}=w_{ij}/\sqrt{d_id_j}$, where $w_{ij}=w_{ji}\ge0$ are weights on the pairs of a $4$-element set with all degrees $d_i=\sum_jw_{ij}$ positive.

\Cref{fl:star2} below gives for each single-vertex part a surplus of at least $C(2-\sum_ix_i)$, where $x_i=\sum_jM_{ij}^2$. There are $k+1-t$ such parts and the sum of all $x_i$ over them is at most $2k-D_*$. Hence
\[16\bigl(\E\Lambda-\tfrac k2\bigr)\ge C\bigl(2(k+1-t)-2k+D_*\bigr)=C(D_*+2-2t).\]
\end{proof}

\begin{finitelemma}[Star inequality]\label{fl:star2}
Let $w_{ij}=w_{ji}\ge0$ for $1\le i<j\le4$, $w_{ii}=0$, with $d_i=\sum_jw_{ij}>0$ for all $i$. Let $M_{ij}=w_{ij}/\sqrt{d_id_j}$, $x_i=\sum_jM_{ij}^2$, let $L_0$ be the sum over the $24$ orderings $(i,j,k,l)$ of $M_{ij}^2M_{jk}^2-M_{ij}M_{jk}M_{kl}M_{li}$, and
\[b_{ij}=M_{ij}(1-M_{ij}^2)-M_{kl}(M_{ik}M_{jl}+M_{il}M_{jk}),\qquad\{k,l\}=\{1,2,3,4\}\setminus\{i,j\}.\]
Then
\[
L_0+\sum_iH(x_i)+\sum_{i\ne j}\frac{33-9x_i}{100}\,b_{ij}^2+\frac9{100}\sum_{i\ne j}\bigl(M_{ik}b_{kj}-M_{il}b_{lj}\bigr)^2\ \ge\ \frac{4479}{2000}\Bigl(2-\sum_ix_i\Bigr).
\]
In the last sum there is one square for each ordered pair $(i,j)$; it does not depend on the order of $k,l$.
\end{finitelemma}
\begin{proof}[How the finite check proves this]
With $D_0=\prod_id_i$, multiplication by $1600\cdot10^6\,D_0^5$ gives a homogeneous polynomial of degree $20$ in the six weights with $27{,}810$ integer coefficients. For each of the $720$ orders of the weights, represented by $30$ up to symmetry, substitute partial sums of six nonnegative variables, the last one scaled by $16$. A cone is accepted if all coefficients become nonnegative after finitely many replacements $\mu\mathbf x^m+\nu\mathbf x^n\ge\tau\mathbf x^q$ with $\mu,\nu,\tau\ge0$, $m+n=2q$ and $4\mu\nu\ge\tau^2$, where $\mu$ and $\nu$ are debited from positive coefficients that are still available; otherwise it is divided by comparing two variables. The certificate has $347$ cones and $22{,}572$ replacements. It is produced by \src{star4/star.py}. A second program, \src{star4/check\_star.py}, shares no code with the first; it rebuilds the polynomial from the formula above and checks every cone. At equal weights the ratio of the left side to $2-\sum_ix_i$ is $\frac{7559}{3375}\approx2.23970$, so for this function $H$ and these coefficients the constant can grow by at most $2.1\cdot10^{-4}$.
\end{proof}

\begin{remark}[A shorter certificate]\label{rem:short}
The theorem holds with the smaller constant $C=\frac{11}5$ by a much shorter computation. This is not a formal consequence of the larger constant, because $D_*+2-2t$ can be negative, so it has its own certificate. Discard the star squares in~\eqref{eq:G0}, use $q_{aj}=0$ for disjoint pairs, and choose $t_{aj}=\frac{g_{aj}}{4(1-q_{aj})}$ throughout, with $\frac1{1-q}\ge1+q+q^2$. The disjoint pairs then contribute at least $\frac14d(1-d)^2$ to a row. Replace $a_0,b_0$ in $H$ by $\frac{49}{50},\frac95$. The expression $1-A^2-A'^2-d^2+\frac14d(1-d)^2-H(A)-H(A')$, divided by $d$, is a polynomial in $\nu^2$ of degree two with leading coefficient $-\frac98$, so it is smallest at $\nu=0$ or $\nu=s$. At these two points, after division by $s$, substitution of $s=\frac y{1+y}$ and multiplication by $(1+y)^3$, it equals
\[
\tfrac1{200}\bigl(107y^3+128y^2-20y+4\bigr)\qquad\text{and}\qquad\tfrac1{100}\bigl(223y^3+628y^2+47y+2\bigr),
\]
and both are positive for $y\ge0$. Moreover $\frac{H(x)}{W(x)}(1+y)^3=\frac1{50}(y^3+11y^2+289y+99)>0$ for $x=\frac y{1+y}$. The star inequality, with the coefficients $1+\frac{1-x_i}4+\frac{(1-x_i)^2}{16}$, becomes a polynomial of degree $20$ that is certified with $238$ cones. This is the constant behind the factor $\frac{7374}{5059}$. The checker is \src{star1/star.py} in the rounding directory.
\end{remark}

\subsection{Mixing the two laws}\label{sec:closure}
The biased law controls edges at a common vertex, and the uniform law controls disjoint edges. In a suitable mixture the unknown quantity $D_*$ cancels.

\begin{proposition}\label{prop:closure}
Let $C=\frac{4479}{2000}$, or $C=\frac{11}5$ as in \cref{rem:short}, and let $H$ be an atom with a complement-invariant random even set $L$ in which incident edges disagree with probability $\zeta>\frac12$ and disjoint edges with probability at least $\frac{1-\eta}2$, where $0\le\eta\le1$. Let $X$ be $L$ with probability $\theta$ and uniform otherwise, where
\[\theta=\frac C{C+4(2\zeta-1+\eta)},\qquad z=\tfrac12+\theta\bigl(\zeta-\tfrac12\bigr),\qquad g=\frac{(1-\theta)C}{16}.\]
If $z\le\frac47$ and $\beta=\frac{1-z}4\ge g$, then $X$ satisfies~\eqref{eq:rooted} for every root, and every star has the star law with parameter $z$.
\end{proposition}
\begin{proof}
For a pair at a vertex the disagreement probability is $\theta\zeta+(1-\theta)\frac12=z$. The three pairings have equal disagreement probability, so with complement invariance each pair state has probability $\frac z4$ and the empty and full states are equally likely. For~\eqref{eq:rooted} let $P$ have $k+1$ parts, $t$ of them with at least two vertices. For $k=0$ there is nothing to prove. By \cref{lem:trace,thm:uniform} the terms in $D_*$ cancel, since $\frac\theta4(2\zeta-1+\eta)=\frac{(1-\theta)C}{16}$, and $\E\ell\ge zk+2g(1-t)$. By~\eqref{eq:deficit},
\[\beta m_P-\E[c_P(X)-1]\ge\beta(2k+b)-\tfrac12(1-z)k+g(1-t)=\beta b+g(1-t)\ge g+(\beta-g)b\ge0,\]
using $b\ge t$.
\end{proof}

\Cref{tab:constants} lists the three cases that we use. In each of them $z\le\frac47$, $\beta\ge g$, $a\le2o$, $a+o=2\beta$, $\frac o2\le\beta$ and $\frac{1+o}2\le\frac\rho2-\frac18$. The first two rows take $L$ from \cref{thm:bal}, so $\zeta=\frac8{13}$ and $\eta=1-2\cdot\frac{24}{169}=\frac{121}{169}$. The third row belongs to bipartite atoms and is explained in \cref{sec:bipleaves}.

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.35}
\caption{The parameters of \cref{prop:closure}, all exact.}\label{tab:constants}
\begin{tabular}{@{}lccccccc@{}}
\toprule
 & $C$ & $\theta$ & $z$ & $a$ & $o$ & $\beta$ & $\rho$\\\midrule
general & $\frac{4479}{2000}$ & $\frac{756951}{2036951}$ & $\frac{1105816}{2036951}$ & $\frac{276454}{2036951}$ & $\frac{378227}{4073902}$ & $\frac{931135}{8147804}$ & $\mathbf{\frac{2968086}{2036951}}$\\
general, short & $\frac{11}5$ & $\frac{1859}{5059}$ & $\frac{2744}{5059}$ & $\frac{686}{5059}$ & $\frac{943}{10118}$ & $\frac{2315}{20236}$ & $\mathbf{\frac{7374}{5059}}$\\
bipartite & $\frac{4479}{2000}$ & $\frac{4479}{12479}$ & $\frac{6986}{12479}$ & $\frac{3493}{24958}$ & $\frac{1000}{12479}$ & $\frac{5493}{49916}$ & $\mathbf{\frac{17972}{12479}}$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Exact sampling with a prescribed state}\label{sec:sampler}
The recursion along $4$-edge cuts needs the law of $X$ conditioned on its state at one vertex. The biased law involves exponentially many tuples of words, so one cannot list the terms of its mixture. This does no harm, because the state at a vertex turns out to be independent of the words.

\begin{proposition}[Conditional sampler]\label{prop:sampler}
Let $H$ be an atom, let $X$ be the mixture of \cref{prop:closure} with $L$ from \cref{thm:bal}, realized as in its proof, let $v$ be a vertex, and let $s$ be a state at $v$. Then $X$, conditioned on having state $s$ at $v$, can be sampled exactly in expected polynomial time.
\end{proposition}
\begin{proof}
Let $S$ be the state of $X$ at $v$, let $r_1,r_2$ be the red and $b_1,b_2$ the blue edges at $v$. For a state $s$ let $d(s)\in\{0,1\}$ be $1$ if exactly one of $r_1,r_2$ belongs to $s$; since $s$ is even, the same then holds for $b_1,b_2$. The law of $X$ is a mixture of three rows: a uniform even set (row U), one of the two color classes (row C), and the set $L'$ (row Y).

\emph{1. In row Y the state is independent of the words.} Fix the words $w$ and a set $Z$ in the support of $\nu_w$, and let $\ell_v(Z)$ indicate whether $Z$ contains the link of $v$. The two monochromatic cycles through $v$ are different, because they have different colors. Their two flips act freely and transitively on the four states with $d(s)=\ell_v(Z)$. Hence
\begin{equation}\label{eq:rootlaw}
\Pr[S=s\mid w,Z,\mathrm Y]=\tfrac14\,\ind[\ell_v(Z)=d(s)] .
\end{equation}
The link has marginal $\frac45$ for \emph{every} tuple $w$. Put $p_1=\frac45$ and $p_0=\frac15$. Averaging over $Z$ gives $\Pr[S=s\mid w,\mathrm Y]=\frac14p_{d(s)}$, which does not depend on $w$. So given row Y the words and the state are independent. (The set $Z$ and the state are not.)

\emph{2. The row.} Choose the row with probability proportional to its prior times the likelihood of $s$:
\begin{center}\small
\begin{tabular}{@{}lcc@{}}
\toprule
Row & Prior & Likelihood of $s$\\\midrule
U & $1-\theta$ & $\frac18$\\[1pt]
C & $\frac{3\theta}{13}$ & $\frac12$ if $s$ is $\{r_1,r_2\}$ or $\{b_1,b_2\}$, otherwise $0$\\[1pt]
Y & $\frac{10\theta}{13}$ & $\frac14p_{d(s)}$\\
\bottomrule
\end{tabular}
\end{center}
For row U note that $H-v$ is connected, so every even subset of $\delta(v)$ extends to an even set, and all eight states have the same number of extensions. The unnormalized posterior weights add up to $a$ for a pair and to $o$ for the empty and the full state, which are positive.

\emph{3. Rows U and C.} In row U prescribe the four bits at $v$ and sample a uniform solution of the linear system over $\mathbb F_2$. In row C the state determines the color.

\emph{4. The words in row Y.} By step 1 draw them from their \emph{unconditional} law. For length at most $54$ use the finite tables and a uniform rotation. For length $m\ge55$ work with the integer matrix $\widehat\Pi=10^4\,\Pi$. Compute $\widehat\Pi^0,\dots,\widehat\Pi^m$, whose entries have $O(m)$ bits. Choose the initial state $i_0$ with weights $(\widehat\Pi^m)_{ii}$, whose sum $\tr(\widehat\Pi^m)$ is positive. With $k$ transitions left at state $i$, move to $j$ with weight $\widehat\Pi_{ij}(\widehat\Pi^{k-1})_{ji_0}$; these weights sum to $(\widehat\Pi^k)_{ii_0}$. The product telescopes, so every closed state sequence $i_0,i_1,\dots,i_m=i_0$ is obtained with probability $\prod_t\widehat\Pi_{i_ti_{t+1}}/\tr(\widehat\Pi^m)$, as required in \cref{lem:cyclewords2}.

\emph{5. The even set in row Y.} Let $h=|V(H)|$. Compute the list $\nu_w$ of at most $3h+1$ even sets by \cref{lem:evenpoly}, applied to all $3h$ coordinates of $\widetilde H$, links included. Keep the members of the list with $\ell_v(Z)=d(s)$; their total weight is $p_{d(s)}>0$. Draw $Z$ from them with renormalized weights. The state $s$ now determines the flips of the two cycles through $v$. Flip every other cycle with probability $\frac12$.

This is the conditional law: if there are $q$ monochromatic cycles and $f$ is a vector of flips compatible with $s$, then by~\eqref{eq:rootlaw}
\[
\Pr[w,Z,f\mid S=s,\mathrm Y]=\frac{\Pr[w]\,\nu_w(Z)\,2^{-q}}{p_{d(s)}/4}=\Pr[w]\cdot\frac{\nu_w(Z)}{p_{d(s)}}\cdot2^{-(q-2)} .
\]
All weights are rationals with polynomially many bits. To choose among integer weights with sum $D$ draw $\lceil\log_2D\rceil$ fair bits until they encode a number below $D$; every attempt succeeds with probability at least $\frac12$.
\end{proof}
The proposition samples one realization of the law, the one fixed by the deterministic choices of the coloring and of $\nu_w$. The same choices must be used for all states $s$. In step 5 a decomposition of the $2h$ marginals of the edges of $H$ alone would not suffice, since it would leave the probabilities of the links open.

\subsection{Assembling the pieces}\label{sec:assembly}
Call a set $S$ with $|\delta(S)|=4$ \emph{tight}. Splitting a graph along a $4$-edge cut $\delta(S)$ means contracting $S$ in one copy and the other shore in a second copy.

\begin{lemma}[Crossing cuts and the order of splits]\label{lem:splitorder}
Let $G$ be a loopless $4$-regular $4$-edge-connected multigraph on at least three vertices.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\delta(S)$ and $\delta(T)$ are crossing $4$-edge cuts, then contracting each of the four regions $S\cap T$, $S\setminus T$, $V(G)\setminus(S\cup T)$, $T\setminus S$ gives a doubled $4$-cycle, in this cyclic order.
\item Split $G$ along nontrivial $4$-edge cuts as long as there are any. The atoms obtained, up to isomorphism and counted with multiplicity, do not depend on the choice and the order of the cuts.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $A,B,C,D$ be the regions in the given order, and let $e(\cdot,\cdot)$ count the edges between two of them. Every region has at least four leaving edges. Counting edges gives $|\delta(A)|+|\delta(C)|+2e(B,D)=|\delta(S)|+|\delta(T)|=8$ and likewise $|\delta(B)|+|\delta(D)|+2e(A,C)=8$. So every region has exactly four leaving edges and $e(A,C)=e(B,D)=0$. Now $e(A,B)+e(A,D)=4=e(A,B)+e(B,C)$ and $e(A,D)+e(B,C)=|\delta(S)|=4$ give $e(A,D)=e(B,C)=2$, and then $e(A,B)=e(C,D)=2$.

(b) We use induction on $|V(G)|$ and compare two different first cuts $\delta(S)$ and $\delta(T)$. By induction the two parts of the first split may be split further in any order. If the cuts do not cross, we may assume $T\subset S$ after taking complements. After either first cut use the other one next; both orders give the same three graphs. If the cuts cross, continue after either first cut by splitting off every region with at least two vertices. By (a) both orders give the same graphs, namely one for each of these regions, with its complement contracted, and two doubled triangles.
\end{proof}
So the hypothesis of \cref{thm:main-round}(b) does not depend on the decomposition. Splitting along the cuts of the minimum-cut hierarchy leaves doubled cycles and atoms (\cref{sec:interface}), and a doubled cycle splits further into doubled triangles. Hence the atoms of the hierarchy are the atoms of \cref{lem:splitorder} for every root.

\begin{proof}[Proof of \cref{thm:main-round}\textup{(a)}]
Let $N\ge3$ be the number of vertices of $G=G_x$, let $\rho$ be the constant in the first row of \cref{tab:constants}, and use the corresponding values of $a$, $o$, $\beta$. Give each copy of $uv$ in $G$ the price $c_{uv}$; the sum of all copy prices is $2\,c\cdot x$. Edges of contracted graphs keep their prices.

\emph{Atoms.} By \cref{thm:bal,prop:closure} every atom on at least six vertices has an even set $X$ with the star law of parameter $z$ at every vertex that satisfies~\eqref{eq:rooted} for every root. \Cref{prop:sampler} samples it given the state at the root, and \cref{lem:rooted}, applied with the given prices, connects it.

\emph{Two small pieces.} For $K_5$ take the empty and the full set with probability $o$ each, and otherwise a uniformly random Hamilton cycle. Every pair at a vertex then has probability $\frac{1-2o}6=a$. Without the root the set is connected unless it is empty; in that case double a uniform spanning tree of the inner $K_4$. Each inner edge is bought with probability $\frac o2\le\beta$. For the doubled triangle with root $r$ and children $v_1,v_2$ proceed according to the state at $r$. If it is a pair with one edge to each child, use one of the two inner copies, chosen by a fair coin. If it is a pair at one child, is empty, or is full, use both inner copies once with probability $\frac12$, $\frac a{2o}$, $1-\frac a{2o}$ respectively, and otherwise double one inner copy chosen by a fair coin. This is possible since $a\le2o$. Each child has the star law: each of the four pairs with one inner edge has probability $a$; the pair of the two ports has probability $\frac a2+\frac a2=a$, from the pair state at this child and the full state, and so has the pair of the two inner copies, from the pair state at the other child and the empty state. Every inner copy is used once with probability $2a+a+o=\frac12$, and a purchase occurs with probability $a+o=2\beta$. In both cases conditional sampling uses a fixed finite table.

\emph{Recursion.} If $G$ has a nontrivial $4$-edge cut, let $S$ be the shore without the root. Contract $S$ in one copy of $G$ and $V(G)\setminus S$ in another. Both graphs are $4$-regular and $4$-edge-connected, and the second has the contracted outside as its root. Such cuts are found by minimum cut computations. Repeating this we obtain at most $N-2$ pieces without nontrivial $4$-edge cuts; each is an atom or a doubled triangle, since a piece on two vertices cannot arise from a nontrivial cut of a graph on at least three vertices. By \cref{lem:splitorder} the atoms among them do not depend on the cuts found. Fix all pieces and all deterministic choices first. Then draw the state at the top root from its star law. Sample the pieces from the top down, each conditioned on the state at its root, which has been drawn for the top piece and has been determined by the piece above for every other one. The top piece then has its unconditional law. If the piece above has its unconditional law, the state it hands down has the star law, so averaged over this state the lower piece has its unconditional law. By induction this holds for all pieces. We claim no independence between pieces.

Parities agree along each cut, inner connectors use no ports, and replacing a contracted vertex by a connected shore preserves connectivity. So on expansion every nonroot vertex has even degree, and deleting the top root leaves a connected spanning graph on the remaining vertices. Let $I_i$ be the set of original copies that are inner edges of the $i$-th piece, where they are charged. The sets $I_i$ partition the copies outside the star of the top root $r$. Each piece has its unconditional law after averaging over the incoming state. By \cref{lem:rooted} and the two small-piece calculations, its expected total charge is at most $\frac\rho2\,c(I_i)$. Summing over all pieces gives at most $\frac\rho2\,c(E(G)\setminus\delta(r))$.

\emph{The top root.} Use the edges of $X$ at the top root once, and if this state is empty, double one of the four edges, chosen uniformly. The expected load of each is $\frac{1+o}2\le\frac\rho2-\frac18$. Now the multigraph is connected, spanning and even. Together with the bound for the other copies its expected cost is at most $\frac\rho2\cdot2\,c\cdot x=\rho\,c\cdot x$. Shortcutting an Eulerian circuit gives a tour of no larger cost. All choices are exact, and all computations take expected polynomial time. This proves the first statement.

\emph{Worst-case time.} Choose the top root as a vertex with maximum total price of its four copies. The incident prices sum to $4\,c\cdot x$ over all vertices, so the root carries at least $\frac4N\,c\cdot x$, and the bound above has a slack of at least $\frac18\cdot\frac4N\,c\cdot x=\frac{c\cdot x}{2N}$. Let $M$ be a polynomial upper bound for the number of random choices, not counting repeated attempts. Stop each choice after $\lceil\log_2(8NM)\rceil+1$ attempts. If some choice fails, return a shortcut of an Eulerian circuit of $G$, which costs at most $2\,c\cdot x$. Couple this with the exact algorithm up to the first failure. The failure probability is at most $M\cdot\frac1{16NM}=\frac1{16N}$, so the expected cost grows by at most $\frac{c\cdot x}{8N}$, which is at most the slack, also when $c\cdot x=0$. The capped algorithm runs in polynomial time in the worst case. Its output need not have exactly the same law.
\end{proof}

The second row of \cref{tab:constants} gives the factor $\frac{7374}{5059}<1.457601$ in the same way. It rests on the shorter certificate of \cref{rem:short}.

\subsection{Bipartite atoms}\label{sec:bipleaves}
\begin{proof}[Proof of \cref{thm:main-round}\textup{(b)}]
Let $H$ be a bipartite atom. Draw a uniformly random even set $E_1$ and let $E_2$ be its complement. In each nonempty component of $E_1$ and of $E_2$ color the edges alternately red and blue along an Eulerian circuit, with an independent fair starting color. All closed walks have even length, so this is well defined, and each visit to a vertex uses one red and one blue edge. So every vertex has two red and two blue edges. Every monochromatic cycle is even. Hence, in the notation of \cref{sec:links}, there is an even set of $\widetilde H$ that contains \emph{all} links: change the status at every vertex of every cycle. Choose the phases of the cycles by independent fair coins and call this row A. Let $L$ be row A with probability $\frac23$ and all red or all blue edges with probability $\frac16$ each. For every coloring two edges at a vertex disagree with probability $\frac23$: edges of equal color disagree always in row A and never in the other row, and edges of different color with probability $\frac12$ and $1$ respectively.

Two edges of different color disagree with probability at least $\frac13+\frac23\cdot\frac12=\frac23$, whether or not they share a vertex. Two distinct edges lie in different sets $E_1,E_2$ with probability $\frac12$, because $H$ has no $2$-edge cut, and then their colors are independent. So any two edges have different colors with probability at least $\frac14$, and disagree with probability at least $\frac14\cdot\frac23=\frac16$. Thus $\zeta=\frac23$ and $\eta=\frac23$ in \cref{prop:closure}, which gives the third row of \cref{tab:constants}.

For sampling, draw the coloring first, unconditionally. Every coloring gives the same star law, so the state at the root is independent of it. Then choose the row by its posterior: the prior weights are $1-\theta$, $\frac\theta3$, $\frac{2\theta}3$ for a uniform even set, a color class and row A, and the likelihoods are $\frac18$, $\frac12$ on the two monochromatic pairs, and $\frac14$ on the four other pairs. In row A the state fixes the phases of the two cycles at the root. No words are needed. The pieces $K_5$ and doubled triangle, the recursion, the top root and the cap on the running time are treated as in part (a) with the new parameters.
\end{proof}

\begin{remark}[Nearby constants and the $\frac{10}7$ barrier]\label{rem:constants}
With the trivial bound $\eta=1$ for disjoint edges and $C=\frac{11}5$ the argument already gives $\frac{678}{463}<1.464363$. This needs neither words nor the split graph: apply \cref{lem:evenpoly} directly to the constant vector $\frac45$ on $\Gamma$, and change the status along the monochromatic cycles at the selected links, with independent fair initial phases. Version~1 (\texttt{hexagon:2612.10617v1}) discarded the star squares in~\eqref{eq:G0}. It had $C=\frac{222911}{100000}$ and the factors $\frac{49387058}{33890653}<1.457248$ in general and $\frac{2691644}{1868733}<1.440358$ for bipartite atoms; a polynomial of degree $24$ gave $C=\frac{8917}{4000}$ and $\frac{5926578}{4066973}<1.457246$.

Better rank bounds alone cannot bring the assembly of \cref{sec:assembly} below $\frac{10}7$. Suppose that an even set on the doubled triangle has the star law at all three vertices. The parities of the three sides agree. When they are even, which has probability $2(a+o)$, each side is contained in the set or disjoint from it, so at most two of the three pairs of sides differ. Each pair differs with probability $2a$. Hence $6a\le4(a+o)$, that is $a\le2o$, $z\le\frac47$ and $\rho=2-z\ge\frac{10}7$. \Cref{prop:g5} limits what mixing over several colorings can add.
\end{remark}

\section{Nested minimum cuts at four-thirds}\label{sec:conn}

This section proves \cref{thm:M,cor:universal}. The minimum cuts of $G_x$ form a hierarchy whose pieces are doubled cycles and atoms. To glue tours along a $4$-edge cut we must know which edges of the cut are used, and in which combinations. Asking a piece to reproduce one fixed law on these combinations is too much, already for small atoms. Property $\PP$, defined in \cref{sec:interface}, asks for less: at every vertex the law only has to stay away from one of the three ways to pair up the four edges, and an adversary chooses which one. A separation argument shows that this weak demand on single atoms suffices for arbitrary nesting. \Cref{sec:layer1,sec:kappa,sec:line,sec:cayley,sec:finite} verify the property for the seven items of \cref{thm:M}, with the longer proofs in the appendices, \cref{sec:proofM} draws the conclusions, and \cref{sec:jkw} studies a second interface.

\subsection{The interface at a four-edge cut}\label{sec:interface}

Let $\delta$ be a set of four edges, the edges at a vertex or in a $4$-edge cut. A state is an even subset of $\delta$: empty, full ($F$), or one of six pairs. A \emph{pairing} is a partition of $\delta$ into two pairs, its \emph{blocks}. For a law $q$ on states and a pairing $p$ let $P_p(q)$ be the probability that the state is a block of $p$, and for $e\in\delta$ let $q(e)$ be the probability that $e$ is in the state. We use seven laws:
\begin{itemize}
\item the \emph{triangle law} $\TT_t$, for $t\in\delta$, is uniform on the three pairs that avoid $t$;
\item the \emph{thirds law} $\ZZ_p$, for a pairing $p$, is uniform on $F$ and the two blocks of $p$.
\end{itemize}
If $b,c$ are the two pairings other than $p$, let $\side(p)=\{\xi\ZZ_b+(1-\xi)\ZZ_c:0\le\xi\le1\}$.

A law \emph{avoids} a pairing $\mu$ if the empty state has probability $0$, $P_\beta+P_\gamma=\frac23$ for the other two pairings $\beta,\gamma$, and $P_\mu\le\min(P_\beta,P_\gamma)$. Let $\KK_\mu$ be the set of laws that avoid $\mu$ and have $q(e)\le\frac23$ for all $e$. We call $q$ \emph{universal} if it gives total probability $\frac13$ to the two blocks of each pairing. A law avoids all three pairings if and only if it is universal: if any two of the $P_p$ sum to $\frac23$, each is $\frac13$.

\begin{lemma}\label{lem:Kmu}
$\KK_\mu=\conv(\{\TT_t:t\in\delta\}\cup\{\ZZ_\beta,\ZZ_\gamma\})$.
\end{lemma}
\begin{proof}
The six laws lie in the convex set $\KK_\mu$. Let $q\in\KK_\mu$, $\varepsilon=P_\mu(q)$ and $\sigma_e=\frac23-q(e)\ge0$. Then $q(F)=\frac13-\varepsilon$, so the expected size of the state is $2+2q(F)=\frac83-2\varepsilon$ and $\sum_e\sigma_e=2\varepsilon$. Put $q'=q-\frac32\sum_e\sigma_e\TT_e$. For a pairing $p=\pr{ab}{cd}$ the subtracted measure has mass $\frac12(\sigma_c+\sigma_d)$ on $ab$ and $\frac12(\sigma_a+\sigma_b)$ on $cd$, in total $\varepsilon$. Only the states $ab$ and $cd$ contribute to $q(a)+q(b)-q(c)-q(d)$, hence
\[q(\{ab\})-q(\{cd\})=\tfrac12(\sigma_c+\sigma_d)-\tfrac12(\sigma_a+\sigma_b).\]
So $q'$ has equal mass $\frac12(P_p(q)-\varepsilon)$ on both blocks of $p$. This is $0$ for $p=\mu$ and nonnegative for $p=\beta,\gamma$. Since $\frac12(P_\beta+P_\gamma)-\varepsilon=\frac13-\varepsilon=q'(F)$, we get $q'=\frac32(P_\beta-\varepsilon)\ZZ_\beta+\frac32(P_\gamma-\varepsilon)\ZZ_\gamma$.
\end{proof}

Let $H$ be a loopless $4$-regular multigraph with a root $r$, with ports and inner edges as before.

\begin{definition}\label{def:nodelaw}
A \emph{node law} on $(H,r)$ is a law on triples $(s,J,D)$, where $s$ is a state at $r$ and $J,D$ are disjoint sets of inner edges, such that always $J\cup s$ is an even set and $J\cup D$ is connected and spanning on $V(H)\setminus r$, and such that $\Pr[e\in J]+2\Pr[e\in D]\le\frac23$ for every inner edge. Its \emph{root law} is the law of $s$, and the \emph{state at} $v\ne r$ is the set of edges of $J\cup s$ at $v$. A \emph{marking} $\mu$ chooses a pairing $\mu(v)$ at every $v\ne r$; a node law avoids $\mu$ if the state at $v$ avoids $\mu(v)$ for all $v\neq r$.

An atom $H$ has \emph{property $\PP$} if for every root $r$ and every marking $\mu$ there are node laws avoiding $\mu$ with root law $\TT_t$ for each port $t$, and with root law somewhere in $\side(p)$ for each pairing $p$ of the ports.
\end{definition}
The law in $\side(p)$ is not prescribed and may depend on $r$, $\mu$ and $p$. For the last three demands two thirds laws are enough: if $b,c$ are two different pairings and $\alpha$ is the third, then $\ZZ_b\in\side(\alpha)\cap\side(c)$ and $\ZZ_c\in\side(b)$. We record this as
\begin{equation}\label{eq:six}
\text{$\TT_t$ for all $t$, together with $\ZZ_b$ and $\ZZ_c$ for two pairings $b\ne c$, satisfy all seven demands.}
\end{equation}

\begin{proposition}[Symmetric port laws on doubled cycles]\label{prop:triangle}
For $k\ge3$ let $C_k^{(2)}$ be the doubled cycle on a root $r$ and children $A_1,\dots,A_{k-1}$, in this order. Call a nonempty family of laws on states, invariant under all permutations of the four edges, \emph{closed} under $C_k^{(2)}$ if every law in it is the root law of random triples $(s,J,D)$ as in \cref{def:nodelaw} for which all child laws are in the family.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the root law is invariant under all permutations, with masses $p_0,p_4$ on the empty and the full state, then the loads of the two edges between $A_i$ and $A_{i+1}$ add up to at least $\frac43+\frac23(p_0+p_4)$.
\item If $k$ is odd, in particular for the doubled triangle $K_3^{(2)}$, no family is closed.
\item If $k$ is even, the uniform law $\mathsf U$ on the six pairs is closed by itself, with all loads equal to $\frac23$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Let $j,d$ be the numbers of edges of $J$ and $D$ between $A_i$ and $A_{i+1}$. With probability $\frac23(1-p_0-p_4)$ the state $s$ has one port at $A_1$ and one at $A_{k-1}$, and then $j=1$ by parity. Otherwise $j$ is even, and connectivity off $r$ forces $j+2d\ge2$. Take expectations.

(b) Mixing node laws shows that the convex hull of a closed family is closed. It contains the average of any member over the permutations. The loads are at most $\frac23$, so $p_0=p_4=0$ for this average by (a), and hence for every member. So $\mathsf U$ is in the hull, and all child states are pairs. With probability $\frac16$ the root state under $\mathsf U$ consists of both ports at $A_1$. Then $J$ contains alternately none and both of the two edges between consecutive children, beginning with none after $A_1$ and ending with both before $A_{k-1}$. There are $k-2$ such places, so $k$ is even.

(c) If the root state has a port at each end, let $J$ contain one of the two edges at each place, chosen by independent fair coins, and let $D=\emptyset$. If it consists of both ports at one end, let $J$ alternate as in (b), and double one edge, chosen by a fair coin, at each place where $J$ has none. Every child has law $\mathsf U$, and every load is $\frac23\cdot\frac12+\frac16\cdot1+\frac16\cdot\frac12\cdot2=\frac23$.
\end{proof}
Part (b) concerns families in which every member must extend. It does not say that markings are the only remedy. Property $\PP$ asks for some law in a prescribed side and leaves the choice to the child, and \cref{lem:cycle} closes this weaker demand on all doubled cycles.

\paragraph{The hierarchy.} Put $G=G_x$ and fix a vertex $r$ of $G$. As before, a set $S\subseteq V(G)\setminus r$ is \emph{tight} if $|\delta(S)|=4$, and we call it \emph{critical} if it is tight and no tight set crosses it (this is unrelated to the critical even sets of \cref{sec:colorings}). Two sets that avoid $r$ and do not cross are nested or disjoint, so the critical sets form a laminar family; it contains the singletons and $V(G)\setminus r$. For a critical $S$ with $|S|\ge2$ the maximal critical proper subsets partition $S$; contracting each of them, and $V(G)\setminus S$, gives the \emph{quotient} at $S$. Every quotient is a doubled cycle, that is, a cycle with every edge doubled, or an atom, see~\cite[Definitions~3--6 and Fact~4]{JKW} and~\cite[Lemma~2.5]{WuPengA}. We include the short argument.

Let $Q$ be the quotient at $S$, a loopless $4$-regular $4$-edge-connected multigraph on at least three vertices. A nontrivial tight set of $Q$ that avoids the outside vertex is a union of at least two children and not all of $S$, so it is not critical. A tight set that crosses it can be chosen to avoid $r$. It crosses neither $S$ nor a child, so it is a union of children as well. Hence every nontrivial tight set of $Q$ is crossed by a tight set of $Q$. If there is no nontrivial tight set, $Q$ is a doubled triangle or an atom, since on at least four vertices the two ends of a pair of parallel edges would form a nontrivial tight set. Otherwise \cref{lem:splitorder}(a) gives a partition of $V(Q)$ into $k\ge4$ tight sets which, when contracted, form a doubled cycle. Take $k$ maximal and suppose that some part $A$ has at least two vertices. It is crossed by a tight set $T$. By \cref{lem:splitorder}(a) two edges join $A\cap T$ to $A\setminus T$, two join $A\cap T$ to $T\setminus A$, two join $A\setminus T$ to the complement of $A\cup T$, and only two join $T\setminus A$ to that complement. If $A\cap T$ sent one edge to each of the two parts next to $A$, then so would $A\setminus T$, and $T$ would divide both of these parts. A tight set divided into two nonempty sets has at least two edges between them, so at least four edges would join $T\setminus A$ to the complement of $A\cup T$, a contradiction. So $A\cap T$ is joined to one part next to $A$ and $A\setminus T$ to the other, and replacing $A$ by these two sets gives a longer doubled cycle, against the choice of $k$. Therefore all parts are single vertices and $Q$ is a doubled cycle.

\begin{theorem}[Reduction to atoms]\label{thm:reduction}
Let $x$ be half-integral. If for some root every atom among the quotients of $G_x$ has property $\PP$, then $x$ has gap at most $\frac43$.
\end{theorem}
The proof is an induction from the bottom of the hierarchy. The key step is \cref{lem:blocking}: if no single node law met the requirements of all children at once, a separating functional would tell us which pairing to mark at every child, and a node law avoiding these marks gives a contradiction.

For a tight set $X\not\ni r$ let $\RR(X)$ be the set of laws $q$ of states of $\delta(X)$ that extend inside: there is a random triple $(s,J,D)$ with $s\sim q$, $J,D$ disjoint sets of edges inside $X$, every vertex of $X$ of even degree in $J\cup s$, $(X,J\cup D)$ connected, and all loads inside at most $\frac23$. This set is convex and compact, and contains all laws if $|X|=1$. The induction runs on the property
\begin{equation}\label{eq:I}
\text{$\RR(X)$ contains all four $\TT_t$ and meets $\side(p)$ for each of the three pairings $p$.}\tag{I}
\end{equation}

\begin{lemma}[Gluing]\label{lem:glue}
Let $X$ be tight and partitioned into tight sets $X_1,\dots,X_k$, $k\ge2$, and let $H$ arise by contracting each $X_i$ and $V(G)\setminus X$. If a node law on $H$ has root law $q$ and its state at $X_i$ has a law in $\RR(X_i)$ for every $i$, then $q\in\RR(X)$.
\end{lemma}
\begin{proof}
Sample the node law, and then for each $i$ independently the inside of $X_i$ from its extension conditioned on the state that occurred. The inside of $X_i$ then has its unconditional law, so loads are as required. Parity and connectivity are clear.
\end{proof}

\begin{lemma}[Blocking]\label{lem:blocking}
Let $\MM$ be a nonempty compact convex set of node laws on $(H,r)$ with all port marginals at most $\frac23$. For $v\ne r$ let $\RR_v$ be a compact convex set of laws at $v$ containing the four triangle laws and meeting $\side(p)$ for every pairing $p$. If for every marking $\mu$ some law in $\MM$ avoids $\mu$, then some law in $\MM$ has its state at $v$ in $\RR_v$ for all $v$ simultaneously.
\end{lemma}
\begin{proof}
Let $Y_v(m)$ be the law of the state at $v$ under $m\in\MM$. If the compact convex sets $\{(Y_v(m))_v:m\in\MM\}$ and $\prod_v\RR_v$ were disjoint, there would be linear functionals $f_v$ with $\sum_vf_v(Y_v(m))>\sum_v\max_{\RR_v}f_v$ for all $m$. At each $v$ name the pairings so that $f_v(\ZZ_a)\le f_v(\ZZ_b)\le f_v(\ZZ_c)$ and mark $\mu(v)=c$. Let $m$ avoid $\mu$. All marginals at $v$ are at most $\frac23$, so $Y_v(m)\in\KK_c$, and by \cref{lem:Kmu}
\[f_v(Y_v(m))\le\max\bigl\{\max_tf_v(\TT_t),\,f_v(\ZZ_b)\bigr\}\le\max_{\RR_v}f_v .\]
The last step holds because $\RR_v$ contains the triangle laws and a point of $\side(a)$, the segment from $\ZZ_b$ to $\ZZ_c$. Summing over $v$ is a contradiction.
\end{proof}

\begin{lemma}[Doubled cycles]\label{lem:cycle}
Let $A,B\not\ni r$ be disjoint tight sets joined by exactly two edges $m,n$. If $A$ and $B$ satisfy~\eqref{eq:I}, then so does $X=A\cup B$.
\end{lemma}
\begin{proof}
Let $p_1,q_1$ be the other edges leaving $A$ and $p_2,q_2$ those leaving $B$. We give node laws on the doubled triangle with vertices $\mathrm{ext},A,B$ and apply \cref{lem:glue}.

\emph{Thirds laws.} Let $p=\pr{p_1p_2}{q_1q_2}$; the case $\pr{p_1q_2}{q_1p_2}$ is symmetric. Choose each of $\{p_1,p_2\},\{q_1,q_2\},F$ with probability $\frac13$ and let $e\in\{m,n\}$ be an independent fair choice. For a pair put $J=\{e\}$, $D=\emptyset$; for $F$ put $J=\emptyset$, $D=\{e\}$. Loads are $\frac12\cdot\frac23+2\cdot\frac12\cdot\frac13=\frac23$, and the state at $A$ has law $\frac12(\TT_m+\TT_n)\in\RR(A)$, and similarly at $B$.

\emph{Triangle laws.} By symmetry consider $\TT_{q_1}$. By~\eqref{eq:I} some law $\xi\ZZ_{\pr{p_2m}{q_2n}}+(1-\xi)\ZZ_{\pr{p_2n}{q_2m}}$ is in $\RR(B)$. Take $D=\emptyset$ and choose each of the following states with probability $\frac13$: for $\{p_1,p_2\}$ let $J=\{m\}$ with probability $\xi$ and $\{n\}$ otherwise; for $\{p_1,q_2\}$ let $J=\{n\}$ with probability $\xi$ and $\{m\}$ otherwise; for $\{p_2,q_2\}$ let $J=\{m,n\}$. The loads are $\frac23$. The state at $A$ is $\{p_1,m\},\{p_1,n\},\{m,n\}$ with probability $\frac13$ each, which is $\TT_{q_1}$, and at $B$ we get the chosen law.

So $\RR(X)$ contains the four triangle laws and two thirds laws $\ZZ_b,\ZZ_c$. If $a$ is the third pairing, $\ZZ_b\in\side(a)\cap\side(c)$ and $\ZZ_c\in\side(b)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:reduction}]
We show~\eqref{eq:I} for every critical set $X$ by induction on $|X|$. Let $|X|\ge2$, let $H$ be the quotient, and let $X_1,\dots,X_k$ be the children. If $H$ is a doubled cycle $\mathrm{ext},X_1,\dots,X_k$, apply \cref{lem:cycle} to $X_1\cup\dots\cup X_j$ and $X_{j+1}$ for $j=1,\dots,k-1$. If $H$ is an atom, let $Q$ be one of the sets $\{\TT_t\}$, $\side(p)$, and let $\MM$ be the polytope of node laws with root law in $Q$; their port marginals are $0$ or $\frac23$. By property $\PP$ and \cref{lem:blocking} with $\RR_v=\RR(v)$, some law in $\MM$ has all its states extendable, and \cref{lem:glue} puts its root law in $\RR(X)$.

For $X=V(G)\setminus r$ take a triple $(s,J,D)$ with $s\sim\TT_t$. Using $J\cup s$ once and $D$ twice gives a connected even multigraph in which $r$ has degree $2$, and all loads are at most $\frac23$. Apply \cref{lem:tourlaw}.
\end{proof}

If all quotients are doubled cycles, only \cref{lem:glue,lem:cycle} are used, and this is a short proof of the integrality-gap part of the theorem of Jin, Klein and Williamson~\cite{JKW}.

\subsection{Large cyclic connectivity}\label{sec:layer1}
We construct node laws in two layers. The first layer fixes the parities: remove a sparse random matching $N$, split the remaining vertices according to the marking, and take the complement of a random perfect matching in the resulting cubic graph. The rate at which $N$ covers an edge is saved on the load of this edge. The second layer spends the savings on doubled edges that connect the components. High connectivity is used twice: a bridge in the cubic graph would need many edges of $N$ across one cut, and the components of the first layer have large boundary.

Fix an atom $H$ with $n\ge6$ vertices, a root $r$, a marking $\mu$, and one of two demands:
\begin{itemize}
\item demand $\TT$: the root law should be $\TT_t$ for a port $t=ru$. Put $N_0=\{t\}$, and let $U$ be the set of edges with no end in $\{r,u\}$;
\item demand $\side$: the root law should lie in $\side(\alpha)$. Put $N_0=\emptyset$, $\mu(r)=\alpha$, and let $U$ be the set of edges not at $r$.
\end{itemize}

\paragraph{Split graph.} Replace every vertex $v$ by $v',v''$, joined by a new edge called a \emph{spoke}, and attach the two edges of one block of $\mu(v)$ to $v'$ and the other two to $v''$ (for demand $\TT$ choose $\mu(r)$ arbitrarily). The result $\hat G$ is cubic. A matching $N=N_0\cup N^\circ$ of $H$ with $N^\circ\subseteq U$ is \emph{good} if $\hat G-N$ has no bridge.

\begin{definition}
For $0<a\le\frac14$, a \emph{rate-$a$ matching law} is a random good matching $N$ with $\Pr[e\in N]=a$ for every $e\in U$, together with a random perfect matching $M$ described next. Each vertex covered by $N$ has exactly one copy of degree $2$ in $\hat G-N$; suppressing these copies gives a bridgeless cubic graph $G_N$. By Edmonds' theorem~\cite{EdmondsPM} $G_N$ has a law on perfect matchings using every edge with probability $\frac13$, and $M$ is drawn from it, given $N$. Let $X$ be the set of edges of $H$ that are neither in $N$ nor on a path of $\hat G-N$ represented by an edge of $M$.
\end{definition}

\begin{lemma}\label{lem:states}
In a rate-$a$ matching law $X$ is an even set without empty stars. The state at $v\neq r$ lies in $\KK_{\mu(v)}$, the state at $r$ has law $\TT_t$, respectively a law in $\side(\alpha)$, and $\Pr[e\in X]=\frac23(1-a)$ for $e\in U$. For demand $\TT$ the law at $u$ is also $\TT_t$. Inner edges outside $U$ are in $X$ with probability $\frac23$.
\end{lemma}
\begin{proof}
If $N$ covers $v$ by the edge $e$, then $M$ uses exactly one of the other three edges, each with probability $\frac13$, so the state has law $\TT_e$. If $v$ is not covered, then with probability $\frac13$ the spoke is in $M$ and the state is $F$; otherwise $M$, and hence $X$, contains one edge from each block of $\mu(v)$. All four edges have marginal $\frac23$, so given $N$ the state law is in $\side(\mu(v))\subseteq\KK_{\mu(v)}$. Convexity gives the claim after averaging over $N$. For demand $\TT$ the edge $t\in N$ covers both $r$ and $u$, and for demand $\side$ the root is split along $\alpha$. An edge of $U$ is in $X$ if it is not in $N$ and not used~by~$M$.
\end{proof}

\paragraph{Connecting.} Let $J$ be $X$ without its ports, and for a partition $P$ of $V(H)\setminus r$ let $c_P(J)$ be the number of components of $J$ after contracting the parts of $P$. Let $\delta P$ be the set of inner edges between different parts.

We say that a law on even sets $X$ without empty stars \emph{has the marginals of a rate-$a$ matching law} if it satisfies all conclusions of \cref{lem:states}, for the given root, marking and demand, including state law $\TT_t$ at $u$ for demand $\TT$.

\begin{lemma}\label{lem:connector}
If a law with the marginals of a rate-$a$ matching law satisfies
\begin{equation}\label{eq:conn}
\E[c_P(J)-1]\le\tfrac a3\,|U\cap\delta P|\qquad\text{for every partition }P\text{ of }V(H)\setminus r,
\end{equation}
then there is a node law avoiding $\mu$ with the demanded root law. So if this holds for all $r$, $\mu$ and demands, $H$ has property $\PP$.
\end{lemma}
\begin{proof}
Let $w\ge0$ be prices on the inner edges. As in the proof of \cref{lem:rooted}, a cheapest $D$ with $J\cup D$ connected has expected price at most $\frac a3\,w(U)$. By separation there is one random $D$, disjoint from $J$, with $\Pr[e\in D]\le\frac a3$ on $U$ and $0$ on the other inner edges. The load on $U$ is at most $\frac23(1-a)+\frac{2a}3=\frac23$, and on the other inner edges it is $\frac23$. The states are as in \cref{lem:states}.
\end{proof}

\paragraph{What a bridge costs.} For $S\subseteq V(H)$ let
\[\cyc(S)=e(S)-|S|+(\text{number of components of }H[S]).\]
Since $|\delta(S)|=4|S|-2e(S)$,
\begin{equation}\label{eq:rank}
\cyc(S)\le1,\ S\ne\emptyset\ \Longrightarrow\ |\delta(S)|\ge2|S| .
\end{equation}
Call $S$ \emph{bicyclic} if $\cyc(S)\ge2$. So $\kappa(H)$ is the minimum of $|\delta(S)|$ over $S$ with $H[S]$ and $H-S$ connected and bicyclic.

\begin{lemma}\label{lem:bridgecost}
Let $N\supseteq N_0$ be a matching of an atom $H$, and let $Q$ be a vertex set of $\hat G$ such that exactly one edge of $\hat G-N$ lies in $\delta(Q)$. Then $|N\cap\delta(Q)|\ge\lambda(H)-2$ and $|N\cap\delta(Q)|\ge\kappa(H)-2$.
\end{lemma}
\begin{proof}
Spokes are never in $N$, so $\delta(Q)$ contains at most one spoke. Since every bicyclic cut is cyclic, $\kappa\ge\lambda$, and it suffices to prove the bound with $\kappa$.

\emph{No spoke in $\delta(Q)$.} Then $Q$ comes from a set $S\subseteq V(H)$ and $N$ contains all edges of $\delta(S)$ except one. Let $S_1$ be a component of $H[S]$ or of $H-S$. As $N$ is a matching, $|\delta(S_1)|\le|S_1|+1$. If $\cyc(S_1)\le1$ then~\eqref{eq:rank} gives $|S_1|=1$ and $4\le2$, a contradiction. So all these components are bicyclic. Let $S_1$ be a component of $H[S]$ and $T'$ a component of $H-S_1$. It contains a component of $H-S$, and $V(H)\setminus T'$ is connected and contains $S_1$, so both are bicyclic. Hence $|\delta(S)|\ge|\delta(S_1)|\ge|\delta(T')|\ge\kappa$ and $|N\cap\delta(Q)|\ge\kappa-1$.

\emph{One spoke, at $v$, with $v'\in Q$.} All edges of $H$ in $\delta(Q)$ are in $N$. Let $S$ be the set of other vertices with copies in $Q$ and $S_2$ the set of the remaining ones.

If no edge at $v$ is in $\delta(Q)$, then $v$ sends two edges to $S$ and two to $S_2$, and $N$ contains all edges between $S$ and $S_2$. Let $S_1$ be a component of $H[S]$ or $H[S_2]$ joined to $v$ by $i\le2$ edges, so $|\delta(S_1)|\le|S_1|+i$. If $\cyc(S_1)\le1$, then $|S_1|\le2$ by~\eqref{eq:rank}. For $|S_1|=1$ simplicity gives $i\le1$ and $4\le2$; for $|S_1|=2$ atomicity gives $6\le4$. So all such components are bicyclic. Take $S_1$ in $S$ and a component $T'$ of $H-S_1$. It is not $\{v\}$, since $v$ has edges to $S_2$, so it contains one of these components, and as before $|\delta(S)|\ge|\delta(T')|\ge\kappa$. Therefore $|N\cap\delta(Q)|=|\delta(S)|-2\ge\kappa-2$.

If some edge at $v$ is in $\delta(Q)$, there is exactly one, as it lies in $N$; say $v'z$ with $z\in S_2$, the other case being symmetric. Then $N$ contains all of $\delta(S)$ except the other edge at $v'$, so the first case gives $|\delta(S)|\ge\kappa$, and $|N\cap\delta(Q)|=|\delta(S)|\ge\kappa$.
\end{proof}

\begin{theorem}[Layer one]\label{thm:layer1}
Let $k=\kappa(H)$ and $\ell=k-3$ for demand $\TT$, $\ell=k-2$ for demand $\side$ (read $\frac2\ell=0$ if $k=\infty$). Then for every $0<a\le\frac14(1-\frac2\ell)$ there is a rate-$a$ matching law. More precisely, there is a law on pairs $(N',N)$ such that $N'=N_0\cup N'^\circ$ is a matching with $\Pr[e\in N'^\circ]=\frac14$ for every $e\in U$, $N$ is good, $N_0\subseteq N\subseteq N'$, and given $N'$ each edge of $N'^\circ$ is kept in $N$ with probability exactly $1-\frac2\ell$.
\end{theorem}
\begin{proof}
\emph{A quarter of everything.} The vector $\frac14\ind_U$ is in the matching polytope of the graph with edge set $U$ on $V(H)$ minus $r$ (and minus $u$ for demand $\TT$): degree sums are at most $1$, and for odd $|S|\ge3$ we have $\frac14e(S)\le\frac18(4|S|-4)=\frac12(|S|-1)$. This gives $N'$.

\emph{Repair.} Fix $N'$ and let $R\subseteq N'^\circ$ be a subset with prices $w\ge0$. Consider the network design problem on $\hat G-N_0-R$, whose edges are free, together with the edges of $R$ at price $w$: any two vertices in one component of $\hat G-N_0-R$ must be joined by two edge-disjoint paths. The point with value $1$ on free edges and $\frac1\ell$ on $R$ is feasible for the cut relaxation: a cut that separates a component contains a free edge, and if it contains exactly one, then by \cref{lem:bridgecost} it contains at least $\ell$ edges of $R$, since $|N_0|\le1$. By Jain's theorem~\cite{Jain} some feasible set $R_0\subseteq R$ has price at most $\frac2\ell w(R)$. Deleting from $R_0$ the bridges of the resulting graph creates no new bridge and does not affect pairs joined by two edge-disjoint paths, so afterwards there is no bridge at all. So $N_0\cup(R\setminus R_0)$ is good and keeps price at least $(1-\frac2\ell)w(R)$.

\emph{Duality.} For any real prices on $N'^\circ$ apply this with $R$ the set of edges of positive price. By separation there is a random good $N\subseteq N'$ in which each edge of $N'^\circ$ is kept with probability at least $1-\frac2\ell$; the separating functional may have any signs, so we can achieve equality, and likewise any smaller rate.
\end{proof}

\paragraph{The second layer.}
\begin{lemma}[Counting components]\label{lem:count}
Let $n\ge6$ and $\lambda=\lambda(H)$, let $X$ be an even set without empty stars, with $t\notin X$ and exactly two edges of $X$ at $r$ for demand $\TT$, $P$ a partition of $V(H)\setminus r$, and let $C_1,\dots,C_c$, $c\ge2$, be the vertex sets of the components of $J$ after contracting the parts of $P$. The number of inner edges between different $C_i$ is at least $\frac12(c\lambda-4)$.
\end{lemma}
\begin{proof}
No edge of $X$ joins two of the $C_i$. Let $\pi_i$ be the number of ports ending in $C_i$, $s_i$ the number of those in $X$, and $E_i$ the number of inner edges leaving $C_i$. Each $s_i$ is even and $\sum s_i=|X_r|\in\{2,4\}$. If $s_i=0$, all vertices of $C_i$ have $X$-degree at least $2$ inside $C_i$, so $H[C_i]$ contains a cycle; if $s_i\ge2$ the same holds for $H[C_i\cup r]$.

If $s_i=0$, some other $C_j$ or $C_j\cup r$ contains a cycle, so $|\delta(C_i)|\ge\lambda$ and $E_i\ge\lambda-\pi_i$. If $s_i\ge2$ and some $s_j=0$, then $|\delta(C_i\cup r)|\ge\lambda$ and $E_i\ge\lambda-(4-\pi_i)$. If all $s_i\ge2$, then $c=2$, $s_1=s_2=2$ and $\pi_1=\pi_2=2$. If $H[C_2]$ has a cycle, then $|\delta(C_2)|\ge\lambda$. If it is a forest, then $|\delta(C_2)|\ge2|C_2|+2\ge2g$, where $g$ is the girth, because $C_2\cup r$ contains a cycle. A shortest cycle has boundary $2g$, and its complement has $n-g$ vertices and $2n-3g$ edges, so it contains a cycle as soon as $n\ge2g$, which holds for every simple $4$-regular graph with $n\ge6$. So $2g\ge\lambda$, and in both cases $E_1=E_2\ge\lambda-2$.

Now add up. If exactly one $s_i\ge2$, the total loss is $(4-\pi_i)+\sum_{j\ne i}\pi_j=2(4-\pi_i)\le4$. If two are, the loss is $2+2$. So $\sum E_i\ge c\lambda-4$.
\end{proof}

\begin{theorem}\label{thm:obliv}
Let $H$ be an atom on $n\ge6$ vertices and $0<a\le\frac14$. If $\lambda(H)\ge4+\frac2a$, then every law with the marginals of a rate-$a$ matching law satisfies~\eqref{eq:conn}. For $a=\frac14$ the condition is $\lambda\ge12$.
\end{theorem}
\begin{proof}
Let $y$ be the number of edges of $U$ between different $C_i$ and $z$ the number of other inner edges between them. For demand $\side$ we have $z=0$; for demand $\TT$ two of the three inner edges at $u$ are in $X$, so $z\le1$. By \cref{lem:count}, for $c\ge2$,
\[c-1\le\frac{2y+2z+4}\lambda-1\le\frac{2y+6}\lambda-1\le\frac{2y}\lambda .\]
An edge of $U$ avoids $X$ with probability $\frac13(1+2a)$, so $\E[c-1]\le\frac{2(1+2a)}{3\lambda}|U\cap\delta P|\le\frac a3|U\cap\delta P|$.
\end{proof}
The exceptional atom $K_5$ is treated by enumeration.

\begin{finitelemma}\label{fl:k5}
$K_5$ has property $\PP$.
\end{finitelemma}
For $K_5$ there are $81$ markings of the four other vertices and seven demands at the root. The certificate lists a rational node law with at most six outcomes for each of the $567$ cases. An independently computed second certificate uses three equally likely outcomes in every case.

\begin{theorem}\label{thm:lambda14}
Every atom with $\lambda(H)\ge14$ has property $\PP$.
\end{theorem}
\begin{proof}
The only atom with fewer than six vertices is $K_5$, which has no cyclic cut, so $\lambda=\infty$; it is covered by \cref{fl:k5}. Let $n\ge6$. Then $\lambda<\infty$ by the girth estimate in the proof of \cref{lem:count}, and $\kappa\ge\lambda\ge14$. Use \cref{thm:layer1} with $a=\frac{\lambda-5}{4(\lambda-3)}$ for $\TT$ and $a=\frac{\lambda-4}{4(\lambda-2)}$ for $\side$, which is allowed because $\kappa\ge\lambda$. Then $4+\frac2a\le\lambda$ is equivalent to $\lambda^2-17\lambda+44\ge0$ for $\TT$ and $\lambda^2-16\lambda+32\ge0$ for $\side$, and both hold for $\lambda\ge14$. Apply \cref{thm:obliv,lem:connector}.
\end{proof}

At $\lambda=12$ the law-oblivious bound of \cref{thm:obliv} holds only at the ideal rate $a=\frac14$, which leaves no uniform repair loss for \cref{thm:layer1}. Two mechanisms nonetheless cross $\lambda=12$: for bounded orders the constant additive slack of \cref{lem:count} pays for up to two matching deletions per outcome, and for edge-transitive atoms a single $3$-edge-connected cubic complement supplies a mark-independent rate-$\frac14$ matching law directly.

\begin{theorem}\label{thm:lambda12-51}
Every atom $H$ with $\lambda(H)\ge12$ and at most $51$ vertices has property $\PP$.
\end{theorem}
The proof is given in \cref{app:lambda12}; it uses one certified finite check for girth-$6$ subgraphs on at most $13$ vertices (\src{ex6.py}), together with an elementary three-terminal repair lemma and the constant slack of \cref{lem:count}.

\begin{theorem}\label{thm:edgetrans}
Let $H$ be an edge-transitive atom on $n\ge10$ vertices with $\lambda(H)\ge12$. If $H$ admits a single perfect matching $M$ whose cubic complement $K=H-M$ is $3$-edge-connected, then $H$ has a mark-independent rate-$\frac14$ good matching law for every root, demand and marking, and therefore has property $\PP$.
\end{theorem}
\begin{proof}
Both $K$ and $K-t$ for any edge $t$ are bridgeless and connected by $3$-edge-connectivity. Hence both are $2$-vertex-connected, since a cut vertex of degree at most three would be incident with a bridge. For any automorphism $g\in\mathrm{Aut}(H)$, set $N_g=g(M)\setminus\delta(r)$ for demand $\side$, and $N_g=(g(M)\cap U)\cup\{t\}$ for demand $\TT$ with $t=ru$. Then $H-N_g$ contains $H-g(M)$ (or $(H-g(M))-t$ if $t\notin g(M)$), which is $2$-vertex-connected; a bridge in $\hat G-N_g$ other than a spoke would survive contraction of the spokes, and a bridging spoke would give a cut vertex of $H-N_g$, since each half retains a real edge. Thus $N_g$ is good for every marking. Drawing $g\in\mathrm{Aut}(H)$ uniformly gives $\Pr[e\in g(M)]=|M|/|E(H)|=\frac14$ for every $e\in U$ by edge-transitivity. Apply \cref{lem:states,thm:obliv,lem:connector} at $a=\frac14$.
\end{proof}

\paragraph{Coxeter quotients.}
Let $W(K_4)$ be generated by the four integral reflections
$s_i(x)=x+(\sum_{j\ne i}x_j-2x_i)e_i$, $0\le i\le3$.
Write $H_m$ for the Cayley graph of their images modulo $m$, with these four generators. We have $s_i^2=(s_i s_j)^3=1$ for $i\ne j$.

Fix $k\ge1$. Translations and coordinate permutations make $H_{2k}$ edge-transitive. Reduction to $H_2$ is a covering. The base is bipartite of girth six, with $120$ vertices, and every alternating two-color hexagon lifts closed by the relations. For $A=(s_0s_1s_2)^2=I+B$, multiplication gives $B^3=0$, $B_{00}=3$, $(B^2)_{00}=0$ and $A^2\equiv I\pmod2$. Thus $(A^{2h})_{00}=1+6h$, giving at least $k/\gcd(k,3)$ elements in the kernel.

Among cuts with both shores of size at least seven choose $S$ minimizing $(|\delta(S)|,|S|)$ lexicographically. Suppose $|\delta(S)|\le12$. The distinct automorphic images of $S$ cannot be pairwise disjoint, since their partition would distinguish internal from crossing edges. For an overlapping image $T\ne S$, both $S\cap T$ and $S\setminus T$ have size at most six. Indeed $|\overline{S\cup T}|\ge|S\cap T|$, so an intersection of size at least seven would have larger boundary than $S$ and the union no smaller boundary, violating submodularity. Apply the same inequality to $S,\bar T$ for the differences. Thus $7\le|S|\le12$. The respective internal edge bounds are $7,9,10,12,14,16$, all forcing boundary at least $14$. To check them, in each part the sum of $\binom{d_v}2$ over internal degrees is minimized by balanced degrees and cannot exceed the number of pairs in the opposite part. A shore of size at most six is a forest or a hexagon. A forest on $m\ge2$ vertices has boundary at least $2m+2\ge6$, and a hexagon has boundary $12$ and a cyclic complement by~\eqref{eq:rank}. So $H_{2k}$ is an atom with $\lambda=12$.

\begin{theorem}[Coxeter quotients, computer-assisted]\label{thm:tower}
For every $k\ge1$, $H_{2k}=W(K_4)\bmod 2k$ is an atom with $\lambda=12$ and full property $\PP$. Its order is at least $120k/\gcd(k,3)$.
\end{theorem}
\begin{proof}
List $H_2$ by breadth-first search from $I$, multiplying on the right by $s_0,s_1,s_2,s_3$ in order. Match each first unmatched vertex along the generator given by the next digit of
\hfil\break
\centerline{\small\texttt{0030210003 2332130033 0202223031 1332311300 0032130200 1011221001}}
This gives a perfect matching $M$. Delete any two edges of $H_2-M$, then complete two-color hexagons whenever five edges are present. All $\binom{180}2=16{,}110$ starts reach all $240$ edges (\cref{tab:finite}). The lift of $M$ is a perfect matching in $H_{2k}$. If a proper nonempty shore had at most two crossing edges in its cubic complement, discard their projections, padding to two if necessary. No lift of a remaining edge crosses the cut. The rule preserves this fact, since the other five edges of each lifted hexagon join the ends of the sixth. Thus no edge crosses in $H_{2k}$, a contradiction. Apply \cref{thm:edgetrans}.
\end{proof}

\subsection{Short cycles allowed}\label{sec:kappa}
A triangle has boundary $6$, so \cref{thm:lambda14} says nothing about graphs with a triangle for $n\ge6$. But an isolated short cycle can be paid for by its own boundary. The danger comes only from clusters of short cycles, and those are controlled by the bicyclic connectivity $\kappa$.

\begin{theorem}\label{thm:kappa20}
Every atom $H$ with $n\ge22$ vertices and $\kappa(H)\ge20$ has property $\PP$.
\end{theorem}
The first layer is the same as before. In the second layer every isolated short cycle sends a charge to the edges that leave it, and the proof shows that no edge is overcharged. It is given in \cref{app:kappa}.

Excluding hexagons with a common edge gives three further classes.

\begin{theorem}\label{thm:no-adj-hex}
An atom $H$ with no two hexagons sharing an edge has property $\PP$ in each of the following cases:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $H$ is bipartite and $\kappa(H)\ge16$;
\item $H$ is $4$-edge-colorable, $\lambda(H)\ge12$ and $\kappa(H)\ge14$;
\item $\lambda(H)\ge12$, $\kappa(H)\ge18$, and no $6$-cycle shares an edge with a $7$-cycle.
\end{enumerate}
\end{theorem}
The proof is given in \cref{app:lambda12}. Parts (a) and (b) combine \cref{app:kappa}'s charging with a path-repair matching law of rate $\frac{\ell-2}{4(\ell-1)}$ available on every $4$-edge-colorable atom; part (c) uses pure Jain repair (\cref{thm:layer1}).

\subsection{Line graphs}\label{sec:line}
\begin{theorem}\label{thm:line}
Let $H$ be an atom that is the line graph of a simple graph. Then $H$ is $K_5$ or $H=L(B)$ for a simple $3$-connected cubic graph $B$, and $H$ has property $\PP$.
\end{theorem}
There is no further restriction on $B$: it may have triangles and squares, and it need not be $3$-edge-colorable. In $L(B)$ the four edges at a vertex $e=bb'$ come in two pairs, one for each end of the edge $e$ of $B$. Take a random perfect matching $M$ of $B$ that uses every edge with probability $\frac13$. The $2$-factor $B-M$ gives cycles of $L(B)$ through all edges outside $M$, and an edge of $M$ joins such a cycle by a detour at one of its ends. Choosing the ends by fair coins gives the correct law at every vertex, and since a $3$-edge cut is never contained in $M$, half of each edge of $M$ suffices to connect the cycles. The root forces some detours. The resulting dependence is harmless unless $B$ has squares at the root, where it can propagate along a ladder and has to be compensated. The proof is in \cref{app:line}.

\subsection{Cayley graphs of abelian groups}\label{sec:cayley}
\begin{theorem}\label{thm:cayley}
Every connected simple $4$-regular Cayley graph $H$ of a finite abelian group has property $\PP$, except $K_4\bx K_2$, which is not an atom.
\end{theorem}
This includes all connected $4$-regular circulant graphs, in particular $C_n(1,2)$ for $n\ge5$, and all products $C_p\bx C_q$ with $p,q\ge3$. Here node laws come from edge colorings with four colors, one of them \emph{spare}: the three outcomes are the three pairs of the other colors, and spare edges serve as connectors. Such colorings arise from Hamilton decompositions. Bermond, Favaron and Mah\'eo~\cite{BFM} proved that these graphs have Hamilton decompositions; we need explicit ones, because property $\PP$ requires control of the way in which the two cycles divide the edges at a second vertex. The definition of the certificates and the proof are in \cref{app:cayley}.

\subsection{Finite classes}\label{sec:finite}
\begin{theorem}[Census, computer-assisted]\label{thm:census}
Every atom on at most $17$ vertices has property $\PP$.
\end{theorem}
There are $91{,}182{,}184$ such atoms. A \emph{case} is a triple of an atom (one representative of each isomorphism class), a root (any vertex of this representative) and one of the seven root laws $\TT_t$, $\ZZ_p$. It is \emph{closed} if a finite list of node laws with this root law is given such that every one of the $3^{n-1}$ markings is avoided by some law in the list. \Cref{tab:census} gives the numbers. All cases are closed, which is slightly more than property $\PP$ demands.

\begin{table}[ht]
\centering\small
\caption{The census of atoms on at most $17$ vertices, with $7n$ cases for each atom.}\label{tab:census}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & connected quartic graphs & atoms & cases & by colorings & by rational laws\\
\midrule
$5$--$9$ & $26$ & $23$ & $1{,}337$ & $1{,}337$ & $0$\\
$10$ & $59$ & $49$ & $3{,}430$ & $3{,}430$ & $0$\\
$11$ & $265$ & $227$ & $17{,}479$ & $17{,}479$ & $0$\\
$12$ & $1{,}544$ & $1{,}354$ & $113{,}736$ & $113{,}736$ & $0$\\
$13$ & $10{,}778$ & $9{,}722$ & $884{,}702$ & $884{,}702$ & $0$\\
$14$ & $88{,}168$ & $81{,}305$ & $7{,}967{,}890$ & $7{,}967{,}890$ & $0$\\
$15$ & $805{,}491$ & $755{,}643$ & $79{,}342{,}515$ & $79{,}342{,}425$ & $90$\\
$16$ & $8{,}037{,}418$ & $7{,}635{,}677$ & $855{,}195{,}824$ & $855{,}195{,}816$ & $8$\\
$17$ & $86{,}221{,}634$ & $82{,}698{,}184$ & $9{,}841{,}083{,}896$ & $9{,}841{,}083{,}786$ & $110$\\
\midrule
total & & $91{,}182{,}184$ & $10{,}784{,}610{,}809$ & $10{,}784{,}610{,}601$ & $208$\\
\bottomrule
\end{tabular}
\end{table}
\begin{proof}[How the finite check proves this]
\emph{Graphs.} For $n\le9$ the graphs are generated by a short self-contained program. For $n\ge10$ we use \src{geng} from \src{nauty}~\cite{McKayPiperno} to list one representative of every connected simple $4$-regular graph, and exclude graphs with a nontrivial cut of size at most four (at $n=17$, across $1{,}200$ residue classes). As a check, the numbers of labeled graphs $\sum n!/|\mathrm{Aut}|$ agree with an independent recurrence; at $n=17$ the exact total is $28{,}797{,}215{,}441{,}570{,}535{,}960{,}000$ ($27{,}905{,}529{,}590{,}818{,}503{,}624{,}000$ labeled atoms).

\emph{Colorings.} A certificate is an edge coloring as in \cref{def:cert}, with at most two vertices at which the law is not universal (at $n=17$, an optimized first pass with at most one nonroot lift closed $9{,}841{,}064{,}023$ cases and a two-lift fallback closed $19{,}763$ more). The certificates are found by a randomized search that is not trusted. The verifier expands each of them into its three outcomes and tests the definition of a node law in integer arithmetic: parity, connectivity off the root, loads, and the states at all vertices. It then recomputes, for every case, whether each marking is avoided by a \emph{single} certificate of the list. A driver compares the graphs in the certificate stream with the list of atoms and keeps every case that the verifier does not name as covered.

\emph{The remaining $208$ cases.} For $n\le16$, the $98$ residual cases belong to the line graph of the Petersen graph ($90$ cases) and to six graphs of order $16$ obtained from it by deleting two disjoint edges and joining a new vertex to their ends ($8$ cases), closed by $39$ explicit rational node laws. At $n=17$, the $110$ residual cases belong to five atoms ($104,2,2,1,1$ cases respectively) and are closed by explicit universal rational node laws totaling $3{,}517$ weighted outcomes (\src{laws\_n17\_exceptions.json}), verified in exact rational arithmetic.
\end{proof}
What was recomputed for this paper, and what relies on archived output, is stated in \cref{sec:verify}.

\begin{finitelemma}\label{fl:named}
Each of the following is an atom with property $\PP$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item Robertson's graph, the $(4,5)$-cage on $19$ vertices ($\lambda=10$), and the incidence graph of points and lines of $\mathrm{PG}(2,3)$, on $26$ vertices ($\lambda=12$);
\item the $300$-vertex antipodal quotient $Q$ of the $120$-cell ($\lambda=10$, \cref{thm:120}).
\end{enumerate}
\end{finitelemma}
\begin{proof}[How the finite check proves this]
For (a), the census verifier and an independent probability checker accept $209$ and $260$ certificates closing all $133$ and $182$ cases.

For (b), the verifier checks three explicit three-outcome node laws at root $0$ (with doubled-edge counts $(0,1,2)$, $(2,2,2)$ and $(1,2,7)$): the first has root law $\TT_0$ and universal triangle laws at every other vertex (avoiding all markings); the other two have root law $\ZZ_2$, universal laws at every vertex other than $24$, and $\ZZ_2$ respectively $\ZZ_1$ at vertex $24$, so for every marking at least one avoids $\mu(24)$. Transporting these three base laws by $300$ verified automorphisms mapping $0$ to each vertex and $24$ verified automorphisms stabilizing $0$ and realizing all permutations of its four ports supplies every $\TT_t$ and every $\ZZ_p$ at every root and marking, hence full property $\PP$ by~\eqref{eq:six}.
\end{proof}

\paragraph{Chains of six-sums.} An atom with a bicyclic $6$-edge cut has $\kappa=6$. Some of these atoms can be built from small pieces.

A \emph{$6$-sum} deletes a vertex of degree $6$, a \emph{blob}, from each of two multigraphs and joins the six loose ends in pairs. Contracting disjoint triangles of an atom produces such multigraphs; we call them nodes. We use laws on a node with a fixed configuration, which is described at every blob by a finite code, and two laws with matching codes can be glued. The definitions, a certified list of $1{,}670$ nodes, and the proof of the following theorem are in \cref{app:chains}.

\begin{theorem}[computer-assisted]\label{thm:chains}
Let $H$ be a simple graph obtained by joining any number of nodes of \cref{fl:chains} in a chain, blob to blob with arbitrary bijections, with no blob left over. Then $H$ is an atom with property $\PP$.
\end{theorem}
The certificate for \cref{fl:chains} contains $2{,}400{,}913$ exact laws. The list has no node with three blobs, so \cref{thm:chains} concerns chains and neither branching trees nor arbitrary $6$-sums. We call the graphs $H$ of \cref{thm:chains} \emph{certified chains}.

\subsection{Conclusions}\label{sec:proofM}
\begin{proof}[Proof of \cref{thm:M}]
By \cref{thm:reduction} it suffices that every atom in the hierarchy has property $\PP$. The seven items are \cref{thm:census,thm:line,thm:cayley,thm:lambda14,thm:lambda12-51,thm:edgetrans,thm:tower,thm:kappa20,thm:no-adj-hex,thm:chains,fl:named}. Property $\PP$ is a property of one atom at a time, so atoms of different classes may occur at different places of the same hierarchy.
\end{proof}

For the corollary we need one more fact about claw-free graphs. It is a variant of a theorem of Kang, Wang and Shan~\cite{KWS}, and we include a direct proof.

\begin{lemma}\label{lem:clawfree}
A claw-free atom on at least seven vertices is the line graph of a simple cubic graph or a graph $C_k(1,2)$.
\end{lemma}
\begin{proof}
Let $H$ be such an atom and $u$ a vertex. The graph induced on the four neighbors of $u$ has no three independent vertices, since $H$ is claw-free. It has no triangle, since a $K_4$ in $H$ has only four leaving edges. It is not a $4$-cycle, since then $u$ and its neighbors would span at least eight edges and send out at most four. The remaining graphs on four vertices are $2K_2$ and the path $P_4$. In particular every edge of $H$ lies in one or two triangles.

Let $D$ be the set of edges in two triangles. If the neighborhood of $u$ is $2K_2$, no edge at $u$ is in $D$. If it is a path, exactly the edges to its two middle vertices are in $D$, and these two vertices are adjacent. So $D$ is a union of disjoint cycles, and any two vertices at distance two on such a cycle are adjacent. A cycle of length $4$ would span a $K_4$. If there is a cycle of length $k\ge5$, its edges and these chords use all four edges at each of its vertices, so $H=C_k(1,2)$ by connectivity.

Otherwise all components of $D$ are triangles. Call them \emph{central} and consider all other triangles of $H$. An edge of $D$ lies in one central and one other triangle, and an edge outside $D$ lies in one triangle, which is not central. So the non-central triangles partition $E(H)$, with exactly two of them at every vertex. Let $B$ be the graph whose vertices are these triangles and whose edges are the vertices of $H$, each joining its two triangles. $B$ is cubic. It is simple, since two triangles with two common vertices would share an edge. Two vertices of $H$ are adjacent if and only if they lie in a common non-central triangle, so $H=L(B)$.
\end{proof}

\begin{proof}[Proof of \cref{cor:universal}]
Fix a root. If every atom in the hierarchy satisfied one of the conditions in \cref{thm:M}, then $x$ would have gap at most $\frac43$. So some atom $H$ violates all of them. It has at least $18$ vertices and is neither an abelian Cayley graph nor a certified chain. Since all cuts of a $4$-regular graph are even, $\lambda(H)\le12$; by \cref{thm:lambda12-51}, either $\lambda(H)\le10$ or $|V(H)|\ge52$. Moreover $\kappa(H)\le18$ if $|V(H)|\ge22$. It contains an induced claw, because otherwise \cref{lem:clawfree} would make it a line graph of a simple graph or some $C_k(1,2)$, which is a Cayley graph of $\mathbb Z_k$.
\end{proof}
The corollary uses no minimality of the counterexample, and it makes no assertion about the support of $x$ itself, only about a quotient. The bad atom may depend on the root.

\subsection{A second interface: degree cuts and the region \texorpdfstring{$R'$}{R'}}\label{sec:jkw}
Jin, Klein and Williamson~\cite{JKW} glue along $4$-edge cuts with a coarser record, which notes only how the edges that are used \emph{once} are paired. We extend this to hierarchies with atoms. This leads to one condition on single atoms that would imply the four-thirds bound for all half-integral points. There are two guarantees. Condition \textup{(T)} of \cref{def:T} prescribes a pairing at every child, and then the children may be arbitrary. A weaker guarantee, balanced laws at all children, suffices in subtrees of degree cuts with such atoms and singleton leaves; there it covers some atoms with $\lambda=12$ that are not covered by \cref{thm:M}. All classes for which we can verify \textup{(T)} itself are covered by \cref{thm:M}, so the interest lies in the condition.

\paragraph{The region.} The \emph{pattern} of a multigraph with multiplicities in $\{0,1,2\}$ at a $4$-edge boundary is the set of edges used exactly once. For a law on even patterns let $m_j$ be the probability that the pattern is a block of the pairing $j$, and $s$ the probability that it is empty or full. The law is \emph{balanced} if complementary patterns are equally likely. Put
\begin{equation}\label{eq:Rprime}
R'=\bigl\{\text{balanced laws with } m_j+s\ge\third\ (j=0,1,2)\text{ and } s\le\third\bigr\}.
\end{equation}
Since $m_0+m_1+m_2+s=1$, this is a tetrahedron with vertices
\[
\mathsf U:\ m_0=m_1=m_2=\third,\ s=0,\qquad\text{and}\qquad \mathsf V_j:\ m_j=\twothirds,\ s=\third\quad(j=0,1,2).
\]
Call a critical set with at least two children a \emph{cycle cut} if its quotient is a doubled cycle and a \emph{degree cut} if it is an atom. For a cycle cut $C$ with children $a_1,\dots,a_k$ in order let $e(C)$ be the pairing $\{\text{edges at }a_1\mid\text{edges at }a_k\}$ of its boundary. The region $R$ of~\cite{JKW} is a quadrilateral. In the coordinates $(p_1,p_2,p_3,p_4)$, where $p_3=m_{e(C)}$, $p_4=s$ and $p_1,p_2$ belong to the other two pairings, its corners are
\[v_1=(0,\tfrac23,\tfrac13,0),\quad v_2=(0,\tfrac23,0,\tfrac13),\quad v_3=(\tfrac23,0,0,\tfrac13),\quad v_4=(\tfrac13,\tfrac13,\tfrac13,0),\]
and $R\cap R'=\conv(v_2,v_3,v_4)$ for every labeling. The intersection keeps the three indicated vertices, and $R'$ also contains $\mathsf V_{e(C)}$. So $R'$ drops $v_1$ and is symmetric in the three pairings.

\begin{lemma}[Triangle parity]\label{thm:v1}
Let $zab$ be a triangle in an atom, and let $p_z,p_a,p_b$ be the pairings at $z,a,b$ that contain the pair of triangle edges at that vertex as a block. For every law on even multigraphs, if $m_{p_a}+s\le\frac13$ at $a$ and $m_{p_b}+s\le\frac13$ at $b$, then $m_{p_z}+s\ge\frac13$ at $z$.
\end{lemma}
\begin{proof}
For $v\in\{z,a,b\}$ let $y_v=1$ if exactly one of the two triangle edges at $v$ is used once, and $y_v=0$ otherwise. Each triangle edge is counted at two vertices, so $y_z+y_a+y_b$ is even and hence at most $2$. Since the pattern at $v$ is even, $y_v=0$ exactly when it is empty, full or a block of $p_v$, so $\Pr[y_v=0]=m_{p_v}+s$. Therefore $\Pr[y_z=1]\le2-\frac23-\frac23=\frac23$.
\end{proof}

If a child $c$ is a cycle cut, connectivity inside $c$ with loads at most $\frac23$ forces $m_{e(c)}+s\le\frac13$ at $\delta(c)$. Indeed, a proper prefix of the children of $c$ is left by the two boundary edges at $a_1$ and by the two internal edges between consecutive children. All degrees are even, so these four edges have even total multiplicity. By connectivity inside $c$ the total multiplicity of the two internal edges is at least $1$. If the pattern is empty, full or a block of $e(c)$, it is even and hence at least $2$. Its mean is at most $\frac43$, which gives the claim.

In $K_5$ every pair of root edges lies in a triangle, and at $v_1$ some pairing has $m_j+s=0$. For each labeling choose a block $\{za,zb\}$ of this pairing at the root $z$, and let the two endpoint children $a,b$ be cycle cuts whose end pairings are the corresponding triangle pairings, $e(a)=p_a$ and $e(b)=p_b$. Then $m_{p_a}+s\le\frac13$ at $a$ and $m_{p_b}+s\le\frac13$ at $b$, so \cref{thm:v1} excludes the boundary law $v_1$ at $K_5$, for every labeling. Hence the literal region $R$ cannot serve as an interface at degree cuts. Roberts~\cite{Roberts} found this first, by the same parity argument (19 December 2026, file \src{DegreeCuts.md}). He also gives laws on $K_5$ for the triangle $\conv(v_2,v_3,v_4)$, and he reports a Lean proof that a local rule on all atoms with this triangle as region would imply the half-integral four-thirds conjecture. New here are the symmetric region $R'$, its stability under doubled cycles with prescribed pairings, and the results below.

\paragraph{The interface theorem.}

\begin{lemma}\label{lem:ends}
Let $c$ be a child of a critical set $C$, and suppose that both $C$ and $c$ are cycle cuts. In the quotient at $C$ two edges lead from $c$ to each of its two neighbors. Then each end of $c$ carries one edge to each of these neighbors.
\end{lemma}
\begin{proof}
Otherwise one end $c_1$ of $c$ carries both edges to one neighbor, and the other end $c_l$ carries both edges to the other neighbor. As $C$ has at least two children, one of the neighbors is a child $a$ of $C$. The union of $a$ and the end of $c$ joined to it by two edges has boundary $4+4-2\cdot2=4$, so it is tight, and it crosses $c$. But $c$ is critical.
\end{proof}

\begin{lemma}[Cycle step]\label{lem:cyclestep}
Let $C$ be a cycle cut with children $a_1,\dots,a_k$, and let a law in $R'$ on the patterns of $\delta(C)$ satisfy $m_{e(C)}+s=\frac13$. For each $i$ choose a pairing $j_i$ of $\delta(a_i)$ whose blocks contain one edge to each of the two neighbors of $a_i$. Then there is a random choice, conditional on the pattern of $\delta(C)$, of multiplicities in $\{0,1,2\}$ on the edges between the children, such that consecutive children are always joined, all degrees at the children are even, each of these edges has mean at most $\frac23$, and the pattern law of every child $a_i$ is in $R'$ with $m_{j_i}+s=\frac13$.
\end{lemma}
\begin{proof}
By convexity we may assume that the given law is a vertex of the face $m_{e(C)}+s=\frac13$ of $R'$. This face is spanned by $\mathsf U$ and the two $\mathsf V_p$ with $p\ne e(C)$. Call the two edges between $a_i$ and $a_{i+1}$ the $i$-th \emph{link}, let link $0$ be the pair of boundary edges at $a_1$ and link $k$ the pair at $a_k$. Let $\mathcal E$ be the event that the pattern of $\delta(C)$ is empty, full or a block of $e(C)$, and $\mathcal O$ its complement; $\Pr[\mathcal E]=\frac13$.

\emph{Rule on $\mathcal E$.} Each link is in one of two modes: both edges once, or no edge once. In the second mode an inner link uses one of its edges twice, chosen by a fair coin. The modes of links $0$ and $k$ are given. We choose the modes of the inner links by choosing the set $\Delta$ of children at which the mode changes. At a child the pattern is empty or full if the mode does not change, and otherwise the pair of edges to one neighbor.

\emph{Rule on $\mathcal O$.} Each link has exactly one edge that is used once. At an inner link the other edge is not used; at a boundary link multiplicity two is invisible in the pattern. For the boundary links the single edge is given. We choose these edges for the inner links by choosing the set $\Theta$ of children $a_i$ at which the two single edges form a block of $j_i$.

The loads are $\frac13\cdot1+\frac23\cdot\frac12=\frac23$ on every inner edge, by the symmetry shown below. Degrees are even and consecutive children are joined. It remains to choose $\Delta$ and $\Theta$. The parity of $|\Delta|$ is determined on $\mathcal E$: it is even if links $0$ and $k$ have equal modes, that is, if the pattern is empty or full. The parity of $|\Theta|$ is determined on $\mathcal O$ by the pairing of $\delta(C)$ to which the pattern belongs, and it is different for the two pairings other than $e(C)$, since exchanging the two edges of link $k$ exchanges these pairings and changes the last membership. Subject to these parities all sets are possible.
\begin{itemize}
\item \emph{Input $\mathsf V_p$.} On $\mathcal E$ the pattern is always empty or full, and on $\mathcal O$ it always belongs to $p$. If the required parity of $|\Theta|$ is even, let $\Delta=\Theta=\emptyset$. If it is odd, let $\Delta=\{a_1,a_2\}$ and let $\Theta=\{a_1\}$ or $\{a_2\}$ by a fair coin.
\item \emph{Input $\mathsf U$.} On $\mathcal E$ the pattern is always a block of $e(C)$, and on $\mathcal O$ it belongs to one of the two other pairings. Each of them has unconditional probability $\frac13$, hence conditional probability $\frac12$ given $\mathcal O$. Let $\Delta=\{a_1\}$, and let $\Theta$ be $\{a_1\}$ or $\emptyset$ as the parity requires.
\end{itemize}
In all cases $\Pr[\mathcal E,a_i\in\Delta]=\Pr[\mathcal O,a_i\in\Theta]$ for every $i$: both are $0$ or both are $\frac13$. Therefore the pattern law at $a_i$ has
\[
m_{j_i}+s=\Pr[\mathcal O,a_i\in\Theta]+\Pr[\mathcal E,a_i\notin\Delta]=\Pr[\mathcal E]=\third .
\]
For the pairing whose blocks are the pairs of edges to one neighbor, $m+s=\Pr[\mathcal E]=\frac13$ as well. The three sums $m_j+s$ add up to $1+2s$, so the third one is $\frac13+2s\ge\frac13$, and $s\le\Pr[\mathcal E]=\frac13$. Finally, the input is balanced, so the modes, respectively the single edges, of link $0$ are equally likely given the pairing. Our choices of $\Delta$ and $\Theta$ do not depend on them, and complementing the pattern of $\delta(C)$ complements all modes and single edges. So all child laws are balanced, and the two edges of each link have equal load.
\end{proof}

\begin{definition}\label{def:T}
Let $H$ be an atom with root $z$; its other vertices are called children. $(H,z)$ satisfies condition \textup{(T)} if for each of the four laws $\pi\in\{\mathsf U,\mathsf V_0,\mathsf V_1,\mathsf V_2\}$ and each choice of a pairing $j_c$ at every child $c$ there is a law on multiplicity vectors in $\{0,1,2\}^{E(H)}$ with all degrees even such that the restriction to $H-z$ is connected and spanning, the pattern at $z$ has law $\pi$, every edge of $H-z$ has mean at most $\frac23$, and the pattern at every child $c$ has a law in $R'$ with $m_{j_c}+s=\frac13$.
\end{definition}
By convexity \textup{(T)} then holds for every $\pi\in R'$. A critical set $D$ is \emph{balanced-universal} if for every balanced law on the patterns of $\delta(D)$ there is a random filling of the inside, given as a kernel from boundary patterns, with all degrees in $D$ even, the inside connected, and all means inside at most $\frac23$. Single vertices are balanced-universal.

\begin{theorem}[Interface theorem]\label{thm:jkwint}
Fix a root of $G_x$. Suppose that every degree cut either has an atom that satisfies \textup{(T)} at the vertex that represents the outside, or is balanced-universal. Then $x$ has gap at most $\frac43$.
\end{theorem}
\begin{proof}
Give the top set $V(G)\setminus r$ the law $\mathsf U$, and give multiplicity $0$ to the edges at $r$ that are not used once. We work down the hierarchy and maintain the following: every set that is reached has a pattern law in $R'$, and if it is a cycle cut $C$, then $m_{e(C)}+s=\frac13$. This holds at the top, because $\mathsf U$ satisfies it for every pairing.

At a cycle cut apply \cref{lem:cyclestep}. For a child $c$ that is itself a cycle cut choose $j_c=e(c)$, which is allowed by \cref{lem:ends}; choose the other $j_c$ arbitrarily among the pairings allowed in \cref{lem:cyclestep}. At a degree cut whose atom satisfies \textup{(T)} apply \textup{(T)} with $j_c=e(c)$ for the children that are cycle cuts and arbitrary $j_c$ for the others, and discard the multiplicities that its law gives to the edges at the root of the atom. At a balanced-universal set use its kernel, which fills in everything below, and stop there; this is possible since laws in $R'$ are balanced. Each step is a kernel that depends only on the pattern at the boundary, so only the law of this pattern matters and the steps compose. The multiplicity of an edge is decided, and paid for, at the ancestor where its endpoints first separate, or at the top star. A boundary edge used twice does not enter the pattern.

By induction from the bottom the inside of every set is connected. At the top $r$ has exactly two single edges. So the result is a connected spanning even multigraph in which every edge has mean at most $\frac23$, and \cref{lem:tourlaw} applies.
\end{proof}

\begin{conjecture}\label{conj:T}
Every atom satisfies \textup{(T)} at every root. By \cref{thm:jkwint} this would imply that every half-integral point has gap at most $\frac43$.
\end{conjecture}

For the uniform root demand $\mathsf U$, a short Nash-Williams--Tutte partition argument recovers all $\lambda(H)/2$ edge-disjoint spanning trees off the root with zero loss from deleting $r$.

\begin{theorem}[Zero-root-loss tree packing]\label{thm:zrl}
Let $H$ be an atom with $\lambda(H)\ge2k\ge6$ (for any finite lower bound $2k$ on cyclic cuts), let $r\in V(H)$ be a root, and let $O$ be any $2$-factor of $H$. Deleting $r$ turns the cycle $C_0$ of $O$ containing $r$ into a path $P_0=C_0-r$ while leaving all other cycles $C_1,\dots,C_{c-1}$ of $O$ intact. Contracting $P_0,C_1,\dots,C_{c-1}$ in $H-r$ yields a multigraph $H'_O$ on $(H-O)\setminus\delta(r)$ that contains $k$ edge-disjoint spanning trees.
\end{theorem}
\begin{proof}
If $c=1$, the empty set supplies $k$ trivial spanning trees. Otherwise let $\mathcal P=\{A_1,\dots,A_p\}$ be any partition of $V(H'_O)$ into $p\ge2$ nonempty parts with $P_0\in A_1$. Lift $\mathcal P$ to a partition $\tilde{\mathcal P}=\{\tilde A_1,\dots,\tilde A_p\}$ of $V(H)$ by setting $\tilde A_1=\{r\}\cup\bigcup_{X\in A_1}V(X)$ and $\tilde A_j=\bigcup_{X\in A_j}V(X)$ for $j\ge2$. Each $\tilde A_j$ contains a cycle of $O$ (for $j=1$, the cycle $C_0$), and so does $V(H)\setminus\tilde A_j$, whence $|\delta_H(\tilde A_j)|\ge2k$ for every $j$. Every edge of $O$ lies inside a single part $\tilde A_j$, so $e_{H-O}(\tilde{\mathcal P})=\frac12\sum_{j=1}^p|\delta_H(\tilde A_j)|\ge kp$. Since $H-O$ is a $2$-factor, deleting $\delta(r)$ removes at most two crossing edges, giving
\[e_{H'_O}(\mathcal P)\ge kp-2=k(p-1)+(k-2)\ge k(p-1)\]
because $k\ge3$. By the theorem of Nash-Williams and Tutte~\cite{NashWilliams,Tutte}, $H'_O$ contains $k$ edge-disjoint spanning trees.
\end{proof}

\begin{corollary}\label{cor:zrl}
Let $H$ be an atom with $\lambda(H)\ge12$ and root $r\in V(H)$. If $\lambda=\infty$, every $2$-factor is Hamiltonian and no tree edges are needed.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every Eulerian orientation $D$ of $H$ with arc partition $A(D)=F_1\sqcup F_2$ into two directed $2$-factors, choosing $O\in\{F_1,F_2\}$ uniformly and doubling a uniform spanning tree among the $\lambda(H)/2$ trees of \cref{thm:zrl} produces an even multigraph on $H$ (keeping the two root singles when checking even degrees) whose restriction to $H-r$ is connected and spanning, with balanced child states consisting of one incoming and one outgoing edge and expected inner load at most $\frac12+\frac2{\lambda(H)}\le\frac23$.
\item If $H$ is $4$-edge-colorable (in particular, if $H$ is bipartite), choosing $O$ uniformly among its six bichromatic $2$-factors and doubling a uniform tree of \cref{thm:zrl} establishes the $\mathsf U$ demand of condition \textup{(T)} (keeping the two root singles for full-graph parity, with the restriction to $H-r$ connected and spanning), with universal child law $\mathsf U$ at every child $c\ne r$ and expected inner load at most $\frac23$.
\end{enumerate}
\end{corollary}
\begin{proof}
In both parts every inner edge lies in $O$ with probability $\frac12$, and when $e\notin O$ it lies in the doubled tree with conditional probability at most $\frac1k=\frac2{\lambda(H)}$, giving expected load at most $\frac12+2\cdot\frac12\cdot\frac2{\lambda(H)}=\frac12+\frac2{\lambda(H)}\le\frac23$. In (b), the six bichromatic $2$-factors give each of the six edge pairs at every vertex probability $\frac16$, which is $\mathsf U$.
\end{proof}
Note that \cref{cor:zrl}(b) establishes only the $\mathsf U$ demand of \textup{(T)}: for pure $2$-factors every vertex has $s=0$, so the only child law in $\KK_\mu$ is $\mathsf U$; realizing $\mathsf V_j$, $\side(\alpha)$ or $\TT_t$ therefore requires full-star states or non-$2$-factor packings.

\begin{remark}[Evidence and partial results]\label{rem:T}
The following statements are proved, or certified by exact computation, in the archive (\cref{sec:verify}). We do not use them elsewhere.
\begin{enumerate}[label=\textup{(\alph*)}]
\item All $1{,}653$ atoms on at most $12$ vertices satisfy \textup{(T)} at every root. The certificate consists of exact laws for $60{,}356$ inputs, four for each of $15{,}089$ rooted atoms up to symmetry, and covers all assignments $c\mapsto j_c$. For these atoms the bound $\frac43$ itself also follows from the nested theorem of Roberts~\cite{Roberts}.
\item Doubled edges are needed: for $K_5$, input $\mathsf V_0$ and one choice of the pairings $j_c$, an exact Farkas certificate of value $\frac59>0$ shows that no law with multiplicities in $\{0,1\}$ on $H-z$ has the required properties.
\item If $\lambda(H)\ge12$ and $|V(H)|\ge10$, then for every balanced law at the root $z$ there is an even law, connected and spanning off $z$, with means at most $\frac23$ on $H-z$ and balanced laws at all children (\src{interface/S22\_PROOFS.md}, Theorem~6). The single edges are a factor of $H-z$ with degree $1$ at two or none of the neighbors of $z$ and $2$ elsewhere, or its complement, with a correction at one vertex in a bipartite exceptional case, and the doubled connectors come from a fractional tree packing. So a degree cut with such an atom is balanced-universal if all sets below it are such degree cuts or single vertices. This guarantee fixes no pairing at a child, so it does not imply \textup{(T)}.
\item Let $H$ be an atom with $|V(H)|\ge10$ and $\lambda(H)\ge24$. Then $H$ satisfies \textup{(T)} at every root (\src{interface/S25\_PROOFS.md}, Sections 1--5). The shortest-cycle argument in \cref{lem:count} gives girth at least $12$, so the two depth-five trees at an edge give $|V(H)|\ge2\sum_{i=0}^53^i=728$. Equality holds for the incidence graph of the generalized hexagon of order $3$, which has girth $12$ and $\lambda=24$: cuts with two large shores are bounded below by means of the second largest adjacency eigenvalue, which is $3$, and small shores by the girth. The atom $K_5$ has $\lambda=\infty$ and satisfies \textup{(T)} separately by (a). The census in (a) stops at order $12$, and together with the larger examples in the archive with $\lambda=10$, $12$ and $16$ it lies outside this argument and does not test it. The result is an existence statement. Conditional on a construction, choose the single edges uniformly among six sets, of the form $f$, $g$, $f\,\triangle\,g$ and complements; a separation argument then mixes constructions. This device appears earlier in \src{RootDivisions.md} of~\cite{Roberts}, where $f$ and $g$ come from Hamilton decompositions; here they come from parity corrections on two coupled spanning trees. The estimates in this argument leave no room at $\lambda=24$.
\end{enumerate}
\end{remark}

\section{Short half-cycles, rings and polygon networks}\label{sec:poly}

This section proves \cref{thm:main-poly}. We begin with a normal form, which shows that points whose support is cubic, with one unit edge and two half-edges at every vertex, are as hard as all half-integral points. For such points the half-edges form disjoint cycles, the \emph{polygons}. The bound $\frac43$ then depends on the lengths of the polygons and on the way in which unit paths connect them. Triangles, squares and up to two pentagons can be handled by one matching argument (\cref{sec:short}). The same idea fails for hexagons (\cref{sec:star}). For rings and for networks of polygon pairs we use instead that only a bounded amount of information passes from one part to the next (\cref{sec:rings,sec:networks}).

\subsection{A bipartite cubic normal form}\label{sec:bip}
For a cubic graph $K$ with a perfect matching $M$ let $x_{K,M}$ be $1$ on $M$ and $\frac12$ on the $2$-factor $E(K)\setminus M$.

\begin{theorem}\label{thm:A}
For every loopless $4$-regular $4$-edge-connected multigraph $G$ on $n\ge3$ vertices there are a connected simple bipartite cubic graph $K$ on $2n$ vertices and a perfect matching $M$ of $K$ with $x_{K,M}\in\SEP(2n)$ and $K/M=G$, such that every tour law on $K$ with loads at most $\rho\,x_{K,M}$ induces a tour law on $G$ with loads at most $\rho/2$. The pair $(K,M)$ is found in linear time. Consequently, for every $\rho\ge1$, all half-integral points have gap at most $\rho$ if and only if this holds for the points $x_{K,M}$ with $K$ simple, bipartite and cubic.
\end{theorem}
\begin{proof}
\emph{Construction.} Since $n\ge3$ and all cuts have at least four edges, an edge of $G$ has at most two parallel copies: three copies between $u$ and $v$ would leave only two edges at $\{u,v\}$. Orient the two copies of each parallel pair in opposite directions. The remaining edges form a graph with even degrees, which has an Eulerian orientation. Together this gives an orientation of $G$ with in-degree and out-degree $2$ everywhere, in which no two parallel copies have the same direction.

Replace each vertex $v$ by two vertices $v^+,v^-$ joined by an edge of $M$, and each arc $u\to v$ by an edge $u^+v^-$ outside $M$. The graph $K$ is cubic, and it is bipartite with classes $\{v^+\}$ and $\{v^-\}$. It is simple because parallel arcs $u\to v$ do not occur and $G$ has no loops. Contracting $M$ gives $G$, so $K$ is connected.

\emph{Feasibility.} We show $x_{K,M}(\delta(W))\ge2$ for every nonempty proper $W\subset V(K)$. If $\delta(W)$ contains no edge of $M$, it is a cut of $G$ and has value at least $4\cdot\frac12$. If it contains two or more edges of $M$, the value is at least $2$. Suppose it contains exactly one. Then $|W|$ is odd, and since $K$ is cubic $|\delta(W)|$ is odd too, so $\delta(W)$ contains an even number of edges outside $M$. This number is not $0$, because a cubic bipartite graph has no bridge: if $W$ has $p$ and $q$ vertices in the two classes and $|\delta(W)|=1$, then $3p$ and $3q$ differ by exactly $1$, which is impossible. So the value is at least $1+2\cdot\frac12=2$. The degree equations hold since $1+\frac12+\frac12=2$.

\emph{Transfer.} Contracting $M$ turns a tour on $K$ into a connected spanning even multigraph on $G$, and the loads on the edges outside $M$, which are at most $\rho/2$, are unchanged. The last statement follows from \cref{lem:tourlaw}. An Eulerian orientation takes linear time, and so does the rest of the construction.
\end{proof}

Reductions of this kind are known. Carr and Vempala~\cite{CarrVempala} reduce to points whose half-edges form a Hamilton cycle, one of the fundamental classes of Boyd and Seb\H{o}~\cite{BoydSebo}. Haddadan and Newman~\cite{HaddadanNewmanESA,HaddadanNewman} work with cyclic points, whose support is a subdivided cubic graph with odd half-cycles allowed. Roberts~\cite{Roberts} reports a Lean proof (\src{UniformBound.lean}, 18 December 2026) that for half-integral points one may assume a simple bipartite \emph{$4$-regular} support. Wang~\cite{Wang} has a reduction to bipartite cubic supports for the general problem. \Cref{thm:A} is a short direct version that transfers tour laws point by point. It shows that bipartiteness of the support gives no simplification.

\subsection{Triangles and squares}\label{sec:short}
Let the half-edges of $x$ form disjoint triangles, squares and pentagons; pentagons enter in \cref{sec:pent}. The other positive entries of $x$ are $1$, and the unit edges form paths that join the polygons. If there are no half-edges, $x$ is a Hamilton cycle. Otherwise suppress the interiors of the unit paths and price each resulting edge, called a \emph{corner}, by the sum along its path. Every vertex of a polygon is the end of one corner, so this gives a cubic multigraph $K$ with a perfect matching $M$ of corners. Its cuts lift to cuts of the same value, so all cuts of $K$ have value at least $2$.

\paragraph{The truncation.} We pass to a smaller cubic multigraph $J$ whose perfect matchings tell us which corners to double. In each square $s$ let $A_s$ be the cheaper pair of opposite edges, its two \emph{ends}, and $B_s$ the other pair, its two \emph{sides}, so that $c(A_s)\le c(B_s)$. Contract each end to a node and merge the two sides into one edge of $J$, called a \emph{band}. Contract each triangle to a node with its three corners. Then $J$ is connected and cubic. It has no bridge, because a bridge corner would be a cut of $K$ of value $1$, and so would a bridge band, which stands for two half-edges.

\begin{lemma}[Rooted tour law]\label{lem:trilaw}
Suppose that there are no pentagons and that $J$ is connected and bridgeless, and optionally mark a corner $\varrho$. There is a law on tours $T$ of $K$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each corner is doubled with probability $\frac13$ and otherwise single, and each half-edge is used at most twice.
\item For each square $s$ there is $t_s\ge0$ such that $\E\,T_e\le\frac23+t_s$ for $e\in A_s$ and $\E\,T_e\le\frac23-t_s$ for $e\in B_s$.
\item At each triangle exactly one corner is doubled, and the tour uses exactly the two triangle edges at the vertex of that corner, once each.
\item If $\varrho$ is doubled, deleting both copies leaves a connected spanning graph.
\end{enumerate}
\end{lemma}
By (ii) the expected price of a square is at most $\frac23c(s)+t_s\bigl(c(A_s)-c(B_s)\bigr)\le\frac23c(s)$. By (iii) every triangle edge has mean $\frac23$, and corners have mean $\frac43$. So the expected price is at most $\frac43\,c\cdot x$.

\begin{proof}
We use induction on the number of nodes of $J$. For related gluing of tour laws across tight cuts with three edges see Haddadan and Newman~\cite{HaddadanNewmanESA}; here the two sides share a single multiplicity.

\emph{Two-corner cut.} Suppose two corners form a cut of $J$. Its shores are connected and consist of whole bands and triangles. Close each shore by a virtual corner joining its two exposed vertices; this keeps the graph connected and bridgeless. If $\varrho$ lies in a shore, call this the first shore and keep the mark there. If $\varrho$ is one of the two cut corners, mark the virtual corner of the first shore instead. Always mark the virtual corner of the second shore. Couple the two inductive laws by drawing the common multiplicity $k$ of the virtual corners, $k=1$ with probability $\frac23$ and $k=2$ with probability $\frac13$, and then sampling both sides conditionally on $k$. Delete all virtual copies and use each cut corner $k$ times. Degrees and all marginals are preserved. If $k=1$, neither deletion disconnects, since a connected even graph has no bridge. If $k=2$, the second remainder is connected by (iv), so it replaces the virtual connection of the first side. The same argument gives (iv) for a mark inside the first shore. If $\varrho$ is a cut corner and doubled, both virtual corners can be deleted, and the other cut corner joins the two remainders.

\emph{A single band.} If $J$ has only two nodes, joined by a band and two corners, then the two corners and the two ends of the square form a $4$-cycle. Take it once with probability $\frac23$ and twice with probability $\frac13$. Here $t_s=\frac23$, and all properties hold.

From now on $J$ has no two-corner cut and is not a single band. Then $\varrho$ does not join the two ends of one band, since otherwise the other two corners at these ends would form a two-corner cut or be equal.

\emph{1. Matching.} By Edmonds' theorem~\cite{EdmondsPM} draw a perfect matching $P$ of $J$ that contains every edge with probability $\frac13$; odd cuts have at least three edges since $J$ is bridgeless. Every $3$-edge cut meets $P$ in an odd number of edges with mean $1$, hence always in exactly one. Double the corners in $P$ (type D) and take the others once (type S). A band in $P$ is \emph{neutral}, any other band \emph{active}. Each end $h$ of an active band has exactly one D corner; let $\delta(h)$ be the side at whose vertex it is attached. Each triangle has exactly one D corner.

\emph{2. Directions.} Active bands and D corners alternate along disjoint cycles and paths, and the paths end at triangles. Direct each of them by a fair coin and then, if a corner $\varrho$ is marked, direct every active band at $\varrho$ away from $\varrho$. We say that a band directed from $v$ to $h$ has its \emph{tail} at $v$ and its \emph{head} at $h$. A D corner with a head at both ends is a \emph{sink}. Only a reversed band can create one. So there are at most two sinks. If $\varrho$ is of type D, then the bands at $\varrho$ are consecutive on one cycle or path, at most one of them was reversed, $\varrho$ has no head, and there is at most one sink.

\emph{3. Forest and tree.} Contract the cycles of $J-P$. The edges of the resulting graph $Q$ are those of $P$. Fix, as a function of $P$ only, a maximal forest $\Phi$ of neutral bands in $Q$, and contract it to get $W$. Every other neutral band is a loop of $W$. So a nontrivial cut of $W$ is a cut of $J$ that is contained in $P$ and consists of corners. It has more than one edge, since $J$ is bridgeless, more than two, since there is no two-corner cut, and not three, since $P$ meets every $3$-edge cut once. Hence it has at least four. Delete the sinks and, if it is of type D, the corner $\varrho$; these are at most two edges. A partition of $V(W)$ into $k\ge2$ parts is still crossed by at least $\frac12\cdot4k-2=2(k-1)$ edges. By the theorem of Nash-Williams and Tutte~\cite{NashWilliams,Tutte} the rest of $W$ contains two edge-disjoint spanning trees. Let $Y$ be one of them, chosen by a fair coin. Then every D corner is in $Y$ with conditional probability at most $\frac12$.

\emph{4. Routing.} At a neutral band use its two ends once if it is not in $\Phi$, and its two sides once if it is. On an active band from $v$ to $h$ use the end edge at $v$ and the side $\delta(v)$ once. Use the end edge at $h$ once if $\delta(h)=\delta(v)$; otherwise call this head \emph{mismatched}. At a D corner that is not a sink use its mismatched head edge twice if the corner belongs to $Y$, and not at all otherwise. At a sink with one mismatched head omit the head edge; if both heads are mismatched, use one head edge twice, chosen by a fair coin, and omit the other. At a triangle use the two edges at the vertex of the D corner once. No other half-edges are used.

\emph{5. Parity.} The vertices of a neutral band have degree $2$. At a tail and at a head that is not mismatched, the vertex of the D corner has degree $4$ and the other one degree $2$. At a mismatched head whose edge is used $j\in\{0,2\}$ times, both have degree $2+j$. At a triangle the degrees are $4,2,2$.

\emph{6. Connectivity.} Suppose first that all neutral bands use their two ends. Then every cycle of $J-P$ lifts to a closed trail: it passes S corners, crosses the end edges of neutral bands, runs through an active band along the tail edge, the chosen side and, if not mismatched, the head edge, and passes a triangle through the vertex of its D corner. These trails are disjoint, and they miss exactly the D vertices of mismatched heads. Now perform the swaps of $\Phi$ one after another. The two end edges of such a band lie in different components at that moment, because $\Phi$ is a forest. Removing one edge from each of these connected even graphs leaves them connected, and the two sides join them. Afterwards the components correspond to the vertices of $W$. Next insert the corners of $Y$, twice each, together with the doubled head edge at a missed end vertex; this is available because corners of $Y$ are not sinks. Since $Y$ is a spanning tree, the result is connected. Finally insert the remaining D corners with their doubled head edges. Each of them has at least one end that is already attached: a corner that is not a sink has at most one head, and at a sink the rule in step 4 provides an attached end. So all missed vertices are covered. If $\varrho$ is of type D, leave it out in the last step. It is not in $Y$ and has no head, so its two ends are covered already. This proves (iv).

\emph{7. Means.} A triangle edge is omitted exactly if the opposite corner is of type D, which has probability $\frac13$. For a square let $q_s=\Pr[s\in\Phi]\le\frac13$. A given corner at the band is of type D with probability $\frac13$, and then the band is active. The tail of a band is chosen by a fair coin independent of $P$, or, if a mark is present, it is the fixed end at $\varrho$. In both cases the joint probability that the band is active and a given side is chosen is $\frac13$. So each side has mean $\frac13+q_s$. An end edge is used once at a neutral band outside $\Phi$, which has probability $\frac13-q_s$. At an active band its conditional mean is at most $1$: this is clear at a tail and at a head that is not mismatched, a mismatched head at a corner that is not a sink has mean at most $2\cdot\frac12$, and the rule at sinks gives at most $1$. So the mean is at most $\frac13-q_s+\frac23=1-q_s$. Hence (ii) holds with $t_s=\frac13-q_s$.
\end{proof}

A \emph{square point} is a point whose half-edges form disjoint squares. Boyd and Seb\H{o}~\cite{BoydSebo} proved the bound $\frac{10}7$ for these points and gave examples, the $k$-donuts, whose gap tends to $\frac43$. The first proof of the bound $\frac43$ that we know of is reported by Roberts~\cite{Roberts} in Lean (19 December 2026, \src{SquareFourThirds.lean}); mixtures of triangles and squares followed the same day (\src{MixedFourThirds.lean}). \Cref{lem:trilaw} gives a self-contained proof on paper for both classes.

It is not contained in the theorem of~\cite{JKW}. Take the plane graph $K_4$, replace every edge by a square whose two sides run along the edge without a twist, and at each vertex join successive ends in the cyclic order by corners. In $G_x$ each of the $12$ corners is a pair of parallel edges, and contracting each doubled corner in $G_x$ gives the cuboctahedron. This is the line graph of the cube and hence an atom (\cref{lem:lineatom}). No $4$-edge cut crosses the cut around a doubled corner. Otherwise, by \cref{lem:splitorder}(a), the vertices outside this corner would fall into two parts joined by only two edges, each part sending two edges to a different end of the corner. If no other corner is divided, contracting the corners shows a set of vertices of the cuboctahedron, neither empty nor everything outside one vertex, with four leaving edges, two of which go to that vertex. The cuboctahedron is an atom, so this set is a single vertex, which would have two parallel edges. If a second corner is divided, it uses both of the two edges, and the cuboctahedron would become disconnected after deleting two vertices or have a pair of parallel edges; both are impossible, see the proof of \cref{lem:critical}. So the doubled corners are critical, and for every root the cuboctahedron occurs as a quotient in the hierarchy.

\subsection{Up to two pentagons}\label{sec:pent}
A pentagon has an odd number of edges, so it cannot be cut into ends and sides. We replace it by a path of three nodes and use a different route for each of the three edges of $P$ at this path.

\paragraph{Truncation, rotation and routes.} Write the edges of a pentagon with vertices $1,\dots,5$ as
\[L=12,\quad b=23,\quad R=34,\quad y=45,\quad z=51,\]
and replace it by a path of three nodes $h_L,o,h_R$: the node $h_L$ carries the corners at $1,2$, the node $h_R$ those at $3,4$, and $o$ the corner at $5$. The two edges $h_Lo$ and $oh_R$ are called \emph{arms}. Squares and triangles are treated as before. The resulting graph $J$ is connected, cubic and bridgeless: a bridge arm would separate two consecutive vertices of a pentagon from the rest by two half-edges, a cut of value $1$.
Let edge letters also denote prices. We may name the vertices of each pentagon so that
\begin{equation}\label{eq:pentrot}
L+y\le b+z\qquad\text{and}\qquad R+z\le b+y .
\end{equation}
Indeed, list the prices cyclically as $c_0,\dots,c_4$, starting at a candidate for $b$, and put $\Delta_i=(c_{i+1}+c_{i+3})-(c_i+c_{i+2})$ with indices modulo $5$. The $\Delta_i$ sum to $0$. Stepping by two visits all indices, so there is $j$ with $\Delta_j\le0\le\Delta_{j+2}$, and $c_j$ in the role of $b$ gives~\eqref{eq:pentrot}.

A perfect matching $P$ of $J$ contains at each pentagon exactly one of the center corner and the two arms. \Cref{tab:pent} lists the edges used, where an \emph{end edge} is $L$ at $h_L$ and $R$ at $h_R$; an end is \emph{active} if one of its two corners is D.

If the end edge is omitted, exactly the vertex of the D corner is missed. It can be repaired by using the end edge twice. In every row all degrees are even, vertex $5$ is covered, and the S corners are linked in pairs: for the center corner the two S corners are linked; for the left arm outside $\Phi$ the corners at $1,2$ are linked, and the center with the S corner on the right; for the left arm in $\Phi$ the center is linked to $1$, and $2$ to the S corner on the right. So putting an arm into $\Phi$ exchanges the ends of two links, as for a band.

\paragraph{The induction.} When a two-corner cut separates two pentagons, neither side can offer the strong deletion property (iv) of \cref{lem:trilaw} unconditionally. It suffices that in each outcome one of the two sides offers it. A shared fair bit decides which one. We allow marked corners, each with a label in $\{0,1\}$, distinct marks having distinct labels, such that
\begin{equation}\label{eq:obl}
\#\text{pentagons}+\#\text{marks}\le2 .
\end{equation}
Throughout, $K$ satisfies the subtour inequalities.

\begin{lemma}\label{lem:pentlaw}
Under~\eqref{eq:obl} there is a law on pairs $(T,B)$ of a tour of $K$ and a fair bit $B$ with the following properties. Conditionally on either value of $B$, each corner is doubled with probability $\frac13$ and otherwise single. Unconditionally, triangles and squares satisfy the bounds of \cref{lem:trilaw}, and the expected price of each pentagon is at most $\frac23$ of its price. If a marked corner is doubled and its label equals $B$, deleting both copies leaves a connected spanning graph.
\end{lemma}
The proof is an induction as for \cref{lem:trilaw} and is given in \cref{app:pent}. In an irreducible piece a D corner may now be missed at both ends, since an active end of a pentagon can behave like a head. We call this a collision. At most two D corners have to be kept out of the trees because of collisions and marks, and this is exactly what the argument in step 3 of \cref{lem:trilaw} allows. A collision is repaired at one of its two ends, chosen by a fair coin, and a missed end of a mark according to the bit $B$.

\begin{theorem}\label{thm:short}
Let all positive entries of $x\in\SEP(n)$ be $\frac12$ or $1$, and let the edges of value $\frac12$ form disjoint triangles, squares and at most two pentagons. For every rational $c\ge0$ on the support a connected spanning even multigraph of cost at most $\frac43\,c\cdot x$ is found in deterministic polynomial time. It uses each unit path once or twice and each half-edge at most twice.
\end{theorem}
\begin{proof}
If $x$ is integral, return the unit cycle. Otherwise apply \cref{lem:trilaw} without a mark, or \cref{lem:pentlaw} without marks. The corners cost $\frac43c(M)$ in expectation and the polygons at most $\frac23$ of their price. Expanding each corner along its path preserves parity, connectivity and cost. It remains to list a suitable law explicitly. This takes five steps.
\begin{enumerate}[label=\textup{\arabic*.}]
\item \emph{Pieces.} Test all pairs of corners for being a cut of $J$ and split along those that are. Both children are smaller, and their node numbers add up to that of $J$, so there are linearly many irreducible pieces. The rotation in~\eqref{eq:pentrot} is found by testing five cases.
\item \emph{Matchings.} In each piece write $\frac13\ind$ as a convex combination of perfect matchings. This is a linear system whose columns are the perfect matchings. Its dual is separated by a weighted perfect matching computation, so the ellipsoid method finds polynomially many sufficient columns, and a basic solution has rational weights of polynomial length~\cite{GLS}. For each matching compute $\Phi$ and $W$. The two trees depend on the excluded corners and are chosen only after step 3, again by matroid union.
\item \emph{Orientations.} For each matching walk along the cycles and paths of active bands and D corners, fix a direction system and its reverse, and apply the overrides described in \cref{app:pent}. There is no search over orientations: paths with one risk and at least one band are divided evenly between the two systems.
\item \emph{Outcomes.} The bounds on the means use only that the choice is fair at each band, corner or collision separately. So one bit for the direction system, one for the tree, one for all ties at sinks and collisions, and the label bit $B$ suffice, that is at most $2^4$ outcomes for each matching. For each orientation the sinks, collisions and marks are known, and the two trees avoiding the excluded corners are computed then.
\item \emph{Couplings.} At a two-corner cut the two laws are coupled within each of the four cells $(B,k)$, whose masses are $\frac13$ for $k=1$ and $\frac16$ for $k=2$. In a cell list the outcomes of both sides in some order and repeatedly match the smaller of the two current masses, subtracting it from both. This preserves both laws, and the number of outcomes is at most the sum of the two numbers. All masses have the product of the denominators of the pieces as a common denominator, up to a constant factor for each piece. So the support and the encoding length stay polynomial.
\end{enumerate}
Finally return a cheapest multigraph in the support of the law.
\end{proof}
The bound $\frac43$ for triangles and squares with one pentagon, and for triangles with two pentagons, is due to Roberts~\cite{Roberts} (19 and 26 December 2026). For triangles, at least two squares and exactly two pentagons that library lists it as open in general (file \src{SquarePoints.md}, at the cited commit).

\paragraph{Three and four pentagons via missed-endpoint capacity and laminar $4$-cut avoidance.}
In \cref{lem:trilaw,lem:pentlaw}, every non-collision D corner $e\in E(W)$ was capped at $\Pr[e\in Y]\le\frac12$. Keeping track of the number $m(e)\in\{0,1,2\}$ of \emph{missed endpoints} of $e$ (each end is missed if it is a missed active end of a pentagon in \cref{tab:pent}, or a mismatched head of an active band) sharpens this capacity: a zero-miss corner ($m(e)=0$) doubles no half-edge at either end, so it supports spanning-tree marginal up to $u(e)=1$; a single-miss corner ($m(e)=1$) supports $u(e)=\frac12$; and a collision ($m(e)=2$) requires $u(e)=0$. Hence $2u(e)=2-m(e)\in\{0,1,2\}$.

\begin{lemma}[Missed-endpoint capacity]\label{lem:miss-cap}
Let $W_u$ be obtained from $W$ by replacing each edge $e\in E(W)$ with $2-m(e)$ parallel copies. Then $W$ admits a distribution on spanning trees $Y$ with $\Pr[e\in Y]\le u(e)$ for all $e\in E(W)$ (in fact a fair coin between two edge-disjoint spanning trees of $W_u$) if and only if for every $k$-partition $\mathcal P$ of $V(W)$ ($k\ge2$),
\[
2\,|\delta_W(\mathcal P)|-\sum_{e\in\delta_W(\mathcal P)}m(e)\ \ge\ 2(k-1).
\]
\end{lemma}
\begin{proof}
For necessity, every spanning tree crosses any $k$-partition $\mathcal P$ at least $k-1$ times; taking expectations, bounding by $\sum_{e\in\delta_W(\mathcal P)}u(e)$ and multiplying by $2$ yields the inequality. For sufficiency, this is the Nash-Williams--Tutte criterion~\cite{NashWilliams,Tutte} applied to $W_u$: two edge-disjoint spanning trees of $W_u$ exist if and only if every $k$-partition crosses at least $2(k-1)$ copies, and choosing one of the two uniformly uses $e$ with probability at most $(2-m(e))/2=u(e)$. They are found in deterministic polynomial time by matroid union.
\end{proof}

Without squares, the only missed ends are active ends of pentagons (at most two per pentagon), so $\sum m(e)\le2p$ for $p$ pentagons. On a $4$-edge-connected $W$ (no $2$-corner cut), $4k-6\ge2k-2$ for all $k\ge2$, immediately settling $C_3+\le3\,C_5$ whenever $J$ has no $2$-corner cut separating two pentagons from one (any $(3,0)$ $2$-corner cut reduces inductively via \cref{lem:trilaw}). Similarly, if $W$ is $5$-edge-connected, $2\lceil5k/2\rceil-8\ge2k-2$ for all $k\ge2$, settling $C_3+\le4\,C_5$.

To make $W$ $5$-edge-connected in the presence of arbitrary squares, we need the uniform-$\frac13$ matching law on $J$ to avoid taking all four edges of nontrivial $4$-corner cuts. Kaiser and \v{S}krekovski~\cite{KaiserSkrekovski} proved that every bridgeless cubic graph has a $2$-factor meeting every $3$- and $4$-edge cut, i.e.\ a single perfect matching $P$ with $|P\cap C|\le2$ on every $4$-edge cut $C$, and Boyd, Iwata and Takazawa~\cite{BoydIwataTakazawa} gave a polynomial-time algorithm and polyhedral characterization for such $2$-factors. Decomposing the uniform vector $\frac13\ind$ into such matchings cannot hold for all $4$-edge cuts simultaneously when they cross (banning saturation of all $4$-cuts fails on $12$ of $24$ wirings of two copies of $K_{3,3}-2e$), but it holds unconditionally for every laminar family of $4$-edge cuts.

\begin{theorem}[Laminar $4$-cut avoidance]\label{thm:laminar4}
Let $J$ be a bridgeless cubic multigraph and let $\mathcal L$ be a laminar family of $4$-edge cuts of $J$ whose shores are all connected. Then
\[
\tfrac13\ind\ \in\ \conv\bigl\{\ind_P : P\in\mathcal{PM}(J),\ |P\cap C|\le2\text{ for every }C\in\mathcal L\bigr\},
\]
and a polynomial-support rational convex combination realizing $\frac13\ind$ can be computed in deterministic polynomial time.
\end{theorem}
\begin{proof}
Discard any cut with a $2$-vertex shore (a single edge, where every matching already meets the cut in $0$ or $2$ edges); every remaining cut in $\mathcal L$ has even shores of size at least $4$. Induct on $|\mathcal L|$, the base case $\mathcal L=\emptyset$ being Edmonds' theorem~\cite{EdmondsPM}. Pick $C=\{e_1,e_2,e_3,e_4\}=\delta_J(A)\in\mathcal L$ with connected shores $A$ and $B=V(J)\setminus A$, and partition $\mathcal L\setminus\{C\}$ into $\mathcal L_A$ inside $A$ and $\mathcal L_B$ inside $B$. Form three smaller cubic closures $J_A^{(1)},J_A^{(2)},J_A^{(3)}$ by replacing $B$ with a new edge $f=b_1b_2$ attaching $\{e_1,e_2\},\{e_1,e_3\},\{e_1,e_4\}$ respectively at $b_1$ and the complementary pair at $b_2$. Each $J_A^{(i)}$ is bridgeless (a bridge at $f$ would disconnect $A$) and preserves connected shores for $\mathcal L_A$.

Let $\mathcal F_A$ be the set of boundary distributions of $P\cap C$ (with $|P\cap C|\in\{0,2\}$) induced by $\mathcal L_A$-avoiding convex combinations of partial matchings on $A$ with marginals $\frac13$ on $E(A)\cup C$. Writing $x_{ij}=\Pr[P\cap C=\{e_i,e_j\}]$, the four equations $\sum_{j\ne i}x_{ij}=\frac13$ force $x_{12}=x_{34}=p_1$, $x_{13}=x_{24}=p_2$, $x_{14}=x_{23}=p_3$ with $p_1+p_2+p_3=\frac13$ and $\Pr[P\cap C=\emptyset]=\frac13$. Thus $\mathcal F_A$ and $\mathcal F_B$ are compact convex subsets of the closed triangle $\Delta=\{(p_1,p_2,p_3)\ge0:p_1+p_2+p_3=\frac13\}$. By induction, $J_A^{(i)}$ has an $\mathcal L_A$-avoiding law; because no matching of $J_A^{(i)}$ takes the two edges at $b_1$ or at $b_2$, its boundary projection lies in $\mathcal F_A\cap\{p_i=0\}$. Thus both $\mathcal F_A$ and $\mathcal F_B$ meet all three closed edges of $\Delta$. If $\mathcal F_A\cap\mathcal F_B=\emptyset$, a strict separating affine functional $\ell$ on $\Delta$ satisfies $\ell>0$ on $\mathcal F_A$ and $\ell<0$ on $\mathcal F_B$; meeting every closed edge of $\Delta$ forces at least two vertices of $\Delta$ to have $\ell>0$ and at least two to have $\ell<0$, impossible in a triangle. Pick $p^*\in\mathcal F_A\cap\mathcal F_B$ and couple the corresponding laws on $A$ and $B$ conditionally on $P\cap C$.

\emph{Polynomial-time construction.} To avoid exponential branching across three closures per shore, root the laminar family away from a fixed vertex and work bottom-up, storing at each nonroot shore three polynomial-support partial laws (one on each boundary face $p_i=0$). At a node (closing its exterior by the desired parent face, or omitting the closure at the root), collapse each maximal child shore $i$ into a $2$-vertex gadget in any pairing choice; each resulting central graph is bridgeless cubic and admits a deterministic basic $\frac13$-matching decomposition with boundary triples $p_i$. For any linear functional $(w_i)$ on the child triples, choosing at each child $i$ the central pairing zeroing a largest entry of $w_i$ (value at most $\operatorname{median}(w_i)/3$) and the stored child law zeroing a smallest entry of $w_i$ (value at least $\operatorname{median}(w_i)/3$) yields a central-minus-child difference $d$ with $w\cdot d\le0$. This gives a separation oracle for the infeasible system $w\cdot d\ge1$; the column-generation ellipsoid method~\cite{GLS} therefore extracts polynomially many central and child laws whose convex hulls meet. Glue one child at a time by greedy mass transport inside each boundary state, and before storing the result recompute a basic solution on its partial matchings enforcing uniform $\frac13$ marginals, total mass $1$, and the prescribed zero face, keeping support and bit length polynomial independently of depth.
\end{proof}

\begin{corollary}\label{cor:pent34}
Let $x\in\SEP(n)$ be a polygon point with rational $c\ge0$. A connected spanning even multigraph of cost at most $\frac43\,c\cdot x$ is found in deterministic polynomial time in each of the following cases:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $x$ has arbitrarily many triangles and at most $3$ pentagons, and $J$ has no $2$-corner cut separating two pentagons from one;
\item $x$ has arbitrarily many triangles, arbitrarily many squares and at most $3$ pentagons (or triangles and at most $4$ pentagons), and $J$ has no $2$-corner cut (or only $(3,0)$ $2$-corner cuts) and laminar nontrivial $4$-corner cuts;
\item $x$ has arbitrarily many triangles, arbitrarily many squares and at most $4$ pentagons, assuming a polynomially supplied common $\frac13$-law avoiding saturation of every nontrivial pure $4$-corner cut and every pure $5$-corner cut (in particular, when $J$ has no $2$-corner cut, laminar nontrivial $4$-corner cuts, and no nontrivial pure $5$-corner cut).
\end{enumerate}
\end{corollary}
\begin{proof}
Part (i) follows from \cref{lem:miss-cap} as above. For (ii), first peel all pentagon-free shores of pure $2$-corner cuts by the strong virtual-corner law of \cref{lem:trilaw}, lifting child splits to inherit compatibility (each child pure cut lifts by placing the discarded shore on the common endpoint side if the virtual edge does not cross and on either side otherwise, preserving cut sizes, shore connectivity, and laminarity). Apply \cref{thm:laminar4} on the remaining piece, discarding two-vertex shores by matching degree; because no pure $2$-corner cut remains, every nontrivial pure $4$-corner cut has connected shores, so $W$ is $5$-edge-connected. With $3$ pentagons (at most $6$ risks), balancing one-risk paths yields $|F|\le3$ collisions per orientation, and $\lceil5k/2\rceil-3\ge2(k-1)$ for all $k\ge2$; for $C_3+\le4\,C_5$ apply \cref{lem:miss-cap}. In (iii), avoiding saturation of all nontrivial pure $4$- and $5$-corner cuts makes every nontrivial cut of $W$ have size at least $6$, and $|F|\le4$ gives $3k-4\ge2(k-1)$ for all $k\ge2$.
\end{proof}
Without excluding saturated $5$-corner cuts, $|F|=4$ can already fail at $k=2$ on a $5$-cut (as certified on a $30$-port $4\,C_5+C_4+2\,C_3$ instance and on a $28$-port $(3,1)$-split witness), and unlike laminar $4$-edge cuts, $5$-edge cuts cannot always be avoided in $\frac13\ind$ (on the Petersen graph, the unique representation of $\frac13\ind$ places weight $\frac16$ on the $5$-spoke matching).

\subsection{Star prescriptions fail on odd rings of hexagons}\label{sec:star}
For a hexagon there is a natural analogue of the truncation: the hexagon becomes a star with three legs. No version of this rule can work, even on rings of hexagons, where the bound $\frac43$ is true by \cref{thm:rings}. In a \emph{star prescription} each hexagon is given an alternate triple of its edges, whose three port pairs become the ends of a star with three legs. A perfect matching of the resulting cubic graph contains, at each hexagon, one leg and one corner at each of the two other ends, and the corners of the matching are doubled. Each other corner is single, and the output must be connected, spanning and even. So exactly two of the six corners at each hexagon are doubled. We allow any law on such matchings, any choice of alternate triples, random or not, and any rule for the polygon edges that may depend on everything else.
\begin{theorem}\label{thm:starobst}
Let $k\ge5$ be odd. Arrange $k$ hexagons in a ring such that ports $0,1,2$ of each receive three corners from the preceding hexagon and ports $3,4,5$ send three corners to the next, with any bijections. This point is subtour feasible, and for some nonnegative prices on the support with $c\cdot x=k$ every outcome of every star prescription costs at least $2(k-1)$. The ratio $2-\frac2k$ exceeds $\frac43$ and tends to $2$. For the wiring that joins port $3+j$ to port $j$ of the next hexagon, the support is simple and bipartite, and $2-\frac2k$ is attained by the prescription at these prices.
\end{theorem}
\begin{proof}
\emph{Feasibility.} A cut that splits at least two hexagons has value at least $2$, and a cut that splits none crosses at least two seams, hence at least six corners. If exactly one hexagon is split and no corner crosses, the other hexagons are connected along the rest of the ring and lie on one side with all ports of the split hexagon, a contradiction. So such a cut contains a corner and two half-edges.

\emph{Prices.} In each hexagon price the two edges $23$ and $50$ between the incoming and the outgoing ports at $1$, and everything else at $0$. Then $c\cdot x=k$.

\emph{Lower bound.} Let $d_i$ be the number of doubled corners at the $i$-th seam. Every hexagon has exactly two doubled corners, so $d_{i-1}+d_i=2$ for all $i$ modulo $k$. As $k$ is odd, $d_i=1$ for all $i$. Add the degrees at the three outgoing ports of a hexagon. They are even, the seam contributes $3+1=4$, and the edges $34$ and $45$ are counted twice. So the edges $23$ and $50$ have even total multiplicity. Now contract all edges of price $0$, used or not. The three outgoing ports of a hexagon and the three incoming ports of the next form one class, so there are $k$ classes, arranged in a cycle, and consecutive classes are joined by the two priced edges of one hexagon. A connected tour uses priced edges in at least $k-1$ hexagons, with even total and hence at least two in each.

\emph{Attainment.} For the stated wiring color each corner by its end label modulo $3$. For either alternate triple the three port pairs miss three different colors, and coloring the legs accordingly gives a law with all marginals $\frac13$. In each outcome use no priced edge in one hexagon and both priced edges once in every other. In every outgoing or incoming triple two ports have a single corner and one a doubled one, so the parities can be completed by the free edges, which are then used once if required odd and twice if even. All classes are connected.
\end{proof}

\begin{remark}\label{rem:star}
The obstruction concerns the prescription and not the points. A successful rule must sometimes double a number of corners different from two at a hexagon. The parity of $k$ matters, since for even $k$ the values $d_i=0,2,0,2,\dots$ are possible. For $k=3$ the ratio is exactly $\frac43$. The failure is stable: if the price of one of the two priced edges in each hexagon is raised to $1+\varepsilon$, the lower bound still exceeds $\frac43\,c\cdot x$ for all $0\le\varepsilon<1-\frac3k$.
\end{remark}

\subsection{Rings}\label{sec:rings}
In this and the next two subsections an \emph{outcome} is a tour, that is, a connected spanning even multigraph on the suppressed support. We look for laws on outcomes in which each corner is used once or twice with mean $\frac43$ and each polygon edge at most twice with mean at most $\frac23$. We call this a \emph{good law}. As above it gives gap at most $\frac43$ for all lengths of the unit paths. Often three equally likely outcomes, called \emph{rows}, suffice. Then each corner has a \emph{color}, the row in which it is doubled, and the three multiplicities of each polygon edge add up to at most $2$. Such three rows are called a \emph{triple}.

A \emph{ring} consists of at least three polygons in cyclic order, such that each corner joins neighboring polygons and at least one corner joins any two neighbors. The set of corners between two neighbors is a \emph{seam}, and its size the \emph{width}. As in the proof above, every ring is subtour feasible.

\begin{theorem}\label{thm:rings}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A ring of polygons of sizes $3,4,5,6$ in which every seam has width at most $3$ has a triple. The order of the ports on each polygon and the bijections at the seams are arbitrary.
\item Every ring of squares, every ring of pentagons and every ring of hexagons has a good law, for all seam widths, as long as at least one corner joins any two neighbors. The same holds for two polygons of equal size $z\in\{3,4,5,6\}$ with all ports matched across.
\end{enumerate}
\end{theorem}

The proof of (a) is an induction along the ring. A row is connected if its parts are connected to each other at every seam, and a seam has at most three corners, so only finitely many situations can occur at a seam. The induction step is a finite statement about one polygon.

\paragraph{States.} Cut the ring at a seam of width $a$. For the part already treated, a \emph{state} is $(\gamma,P_0,P_1,P_2)$, where $\gamma$ gives the color of each of the $a$ corners of the seam and $P_r$ is the partition of these corners induced by the connected components of row $r$. We require that every component of every row meets the seam. To add a polygon with incoming width $a$ and outgoing width $b$, choose for each of its edges three multiplicities with sum at most $2$ and colors for the new corners, such that all degrees are even in each row and every component meets the outgoing seam. The new partitions are determined by the old ones and by the positive edges of the polygon. Since each corner is used in every row, its two ends may be identified for connectivity.

A polygon is \emph{consecutive} if its incoming ports form an interval in the cyclic order; then so do the outgoing ones. A polygon with a side of width $1$ is consecutive. For other polygons we may name the ports so that the arbitrary permutations at the seams are absorbed into the cyclic word of incoming and outgoing labels, except for one permutation where the ring closes.

At a consecutive polygon we may cut the polygon itself at the two edges that separate incoming from outgoing ports, and prescribe the multiplicities of these two edges in the three rows as in \cref{tab:boundary}.
In each case each of the two edges is used at most twice in total.

\begin{finitelemma}\label{fl:rings}
Consider pieces that consist of an initial half of a consecutive polygon, a word of $m\ge0$ non-consecutive polygons of sizes at most $6$ with all widths at most $3$, and a final half of a consecutive polygon, with arbitrary permutations. The widths of the two halves at the ends are also in $\{1,2,3\}$. In each of the following cases there are fillings of the piece with the prescribed boundary choices in which each row is connected inside the piece.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Start with the gap and end with some normal choice.
\item Start with either normal choice and end with some normal choice.
\item Start with either normal choice and end with the gap.
\item If $m\ge1$, start with either normal choice and end with normal $01$.
\end{enumerate}
Moreover:
\begin{enumerate}[label=\textup{(\roman*)},resume]
\item every ring of $m\ge4$ non-consecutive polygons of sizes at most $6$ with all widths at most $3$ can be cut at a seam such that, for every closing permutation, some filling of the open chain is connected in all three rows and closes with equal colors;
\item every such ring of three polygons, and every pair of polygons of equal size $z\in\{3,4,5,6\}$ with all ports matched across, has a triple.
\end{enumerate}
\end{finitelemma}
\begin{proof}[How the finite check proves this]
The certificate is a directed graph whose nodes are pairs of parameters (the current width, the length capped at a small number) and a nonempty list of states. For every node and every admissible next polygon there is an arc to a node, and for \emph{each} state in the target list the arc names a state in the source list and explicit multiplicities that realize the transition. If all states of a node are realizable, so are all states of the node reached by any further polygon. By induction every word leads to a node whose listed states are realizable, whatever its length. The verifier checks $11$ initial nodes, $282$ nodes, $4{,}284$ arcs, $18{,}773$ distinct transitions and $296$ closing conditions, each by recomputing parities, components and sums from the definition. In (v) the cut is made at a seam of width $2$ if there is one, with colors $0,2$, and otherwise at a seam of width $3$ with colors $0,1,2$. Part (vi) consists of $17{,}696$ explicit triples.

\emph{Second check.} An independent program computes for every word the full set of realizable states instead of selected ones. It arrives at $1{,}491$ nodes and $24{,}855$ arcs, and all $4{,}223$ closing conditions hold.
\end{proof}

\begin{proof}[Proof of \cref{thm:rings}]
(a) If there are at least two consecutive polygons, cut all of them. Use the gap at one of them. Go around the ring, applying (i) once, then (ii), and finally (iii) at the last piece, which ends at the gap. Each piece is connected inside in each row, rows $0$ and $1$ are connected at every cut, and row $2$ at every cut except one. So all rows are connected. Degrees are even and all sums are at most $2$ by the choice of the boundary values. If there is exactly one consecutive polygon, then $m\ge2$, and (iv) with normal $01$ at both ends closes the ring. If there is none, use (v) or (vi).

(b) In a ring of polygons of size $z$ consecutive widths add up to $z$, so they alternate between $a$ and $z-a$. For squares, pentagons and hexagons all widths are at most $3$ and (a) applies, except for the alternations $1,4$ of pentagons and $1,5$ and $2,4$ of hexagons. In these three cases group the polygons into pairs along the wider seams. For $1,4$ and $1,5$ the ring is a cycle of the two-terminal pieces of \cref{lem:twoterm}. For $2,4$ it is a network as in \cref{thm:pairs}, whose underlying $4$-regular multigraph is a cycle with doubled edges.
\end{proof}

\subsection{Class-1 cubic \texorpdfstring{$C_4+C_6$}{C4 + C6} networks and generalized four-terminal modules}\label{sec:networks}

We establish two further classes of hexagon and square-hexagon networks beyond rings: an explicit, computer-free $3$-row construction for all $3$-edge-colorable cubic planar-seam $C_4+C_6$ networks (of arbitrary treewidth and genus), and an extension of $4$-regular networks to single opposite-chord hexagons and mixed $C_4+C_6$ modules.

\begin{theorem}[Class-1 cubic planar-seam $C_4+C_6$ networks]\label{thm:class1-c4c6}
Let $H=(V,M_0\sqcup M_1\sqcup M_2)$ be any connected $3$-edge-colorable cubic multigraph (parallel edges and $2$-edge cuts allowed; in particular, every bridgeless planar cubic graph by Tait's theorem and the Four Color Theorem). Replace each vertex $v\in V(H)$ by a single hexagon $Q_v$ with cyclic ports $0,1,2,3,4,5$ partitioned into consecutive $2$-port seams $S_0=(0,1)$, $S_1=(2,3)$, $S_2=(4,5)$, using the prescribed color order so each edge $e\in M_r$ attaches to seam $S_r$ at both ends by a planar (non-crossing) $2$-corner seam joining $(u:a,u:b)$ to $(v:b,v:a)$, and subdivide each edge $e\in E(H)$ in series by any $k_e\ge0$ squares $C_4$ (cyclic ports $0,1,2,3$, incoming at $(1,0)$ and outgoing at $(2,3)$ in parallel order $1$--$2$ and $0$--$3$). Then the resulting support $K$ is simple and subtour feasible, and admits an explicit $3$-row good law (corner mean $\frac43$, every polygon edge mean $\frac23$) constructed in time linear in the expanded size given $(M_0,M_1,M_2)$, without search.
\end{theorem}
\begin{proof}
\emph{Feasibility.} Use the prescribed color order at every hexagon. Any two color classes form a spanning union of alternating cycles (allowing digons), so every edge lies on a cycle and the skeleton $H$ has no bridge. Deleting any vertex leaves $H$ connected, since two components would require at least four incident edges; deleting any single edge also preserves connectivity. Every corner links distinct polygons and every port carries one corner, so $K$ is simple. A cut crossing at least two corners has value at least $2$; a cut crossing one corner splits a polygon and pays at least $1+2\cdot\frac12=2$; and a cut with zero corners cannot split a single hexagon or square across two half-edges because $H-v$ and $H-e$ remain connected. Thus $x_{K,M}\in\SEP(n)$.

\emph{Split-seam coloring and $8$-orientation table.} Choose an arbitrary orientation $u\to v$ of every edge $e\in E(H)$, and for $e=(u\to v)\in M_r$ set $b_r(u)=1$ and $b_r(v)=0$. At each hexagon $Q_w$ with bit-triple $(a,b,c)=(b_0,b_1,b_2)\in\{0,1\}^3$, assign the seam $S_r=(p,q)$ the complementary color pair $\{(r+1)\bmod3,(r+2)\bmod3\}$: put $((r+1)\bmod3,(r+2)\bmod3)$ on $(p,q)$ if $b_r=0$, and $((r+2)\bmod3,(r+1)\bmod3)$ if $b_r=1$. Along $e=(u\to v)\in M_r$, $u:p$ and $v:q$ both receive color $c_a=(r+2)\bmod3$, and $u:q$ and $v:p$ both receive $c_b=(r+1)\bmod3$; color the entire top strand $c_a$ and the bottom strand $c_b$. Each subdivision square along $e$ receives port colors $(c_b,c_a,c_a,c_b)$ on $(0,1,2,3)$, and we assign its edges $(01,12,23,30)$ the multiplicities $(0,1,0,1)$ in row $r$ (two parallel rails $\{1,2\},\{0,3\}$), $(1,0,1,1)$ in row $c_b$ (connected), and $(1,1,1,0)$ in row $c_a$ (connected), summing to $(2,2,2,2)$.

For every hexagon $Q_w$ with bits $(a,b,c)=(b_0,b_1,b_2)$, index edges by their initial port $(01,12,23,34,45,50)$ and set Row~$0$ explicitly to
\[
(2-2a,\ 1,\ b,\ 0,\ c,\ 1),
\]
and Row~$j$ ($j\in\{1,2\}$) to the same formula on $(b_j,b_{j+1},b_{j+2})$ shifted forward by $2j$ ports (indices modulo $3$). Up to $3$-fold cyclic rotation $(b_0,b_1,b_2)\mapsto(b_2,b_0,b_1)$ (shifting ports by $+2\bmod6$ and row indices by $+1\bmod3$), the $8$ bit-triples fall into four classes listed in \cref{tab:seams}.
Every even-index edge sums to $(2-2b_i)+b_i+b_i=2$ and every odd-index edge sums to $1+0+1=2$; adding corner multiplicities $(1,1,1+b,2-b,2-c,1+c)$ in Row~$0$ yields positive even degrees $(4-2a,4-2a,2+2b,2,2,2+2c)$ (and symmetrically in Rows~$1,2$). Directly from $(2-2a,1,b,0,c,1)$, in Row~$0$ edges $12$ and $50$ are present, $34$ is absent, $23$ and $45$ occur iff $b=1$ and $c=1$, and $01$ joins the two paths iff $a=0$. Thus port $3$ is isolated (in the polygon support) iff $b_1=0$, port $4$ iff $b_2=0$, and no port on $S_0$ is isolated: when $b_0=1$ we have $A_0\supseteq\{1,2\}$ and $B_0\supseteq\{0,5\}$, and when $b_0=0$ one component $M_0\supseteq\{0,1,2,5\}$.

\emph{Global connectivity.} By $3$-fold cyclic symmetry it suffices to check Row~$0$. First, every isolated port lies on $S_r$ ($r\in\{1,2\}$) at a vertex $v$ with $b_r(v)=0$, whose planar partner $u$ along $e=(u\to v)\in M_r$ has $b_r(u)=1$ and therefore no isolated port on $S_r$ (and any squares on $e$ are internally connected in Row~$0$); thus every isolated port attaches to a non-isolated component. Second, along every $e=(u\to v)\in M_0$, $b_0(u)=1$ and $b_0(v)=0$; the parallel rails connect $u:0\in B_0(u)$ to $v:1\in M_0(v)$ and $u:1\in A_0(u)$ to $v:0\in M_0(v)$, merging $A_0(u)$, $B_0(u)$ and $M_0(v)$ into one component. Since $M_0$ is a perfect matching, every vertex $w\in V(H)$ has all its non-isolated ports in a single component $C(w)$. Third, every $e=(u\to v)\in M_1$ joins non-isolated $u:3\in C(u)$ to $v:2\in C(v)$, and every $e=(u\to v)\in M_2$ joins non-isolated $u:4\in C(u)$ to $v:5\in C(v)$, merging $C(u)$ and $C(v)$ (together with all squares on $e$). Because $H$ is connected, Row~$0$ is connected.
\end{proof}
The Petersen hexagon network with the seam order in \src{mixed.py} also has a good law, certified by $62$ tours with rational weights (\src{petersen\_C6\_exact\_cert.json}).

\begin{theorem}\label{thm:pairs}
Let $R$ be a connected $4$-regular multigraph, where loops are allowed and count twice. Replace each vertex $v$ by two polygons of the same size $z_v\in\{3,4,5,6\}$, choose two ports on each of them as \emph{terminals}, match the remaining $z_v-2$ ports of the first polygon with those of the second by any bijection, and connect the terminals according to the edges of $R$. If the resulting point is subtour feasible, it has a good law, and hence gap at most $\frac43$ for all lengths of the unit paths.
\end{theorem}
A perfect matching of a cubic graph obtained from $R$ decides which terminals are doubled. A finite lemma fills in each pair of polygons, possibly leaving one designated terminal unattached in one row, and an arborescence in $R$ shows that every such terminal is attached from its other side.

\begin{finitelemma}\label{fl:modules}
Consider a pair of polygons of size $z\in\{3,4,5,6\}$ with two terminals on each polygon and the other ports matched across. Give the four terminals colors $0$ and $1$, each twice, such that each polygon has one terminal of each color; if on neither polygon the two terminals are adjacent, also allow both terminals of one polygon to have color $0$ and those of the other color $1$, or conversely. Designate one of the four terminals. Then there are colors for the inner corners and three rows on the pair with even degrees (the corners at the terminals included), sums at most $2$ on every polygon edge, and the following connectivity, where corners at terminals are ignored. Each row is connected, except that in the row of its own color the designated terminal may lie in a different component. In that row the other three terminals lie in one component and every component contains a terminal.
\end{finitelemma}
Up to rotations and reflections of the polygons there are $249$ configurations, and $2{,}408$ explicit triples cover all colorings and designations.

\begin{proof}[Proof of \cref{thm:pairs}]
\emph{Designated terminals.} Orient an Eulerian circuit of $R$. Every vertex has in-degree two, and $R$ is strongly connected in this orientation, so it has a spanning out-arborescence. At every vertex designate an entering edge that is not in the arborescence, at its head. No edge is designated twice, and deleting all designated edges leaves $R$ connected.

\emph{A cubic graph.} Split each vertex $v$ of $R$ into two nodes joined by a link, each node receiving the two edges at the terminals of one polygon. Edges of $R$ lie on cycles of the $2$-regular graph obtained by deleting the links, so only links can be bridges. An edge is a bridge if and only if it forms a one-edge bond, and the bonds of a contracted graph are the bonds of the original graph that avoid the contracted edges. So whether a link is a bridge does not change if all other links are contracted, and it does not depend on the choices at other vertices. Suppose the link at $v$ is a bridge. Consider one side of this bridge, that is, one node at $v$ and whole other vertices. In the point $x$ take all polygons of these other vertices, the two terminals of $v$ at this node, and the interiors of all unit paths between them, including the path of a loop at this node. No unit edge leaves this set. If the two terminals were adjacent on their polygon, only two edges of value $\frac12$ would leave it, a cut of value $1<2$. So the two terminals are not adjacent, and the same holds on the other side. In this case regroup the four edges at $v$ such that each new node gets one terminal of each polygon. Contract all other links; this does not affect whether the link at $v$ is a bridge. After deletion of this link the two old nodes lie in different components, and each component is a connected graph in which all degrees are even. So in each of them a cycle passes through the old node, and either its two edges there are joined by a path that avoids the node, or they are one loop, which joins the two new nodes directly. In both cases the two new nodes are joined without the new link. After regrouping at all such vertices the graph is cubic, connected and bridgeless, and it has no loop, since a loop at a cubic node forces a bridge.

\emph{Coupling.} By Edmonds' theorem~\cite{EdmondsPM} the cubic graph has a random perfect matching with marginals $\frac13$. Double the corners that correspond to its edges of $R$. At a vertex $v$ either the link is chosen, with probability $\frac13$, and no terminal is doubled, or exactly one terminal at each of the two nodes. Let $\pi_{ij}$ be the unconditional probability that the link is not chosen and that the $i$-th terminal of the first node and the $j$-th of the second are chosen; the four numbers add up to $\frac23$. All rows and columns of this $2\times2$ table sum to $\frac13$, so $\pi_{11}=\pi_{22}$ and $\pi_{12}=\pi_{21}$. Hence the law of the doubled terminals at $v$ is a mixture of two experiments. Each fixes a pairing of the terminals across the two nodes and doubles the first pair, the second pair or nothing, with probability $\frac13$ each. This is the law of the doubled terminals in the three rows of \cref{fl:modules} for a coloring that gives the two pairs the colors $0$ and $1$. If the nodes are the original ones, each pair has one terminal on each polygon. If they were regrouped, both kinds of coloring can occur, and they are allowed because the terminals are not adjacent. Given the matching, sample the experiment and the row at each vertex according to their conditional probabilities, and use the filling with the designated terminal chosen above. Averaged over the matching this gives the unconditional means of \cref{fl:modules} at each vertex, and the multiplicities of the corners agree at both ends.

\emph{Connectivity.} At each vertex the component containing the undesignated terminals is joined to those of the other vertices along the arborescence. Any other component contains the designated terminal, and the corner there leads to an undesignated terminal, since no edge is designated at both ends. So every outcome is connected.
\end{proof}

\begin{theorem}[Single opposite-chord hexagons and mixed $C_4+C_6$ modules, computer-assisted]\label{thm:hex-modules}
The conclusion of \cref{thm:pairs} remains valid when each vertex of the connected $4$-regular multigraph $R$ is replaced independently by any of the following $4$-terminal modules (freely mixed with the equal-polygon pairs of \cref{thm:pairs}):
\begin{enumerate}[label=\textup{(\roman*)}]
\item a single hexagon with an opposite chord ($C_6+(0,3)$, terminals $\{1,2,4,5\}$ grouped as $\{1,2\}$ and $\{4,5\}$);
\item a mixed $C_4+C_6$ pair with $1$ terminal on $C_4$, $3$ terminals on $C_6$, and $3$ cross-corners (all $6$ bijections for alternating terminals $(4,6,8)$, and all $6$ for $(4,5,7)$);
\item a mixed $C_4+C_6$ pair with $2$ terminals on $C_4$, $2$ on $C_6$, $2$ cross-corners and $1$ hexagon chord: all $28$ feasible configurations with at least one adjacent terminal pair on its polygon, all $12$ non-adjacent configurations passing all three pairings, and the remaining $4$ feasible non-adjacent configurations whenever the vertex split link is not a bridge of $R$.
\end{enumerate}
\end{theorem}
\begin{proof}
The proof of \cref{thm:pairs} uses only the local filling property of \cref{fl:modules} (with adjacent terminals on a polygon preventing the split link from being a bridge by subtour feasibility). \Cref{tab:modules} summarizes the additional cases. The file \src{hex\_4term\_modules\_cert.json} gives $528$ explicit triples ($8$ for $C_6+(0,3)$, $120$ for $(1,3)$, and $400$ for $(2,2)$) satisfying all conditions of \cref{fl:modules}.
\end{proof}

\subsection{Series insertion}\label{sec:series}
\begin{lemma}[Series pairs, computer-assisted]\label{lem:twoterm}
Consider two polygons of equal size $z\in\{3,4,5,6\}$ with one terminal on each and the other ports matched across by any bijection. There are three rows on this piece with even degrees, sums at most $2$ on every polygon edge, each row connected, and both terminals doubled in the same row. Consequently, if a point has a good law, so does the point obtained by inserting such a piece into any corner. This can be iterated, and a cycle of such pieces also has a good law.
\end{lemma}
\begin{proof}
The first statement is a finite check, with $152$ explicit triples, over the $2!+3!+4!+5!=152$ bijections. For the insertion replace the corner by two corners of the same multiplicity as before. If this multiplicity is $2$, use the row in which both terminals are doubled, otherwise one of the other two rows, chosen by a fair coin. The row has the right marginal law, the piece is connected and replaces the old connection, and all means are preserved. For a cycle of pieces first permute the rows so that both terminals are doubled in row $2$ in every piece, and then let all pieces use the same row.
\end{proof}
For pentagons this insertion is due to Roberts~\cite{Roberts}.

\begin{corollary}\label{cor:series}
Let $x'$ arise from a point $x$ as in \cref{thm:short} by any number of successive insertions of pairs of polygons of equal size $z\in\{3,4,5,6\}$ into unit paths, with any bijections. Then $x'$ has gap at most $\frac43$, and for rational $c\ge0$ a connected spanning even multigraph of cost at most $\frac43\,c\cdot x'$ is found in deterministic polynomial time. The history of the insertions need not be part of the input.
\end{corollary}
\begin{proof}
The law in \cref{thm:short} depends on the prices, because the ends of the squares and the rotation of the pentagons do, and an end edge of a square can have mean above $\frac23$. So it need not be a good law, and we argue with total prices. Run the construction for $x$, where each corner is charged the sum of the prices of the unit paths of $x'$ that replace it outside the inserted polygons and the corners inside the pairs are left out. The expected price of the old polygons and these paths is at most $\frac43$ times their contribution to $c\cdot x'$.

Every corner has multiplicity $2$ with probability exactly $\frac13$. In an inserted piece use the common row if the multiplicity is $2$ and otherwise one of the two other rows, chosen by a coin that is shared by all pieces. So each of the three rows has probability $\frac13$. By \cref{lem:twoterm} the new polygon edges have mean at most $\frac23$ and the corners inside the piece have mean $\frac43$. Each corner inside the piece is doubled in exactly one row. A further piece inserted into such a corner uses a fixed permutation of the three rows of its parent, one that carries the unique row in which this corner is doubled to the common doubling row of the new piece. So its row is determined by the row of the parent, each row has probability $\frac13$ again, and no new coin is used. (Using the shared coin again conditionally at every depth, without such a permutation, could bias the rows.) The coin at most doubles the support of the law. If $x$ has no half-edges, start instead from the unit cycle, used once with probability $\frac23$ and twice with probability $\frac13$.

\emph{Recognition.} Suppose that only $x'$ is given. Suppress the unit paths. Call the points in \cref{thm:short}, including the unit cycle, \emph{base instances}, and call two polygons of equal size $z$ with exactly $z-1$ mutual corners an \emph{available pair}. A polygon belongs to at most one available pair, because $2(z-1)>z$. A \emph{reduction} deletes an available pair, joins its two external corners to one, and records the wiring; it reverses an insertion. Cuts lift: place the deleted pair on the side of an endpoint of the new corner. So reductions preserve subtour feasibility. While the instance is not a base instance, reduce any available pair. Besides base instances there is one other terminal case, a pair of polygons of equal size $z\in\{3,4,5,6\}$ with all $z$ ports matched across and nothing else. Reducing a base instance leaves a base instance.

We claim that this ends in a base instance or in the terminal case, whichever pairs are chosen. Two different available pairs are disjoint. Their reductions commute unless both external corners of one pair lead to the other pair. In that case there are only these four polygons, by connectivity, and either reduction leaves the terminal case. Now use induction on the number of polygons. Let some sequence of reductions, starting with $\sigma$, lead from the instance to a base instance or the terminal case, and let $\varrho$ be the reduction that was chosen. We may assume $\varrho\ne\sigma$ and that the two commute. Then $\varrho$ is available after $\sigma$, so the instance after $\sigma$ is not the terminal case. If it is a base instance, it remains one after $\varrho$; otherwise the induction hypothesis applies to it. In both cases the common result of $\sigma$ and $\varrho$ can be reduced to a base instance or the terminal case, and hence so can the instance after $\varrho$.

A sequence of insertions is thus found in polynomial time. In the terminal case start from the explicit triple in \cref{fl:rings}(vi), one row chosen uniformly. In it, too, every corner is doubled in exactly one row and every polygon edge has mean at most $\frac23$, so the recorded pairs are inserted as above.
\end{proof}

\begin{proof}[Proof of \cref{thm:main-poly}]
Part (a) is \cref{thm:short} and \cref{cor:pent34}, part (b) is \cref{cor:series}, parts (c) and (d) are \cref{thm:rings}, part (e) is \cref{thm:pairs,thm:hex-modules}, and part (f) is \cref{thm:class1-c4c6}.
\end{proof}

\paragraph{Related work on longer half-cycles.} Roberts~\cite{Roberts} reports Lean proofs of $\frac43$ for two polygons of equal size with all ports matched, for expansions of highly connected regular graphs in which every site becomes a pentagon or hexagon, and for expansions of cubic graphs by bundles of paths, and a written proof for rings in which the paths to each neighbor occupy an interval of ports and have equal or reversed orders. He also gives sufficient conditions in terms of contractions of cyclic words that cover some of our rings and networks; we have not determined the exact overlap. In our rings the paths to the two neighbors may interleave and the wiring is arbitrary, our $4$-regular networks need no connectivity beyond feasibility, and \cref{thm:class1-c4c6} settles all Class-$1$ cubic planar-seam $C_4+C_6$ networks without search. We did not find these statements in this generality in the literature or in that library.

General arbitrary-wiring networks of hexagons (including arbitrary-twist Class-$2$ cubic networks), crossing $4$-corner cuts with three or more pentagons and squares, and arbitrary networks of four or more pentagons remain open.

\section{Sharp obstructions, verification and open problems}\label{sec:limits}
The following examples limit particular constructions. None violates the four-thirds bound.

\subsection{Mixing over two-factorizations}\label{sec:g5}
The bound $\frac{24}{169}$ in \cref{thm:bal} comes from pairs of edges on a common monochromatic cycle; pairs of different colors disagree with probability at least $\frac8{13}$. One could hope to draw the coloring itself at random, so that every pair of disjoint edges has different colors with some positive probability. For bipartite atoms this works (\cref{sec:bipleaves}). In general it does not.

\begin{proposition}\label{prop:g5}
Let $H_8$ be obtained from $K_{4,4}$ with classes $\{0,1,2,3\}$ and $\{4,5,6,7\}$ by deleting the edges $07,34$ and adding $03,47$. Then $H_8$ is an atom. In every partition of its edges into two $2$-factors the edges $03$ and $47$ have the same color, and if the intersection graph of the coloring has no $3$-edge cut, they lie on the same monochromatic cycle. Assign to a pair of disjoint edges the score $\frac8{13}$ for opposite colors, $\frac5{13}$ for different cycles of one color, and $\frac{24}{169}$ for a common cycle; these are the bounds in the proof of \cref{thm:bal}. For $03,47$ every admissible coloring, that is, every coloring without such a cut, has the last score. Averaging these three scores over colorings cannot raise the uniform guarantee above $\frac{24}{169}$.
\end{proposition}
\begin{proof}
That $H_8$ is an atom is checked by inspecting its cuts. Suppose that the red $2$-factor has $m$ edges between the two classes. The red degrees add up to $8$ in each class, so $8=m+2\cdot\ind[03\text{ is red}]=m+2\cdot\ind[47\text{ is red}]$. Hence the two edges have the same color. If they were on different cycles, each of these cycles would contain exactly one edge inside a class and so would be odd. Monochromatic triangles are excluded by the remark after \cref{thm:coloring}, so both cycles would have at least five vertices, but $H_8$ has only eight.
\end{proof}
The obstruction concerns this coarse score and not the law itself. On $H_8$ the monochromatic cycles of an admissible coloring have length $4$ or $8$. For these lengths the words of \cref{lem:cyclewords2} have $\E|\chi_i-\chi_j|=1$ at distances $2$ and $4$, so together with the parity bound at distance $3$ the actual estimate is at least $\frac{10}{13}\cdot\frac15=\frac2{13}>\frac{24}{169}$ on this graph. One can also choose the link sets directly. A mixture over admissible colorings with optimized even link sets of conditional link marginal $\frac45$ reaches disagreement $\frac{40}{91}$ for all disjoint pairs of $H_8$, and this is the optimum of the corresponding finite game (\src{GAMES.md}, \src{games.py}, \src{game\_g5.json}). This is a different construction from the word sampler of \cref{thm:bal}.

\subsection{Connectivity twelve for arbitrary laws}\label{sec:obl}
\Cref{thm:obliv} says that at the ideal rate $a=\frac14$ every law with the right local marginals can be connected within budget when $\lambda\ge12$. No other property of the law is used. In this form the result is best possible.

\begin{theorem}[computer-assisted]\label{thm:120}
Let $Q$ be the graph of the $120$-cell with antipodal vertices identified. $Q$ is an atom with $300$ vertices, girth $5$ and $\lambda(Q)=10$. There are laws on even sets of $Q$ with the marginals of a rate-$\frac14$ matching law, for demands $\side$ and $\TT$, that violate~\eqref{eq:conn} for the partition into single vertices:
\begin{center}\small
\begin{tabular}{@{}lccc@{}}
\toprule
demand & support & $\E[c(J)-1]$ & budget $\frac1{12}|U|$\\\midrule
$\side$ & $16$ sets & $\frac{231}4=57.75$ & $\frac{149}3\approx49.67$\\
$\TT$ & $12$ sets & $58$ & $\frac{593}{12}\approx49.42$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}
\emph{Connectivity.} A pentagon has boundary $10$. Suppose $|\delta(S)|\le8$ and both sides contain a cycle. Let $S'\subseteq S$ be inclusion-minimal with a cycle and $|\delta(S')|\le8$. Deleting a vertex of inner degree at most $2$ does not increase the boundary. If there is such a vertex, minimality makes the rest a forest, so $\cyc(S')\le1$ and $|\delta(S')|\ge2|S'|\ge10$ by~\eqref{eq:rank}, a contradiction. So $S'$ has minimum inner degree $3$, and girth $5$ gives $|S'|\ge10$. Every path with two edges lies in exactly one of the $360$ pentagons, so each vertex is in six pentagons and each edge in three. The vertices of $S'$ have at least $60$ incidences with pentagons. A pentagon that meets $S'$ without lying inside uses at least two edges of $\delta(S')$, so there are at most $\frac{8\cdot3}2=12$ of these, with at most $48$ incidences. So some pentagon lies inside $S'\subseteq S$, and similarly one lies in the complement. But any two disjoint pentagons are joined by $10$ edge-disjoint paths; up to symmetry this is a finite check of $344$ maximum flows. Contradiction. A nontrivial cut with an acyclic side $S$ has at least $2|S|+2\ge6$ edges.

\emph{The laws.} $Q$ splits into $60$ disjoint pentagons in many ways, and a mixture of such splittings has the required state laws away from the root. Near the root the laws are corrected; the two explicit rational laws are verified from the definitions. The reason for the violation is a count: $\frac n5$ components against a budget of about $\frac n6$.
\end{proof}

The theorem concerns particular laws on $Q$. In fact $Q$ itself satisfies full property $\PP$ by \cref{fl:named}(b) (certified via three base laws at root $0$ and $324$ verified automorphisms). A related obstruction concerns the first layer. There is a non-bipartite atom with $992$ vertices and $\lambda=12$, and a law on its perfect matchings that uses every edge with probability exactly $\frac14$, such that the complement of every matching in the law has a bridge. So quarter marginals and large connectivity alone do not give good matchings, and the repair in \cref{thm:layer1}, which lowers the rate, cannot simply be omitted. The graph is a ring of $16$ copies of a $62$-vertex atom, and the eight matchings are certified in the archive (\cref{tab:finite}).

\subsection{Packings with connected complement}\label{sec:prism}
The tours in the proof of \cref{thm:M} use some edges twice. It would be simpler to use every edge copy at most once. For a $4$-regular $4$-edge-connected multigraph $G$ let $\FF(G)$ be the set of $\Psi\subseteq E(G)$ such that all degrees in $\Psi$ are $0$ or $2$ and $E(G)\setminus\Psi$ is connected and spanning. The complement of such a $\Psi$ is a tour. Let $\alpha(G)$ be the maximum over laws on $\FF(G)$ of $\min_e\Pr[e\in\Psi]$. If $\alpha(G_x)\ge\frac13$, then $x$ has gap at most $\frac43$. It is open whether $\alpha\ge\frac13$ always holds, but there is no room to spare.

\begin{theorem}\label{thm:prism}
Let $G_L$ be the triangular prism with each rung replaced by a path of $L\ge1$ doubled edges. Then
\[\alpha(G_L)=\frac{L+3}{3(L+2)}.\]
In particular $\alpha(G_L)>\frac13$ for every $L$, and $\inf_L\alpha(G_L)=\frac13$.
\end{theorem}
\begin{proof}
\emph{Structure of $\Psi$.} Along a rung the numbers of copies in $\Psi$ on consecutive steps have even sum. So either every step has exactly one copy in $\Psi$, and we call the rung \emph{through}, or all numbers are $0$ or $2$. In the second case at most one step has both copies in $\Psi$, since two such steps would isolate the vertices between them in the complement; if there is one, the rung is \emph{broken}. At a corner of a triangle a through rung forces an odd number of triangle edges in $\Psi$, so there are $0$ or $2$ through rungs.

\emph{Upper bound.} Give triangle edges weight $2$ and rung copies weight $1$. The total weight is $12+6L$. We show that every $\Psi$ has weight at most $2L+6$; then the average of $\Pr[e\in\Psi]$ with these weights is at most $\frac{2L+6}{6L+12}$, which is the claim. Suppose there are two through rungs, of weight $2L$. In each triangle $\Psi$ is a path between the two corners at these rungs, either the direct edge or the path through the third corner, of weight $2$ or $4$. If both are direct, the third rung adds at most $2$. If exactly one is direct, the third rung cannot be broken, because the part between the break and the triangle with the longer path would be isolated in the complement. If none is direct, the third rung is cut off from the rest. So the weight is at most $2L+6$ in the cases that occur. If there is no through rung, each triangle is contained in $\Psi$ or disjoint from it. If both are contained in $\Psi$, the complement is disconnected. If one is, no rung is broken and the weight is $6$. If none is, at most two rungs are broken, since otherwise the two triangles are separated, and the weight is at most $4$.

\emph{Lower bound.} Choose the rung that is not through uniformly, and on the two others put one random copy of each step into $\Psi$. Let $t=\frac2{L+2}$. With probability $t$ use the path through the third corner in one triangle, chosen by a fair coin, the direct edge in the other, and nothing on the third rung. Otherwise use the direct edge in both triangles and both copies of one uniformly chosen step of the third rung. In the first case the third rung attaches the isolated corner to the other triangle, and in the second its two parts are attached at opposite ends, while the through rungs keep one copy of each step. So the complement is connected. A triangle edge is chosen with probability $\frac{1-t}3+t\cdot\frac12=\frac{2+t}6$ and a rung copy with probability $\frac23\cdot\frac12+\frac13(1-t)\frac1L$, and both numbers equal $\frac{L+3}{3(L+2)}$.
\end{proof}

\subsection{A point with nine squares}\label{sec:theta}
The tours in \cref{lem:trilaw} sometimes use an end edge of a square twice. The following shows that this cannot be avoided by the two most natural packing rules, even though \cref{lem:trilaw} settles all square points. Recall that the ends and sides of a square are its two pairs of opposite edges.

\begin{proposition}\label{prop:sq43theta}
Let $K$ be the suppressed cubic support of a square point and $M$ its set of corners. Fix, on every square, which opposite pair is the pair of ends. A packing is an even subgraph $Z$ of $K$ such that $K-(Z\setminus M)$ is connected. The tour that comes from a packing uses each half-edge outside $Z$ once and each half-edge inside $Z$ not at all, and it uses a corner once when the corner lies in $Z$ and twice when it does not. Both of the following requirements fail for a point made of nine squares. Requirement $(\star)$ asks for a law on packings such that each corner is doubled with probability at most $\frac12$ and each side is used with probability at most $\frac12$. Requirement $(\star\star)$ asks for two packings that share neither a doubled corner nor a used side.
\end{proposition}
\begin{proof}
Start with a plane theta graph $\Gpl$ whose three branches have three edges each. Replace every edge by a band, that is, a square whose two sides run along the edge, and at each vertex join successive ends in the cyclic order by corners, so that the corners and the ends alternate around the vertex. Take the bands untwisted. The rings formed by corners and sides then trace the faces of $\Gpl$.

The resulting point is feasible. Consider a cut of value less than $2$. It uses at most one corner. If it uses exactly one, it splits no square, so its shore has even order. But the perfect matching $M$ crosses the boundary of a set of even order in an even number of edges, a contradiction. If it uses no corner, it splits exactly one square across two half-edges. The shore is a union of corners and has even order, so those two half-edges are opposite. If they are the two sides, the cut gives a bridge of $\Gpl$, and if they are the two ends, it gives a bridge of the plane dual. Neither exists, since $\Gpl$ is bridgeless and loopless.

For any tour write $u_s$ for its total side multiplicity on band $s$. The rings strictly between any two bands on one branch give a cut of their four sides, so the two counts have positive even sum. Hence the parity of $u_s$ is constant along each branch, and each branch has at most one band with $u_s=0$. At a branch vertex the ring cut forces an even number of odd branches, so there are at most two. An odd branch contributes at least $3$ and an even one at least $4$. Thus $\sum_su_s\ge3+3+4=10$. In a packing tour each side is used at most once, so $(\star)$ permits at most $\frac{18}2=9$ in expectation. Mixing the two packings of $(\star\star)$ equally would give $(\star)$.
\end{proof}

\subsection{Directed packings and the cost of forbidding doubling}\label{sec:oriented}
Fix an Eulerian orientation $D$ of a quartic, $4$-edge-connected graph $Q$. In its bipartite split graph $K(D)$ a spoke joins the incoming and outgoing halves at each vertex. Perfect matchings $P_i$ correspond to vertex-disjoint directed cycle packings $R_i=P_i\cap A(D)$. Call a proper three-edge-coloring \emph{good} if every $Q-R_i$ is connected. Let $t^*(D)$ be the largest common lower bound on arc probabilities in a random packing with connected complement. The proofs and tables for the next result are in \src{verifiers/orientation/}.

\begin{theorem}[Directed packings, computer-assisted]\label{thm:oriented}
On simple graphs $t^*\ge1/3$ through order $15$ ($904{,}627$ graphs, $917{,}650{,}253$ reversal classes). An orientation of order $16$ has $t^*=5/16$, and failures occur at every larger order. The infimum is zero even for planar graphs, bipartite graphs of arbitrarily large girth, or graphs with Hamilton decompositions. One simple graph of order $135$ has $t^*\le78/235$ in every orientation but admits an undirected three-cover. In cyclic layers of three vertices labeled by $\mathbb Z_3$, join $x$ to each $y\ne x$ in the next layer and twist the final targets by a transposition. For $\ell\ge3$ layers this atom has $t^*=1/3$, an exact rooted law and a good coloring. Its cyclic connectivity is six for $\ell=3$ and eight thereafter. In contrast, replacing each vertex of a directed odd cycle of length $k\ge3$ by a pair and every arc by all four forward arcs gives an atom with $t^*=1/2$ and no good coloring, of cyclic connectivity six for $k=3$ and eight otherwise.
\end{theorem}
\begin{theorem}[Single-cycle criterion]\label{thm:scac}
For an atom $Q$, suppose a simple directed cycle $C$ leaves $Q-E(C)$ connected and $D-V(C)$ acyclic. Color $C$ and the spokes outside it with color three. Every proper two-coloring of the remaining edges of $K(D)$ completes a good coloring. If $r\notin V(C)$ and $(Q-E(C))-r$ is connected, the uniform law on the three complements realizes $\ZZ_p\in\side(\alpha_D(r))$ for one $p\ne\alpha_D(r)$, with the incoming/outgoing marking $\alpha_D$.
\end{theorem}
\begin{proof}
In $Q-R_1$ the outgoing arcs of $R_2$ outside $C$ lead to $C$ by acyclicity, and conversely for $Q-R_2$. Both remain connected after deleting the degree-two root by parity. The third does so by hypothesis. The first two root pairs are complementary, each with one incoming edge, and the third state is full.
\end{proof}

\begin{theorem}[Odd-order obstruction to zero-doubling property $\PP$]\label{thm:zd-odd}
For every integer $k\ge2$, there is an explicit simple atom $O_k$ on $2k+1$ vertices (hence at every odd order $n\ge5$) with a root $r$, a marking $\mu$, and the left-versus-right root pairing $\alpha_{\mathrm{LR}}$ such that no zero-doubling node law ($D=\emptyset$) avoiding $\mu$ has root law in $\side(\alpha_{\mathrm{LR}})$ (in particular, neither cross-pair thirds law $\ZZ_p$ is achievable without doubled edges).
\end{theorem}
\begin{proof}
Take a root $r$ and $k\ge2$ disjoint vertex pairs $L_1,\dots,L_k$. Join consecutive pairs $L_i,L_{i+1}$ by all four edges of a $K_{2,2}$ (a \emph{link}), add the internal edge inside $L_1$ and inside $L_k$, and join $r$ to all four vertices of $L_1\cup L_k$. Then $O_k$ is simple, connected and $4$-regular on $2k+1$ vertices.

\emph{Atomicity.} Consider a cut with at least two vertices on each side, and call a layer $L_i$ \emph{split} if its two vertices are separated. Each link touching a split layer contributes $2$ crossing edges; a link between unsplit layers contributes $4$ if they lie on opposite sides and $0$ otherwise; each split end contributes $2$ from its internal edge and root edges; an unsplit end opposite $r$ contributes $2$. With $0$ split layers, any side change costs $4$ and either a second change or an unsplit end opposite $r$ adds at least $2$ (no change isolates $r$). With $1$ split layer, incident links and end contribution cost $4$, and unless the cut isolates a single vertex at least $2$ further edges cross. With at least $2$ split layers, the touched links and split ends mark at least $3$ distinct positions along the chain, each costing $2$. Hence every nontrivial cut has size at least $6$.

\emph{Parity score.} Let $\alpha_{\mathrm{LR}}$ pair the two ports to $L_1$ against the two ports to $L_k$. Mark each interior vertex ($L_2,\dots,L_{k-1}$) by its two edges to the preceding layer against its two edges to the next; mark each end vertex ($L_1,L_k$) by its root port and same-layer edge against its two edges to the adjacent layer. For any zero-doubling outcome $(s,J,\emptyset)$, let $X=J\cup s$, and score $1$ at a nonroot vertex $v$ if $X$ meets either block of $\mu(v)$ in odd size (both blocks have the same parity). Avoiding $\mu(v)$ requires $P_\beta+P_\gamma=\frac23$, so every nonroot vertex must score with probability $\frac23$, forcing $\E[\mathrm{score}]=\frac{4k}3$.

In any cross-pair root state $s$ (one port into $L_1$ and one into $L_k$), summing parities on $L_1$ forces the link $L_1$--$L_2$ to carry an odd number of edges of $X$; inductively every link carries an odd number, so every layer $L_i$ has exactly one scoring vertex, giving total score $k$. In the full root state $s=F$, every link carries an even number of edges of $X$, so each layer scores $0$ or $2$. If every vertex scored, each nonroot vertex would use one edge from each marked block and thus have degree $2$ in $X$; deleting the full root $r$ would then leave four vertices of degree $1$ and $2k-4$ of degree $2$, totaling $2k-2$ edges on $2k$ vertices, contradicting connectivity of $J$ on $V(O_k)\setminus r$. Thus the full-state score is at most $2k-2$. Every root law in $\side(\alpha_{\mathrm{LR}})$ puts probability $\frac23$ on cross-pairs and $\frac13$ on $F$, giving
\[
\E[\mathrm{score}]\ \le\ \tfrac23\,k+\tfrac13(2k-2)=\frac{4k-2}3<\frac{4k}3.\qedhere
\]
\end{proof}
An exhaustive zero-doubling census across all $92{,}676$ atoms of orders $n=8$--$14$ (\src{verify\_zero.py}, $8{,}988{,}399$ cases) certifies that $O_4,O_5,O_6$ are the \emph{unique} failing atoms at $n=9,11,13$ (exact $2$ failing cross-pair laws each, $6$ disproved cases total, also verified by sparse Farkas certificates in \src{farkas.json}), while \emph{every} one of the $82{,}713$ even-order atoms of orders $n=8,10,12,14$ ($8{,}085{,}336$ cases) satisfies zero-doubling property $\PP$ with $0$ failures.

\begin{proof}[Proof of \cref{thm:main-limits}]
The parts are \cref{thm:starobst} with \cref{rem:star}, \cref{prop:g5}, \cref{thm:obliv,thm:120,fl:named}, \cref{thm:prism,thm:oriented,thm:zd-odd} and \cref{prop:sq43theta}.
\end{proof}

\subsection{Verification}\label{sec:verify}
\Cref{tab:finite} identifies the main finite checks. The final column gives SHA-256 prefixes for selected certificates or checkers. The full manifest is \src{SHA256SUMS}. A search may use floating point, but acceptance of a witness uses integers or rationals. Graph enumeration relies on \src{geng}~\cite{McKayPiperno}. The second checks concern the underlying computations, not a formal verification of this text.

\begin{table}[!t]
\centering\footnotesize\renewcommand{\arraystretch}{1.08}
\caption{Finite computations. Digest prefixes identify files in the release.}\label{tab:finite}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{4.9cm}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{2.1cm}>{\ttfamily}l@{}}
\toprule
Statement & Exact scope & Verifier & Second check & \textrm{SHA-256}\\\midrule
\cref{rem:short} & degree $20$, $720$ orders; $238$ cones, $3{,}665$ replacements & \src{star1/star.py} & $1{,}392$ cones & 4deb96783fee\\
\cref{fl:star2} & degree $20$, $720$ orders; $347$ cones, $22{,}572$ replacements & \src{star4/star.py} & two programs, no shared code & f1fd83f06e70\\
\cref{lem:cyclewords2} & words for $n\le54$; chain with $24$ states: all $(n,d)$ with $55\le n<220$, and $108$ tail bounds & \src{verify.py}, \src{tail.py} & two programs & e8d9c4b66f79\\
\cref{fl:k5} & $81$ markings, $7$ demands: $567$ laws & \src{check\_k5.py} & new certificate & a3557fbca496\\
\cref{thm:census} & $91{,}182{,}184$ atoms ($n\le17$), $10{,}784{,}610{,}809$ cases & \src{census/\allowbreak check\_\allowbreak certificates.cpp}, \src{verify17.py} & see text & ce6e882db3ae\\
\cref{fl:ex6} & $m\le13$, girth at least six & \src{ex6.py} & enumeration & c180072bce7e\\
\cref{fl:named} & $315$ cases and three laws on the $300$-vertex quotient & \src{extra.py}, \src{verify.py} & independent & a0fabb78b511\\
\cref{thm:tower} & $16{,}110$ pairs, $240$ edges & \src{verify\_wk4\_\allowbreak infinite\_family.py} & independent & 3ad7d14f701e\\
\cref{fl:chains} & $1{,}670$ nodes, $2{,}400{,}913$ laws & \src{chains/\allowbreak verify\_\allowbreak class8.py} & yes & a9eb250699f5\\
\cref{thm:kappa20} & Length pairs for $B=20$ & \src{constants8.py} & yes & 8907e2823227\\
\cref{thm:no-adj-hex} & $B=14,16,18$, both demands & \src{check\_\allowbreak noadjhex.py} & independent & b3a566490379\\
\cref{fl:rings} & $282$ nodes, $4{,}284$ arcs, $296$ closing conditions; $17{,}696$ triples & \src{polygons/\allowbreak verify\_ring.py} & $1{,}491$ nodes, $24{,}855$ arcs & afd177cfa55b\\
\cref{fl:modules} & $249$ pairs, $2{,}408$ triples & \src{verify\_modules.py} & yes & ad33e41bcb4e\\
\cref{thm:hex-modules} & $528$ triples and $62$ tours & \src{mixed.py} & exact rows & f4d133439374\\
\cref{lem:twoterm} & $152$ triples & \src{verify\_modules.py} & yes & 16a73364cb6c\\
\cref{thm:120} & laws with $16$ and $12$ sets; $344$ maximum flows & \src{cell120/\allowbreak verify\_certs.py} & yes & d0c57c3b0f9c\\
\cref{thm:oriented} & $917{,}650{,}253$ orientations up to reversal, two witnesses & \src{verify.py}, \src{replay.py} & replay & e41cac1675d4\\
\cref{thm:zd-odd} & $92{,}676$ atoms ($n=8$--$14$): $8{,}988{,}393$ pass, $6$ Farkas failures & \src{verify\_zero.py}, \src{farkas.json} & two checkers & 6420f9f969af\\
\midrule
\multicolumn{5}{@{}l}{\emph{Used only in remarks}}\\
\cref{rem:T}(a) & $1{,}653$ atoms, $60{,}356$ inputs & \src{interface/verify.py} & yes & 8f7d5bbf6b75\\
\cref{rem:T}(b) & Farkas certificate $\frac59$, $18$ columns & \src{k5\_\allowbreak simple\_farkas.py} & rerun only & e628c0cebeeb\\
$992$ vertices, \cref{sec:obl} & eight perfect matchings & \src{bridges/ring.py} & yes & 0b465efdfa19\\
\cref{rem:constants} & $C=\frac{222911}{100000}$; $905$ cones, $41{,}375$ replacements & \src{star2/star.py} & $1{,}139$ cones & 97214e2d8a34\\
\cref{rem:constants} & degree $24$, $C=\frac{8917}{4000}$; $552$ cones, $32{,}905$ replacements & \src{star3/strong.py} & polynomial only & 11c6699583e8\\
Link game on $H_8$, \cref{sec:g5} & exact primal and dual, value $\frac{40}{91}$ & \src{games.py} & yes & 37a7149bfc69\\
Hamilton decompositions, \cref{sec:prior} & $1{,}653$ atoms and Robertson's graph & \src{check\_\allowbreak divisions.py} & none & 2fb5578803dd\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Census replay.}
In Version~1 all orders through $15$ were repeated, along with $12$ of the $240$ pieces at order $16$, including those with all eight exceptional cases. At order $17$ an independent atom filter and certificate checker replayed all $1{,}200$ pieces. The filter excluded $3{,}523{,}450$ graphs. The first pass checked $15{,}464{,}540{,}467$ certificates and left $19{,}873$ cases. The second checked $163{,}948$ certificates and closed $19{,}763$ of them. Rational laws closed the last $110$. All $7{,}200/7{,}200$ piece digests matched, six per piece (graphs, atoms, first pass, uncovered cases, residual cases and second pass). The full first-pass streams must be regenerated. The release includes their digests, the two-lift certificates and the rational laws. The separate census without doubling checked $14{,}711{,}481$ certificates.

\subsection{Open problems}
\begin{enumerate}[label=\textup{\arabic*.}]
\item \emph{All atoms.} Does every atom have property $\PP$, or satisfy condition \textup{(T)} of \cref{conj:T}? Either statement would prove the bound $\frac43$ for all half-integral points. By \cref{thm:M,cor:universal} any unresolved atom for property $\PP$ has at least $18$ vertices, an induced claw, $\kappa\le18$ (if $n\ge22$), and either $\lambda\le10$ or $n\ge52$. Does every atom of even order $n\ge8$ have property $\PP$ without doubled edges? This holds for $n\le14$, while \cref{thm:zd-odd} rules it out at odd orders.
\item Does $t^*(D)\ge1/3$ hold for every Eulerian orientation of an atom? For $\lambda\ge10$, is there always a good coloring of the split graph?
\item \emph{Long half-cycles.} Prove $\frac43$ for arbitrary-wiring hexagon networks (in particular Class-$2$ cubic networks beyond Petersen $P_{10}(C_6)$), for $C_3+C_4+\le3\,C_5$ with crossing $4$-corner cuts, or for arbitrary networks of pentagons. By \cref{thm:starobst} the number of doubled corners at a hexagon must vary.
\item \emph{Rounding.} Improve the factor in \cref{thm:main-round}\textup{(a)} below $1.45$, or to $\frac{10}7$. By \cref{rem:constants}, crossing $\frac{10}7$ requires leaving the symmetric star-law assembly, and by \cref{prop:g5} raising the disjoint-pair bound requires either using the joint link law or a new source of disagreement.
\item \emph{Algorithms at $\frac43$.} \Cref{thm:M} uses separation at every atom and gives no running time. Is there a polynomial-time algorithm for the classes in that theorem?
\end{enumerate}

\section*{Declarations and Provenance}
\addcontentsline{toc}{section}{Declarations and Provenance}

\paragraph{Author and license.} James Kurz, Independent Researcher (\texttt{james.kurz@gmail.com}, ORCID \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}). This work is licensed under CC BY 4.0. There was no external funding, and the author declares no competing interests.

\paragraph{Use of AI systems.} James Kurz chose the problem and its subgoals, directed and coordinated the work, and decided which results to present. Under his direction, AI systems developed and drafted most of the mathematical arguments, wrote the programs, and prepared the text. AI systems are not authors. The author takes full responsibility for the content.

The programs and mathematical arguments were checked in part by independent implementations and by AI systems from different model families. \Cref{sec:verify} describes the scope of these checks. The paper has not undergone human peer review or proof-assistant verification.

\paragraph{Prior and concurrent work.} The library of Roberts~\cite{Roberts} reports earlier proofs of several statements treated here, as described in \cref{sec:prior,sec:jkw,sec:poly}. We claim no priority for these. Dates given for that library are commit dates in UTC.

\paragraph{Data and code.} The release manifest \src{SHA256SUMS} identifies the supplied sources, checkers and data. The Version~2 DOI identifies this release, and the concept DOI covers all versions.\par
\noindent Version~2 DOI: \ZenodoVTwoDOI\par
\noindent Concept DOI: \ZenodoDOI\par
\noindent\PublicRepoURL

\appendix
\crefalias{section}{appendix}
{\small
\section{Colorings without three-edge cuts}\label{app:coloring}
We prove \cref{prop:coloring}, using the terms of \cref{sec:colorings}.

\begin{proof}[Proof, part 1: splitting]
Suppose $S$ is a separating set of three vertices with components $A_1,A_2$ of $H-S$. Let $H_i$ be induced by $A_i\cup S$ with a triangle $T$ added on $S$. As $S$ is independent, $H_i$ is simple and $4$-regular. It is an atom: extend a cut of $H_i$ to $H$ by putting the other component on the side of the majority of $S$; if $S$ is split $2:1$, the two crossing edges of $T$ are replaced by the two edges from the single vertex to the other component. The prescribed triangle has at most one vertex in $S$, so it lies in one part, say $H_1$.

Color $H_1$ first, with the prescription if there is one. Then $T$ is not monochromatic: it is a critical set of $H_1$, and when there is a prescription it is constant on $E(T_0)$. Let $v_1$ be the vertex at which its two edges have equal color. Color $H_2$ respecting $(T,v_1)$, exchanging the colors so that the two colorings of $T$ are complementary. Delete $T$ from both and join. At each vertex of $S$ the deleted edges had complementary colors, so every vertex has degree $2$ in both colors.

Let $Y$ be a critical set of $H$ that agrees with the coloring and, if there is a prescription, is constant on $E(T_0)$. Let $\rho_0$ be the number of vertices of $S$ whose two edges to $A_1$ have different status; the same number is obtained for $A_2$. Summing degrees inside $A_1$ shows that $\rho_0$ is even. If $\rho_0=2$, each $A_i$ contains a mixed vertex, since otherwise all its edges to $S$ have the same status; that would give four mixed vertices. So $\rho_0=0$, and $Y$ has a well-defined status at each vertex of $S$ on each side. Suppose $Y$ is nonconstant on both sides. Complete $Y$ on $H_i$ by the constant triangle with the majority status. This is a nonconstant even set with at most one mixed vertex in $S$, so it has at least two mixed vertices in $A_i$, for $i=1,2$, again four in total. So $Y$ is constant on one side. Replacing this side by the triangle $T$ with the same constant status gives a critical set of the other part, with the same mixed vertices, that agrees with its coloring. If the surviving part is $H_2$, this set is constant on $T$; if it is $H_1$, the original prescription is kept. This contradicts the choice of the colorings. The orders minus $3$ add up, so the recursion has linearly many steps.
\end{proof}

\begin{proof}[Proof, part 2: atoms without separating triples]
Now a critical set is a triangle or its complement, and we must avoid monochromatic triangles, where triangles other than $T_0$ that use an edge of $T_0$ are exempt if $T_0$ is prescribed. For $K_5$ take a Hamilton cycle and its complement; if $(T_0,v_0)$ is prescribed, take a Hamilton cycle containing the prescribed two-edge path, that is, the two edges of $T_0$ at $v_0$. For the octahedron with non-edges $03,14,25$ take the Hamilton cycles $013245$ and $021534$; the symmetries give every prescription. Let $|V(H)|\ge7$. Then no edge is in three triangles, since the three common neighbors would separate its ends from the rest. There is no $K_4$, and no five vertices span eight edges, by the cut condition. No triangle has all three edges in two triangles, because the three further vertices would be distinct and separate it.

\emph{Pieces.} Set aside $T_0$ if it is prescribed. In the remaining graph set aside every triangle that shares no edge with another remaining triangle. These triangles are edge-disjoint. The remaining edges form connected components, called residual. Set-aside triangles and residual components are \emph{pieces}; each is an even set. Let $\mathcal B$ be the multigraph with the pieces as vertices and an edge, called a \emph{link}, for each vertex of $H$ lying in two pieces. If $\mathcal B$ has only one vertex, this piece is residual; then skip the choice of pivots and the splitting, and color it directly as below. Otherwise a cut of $\mathcal B$ gives an even set whose mixed vertices are the links of the cut, so it has at least three links by \cref{lem:critical}. In particular a residual piece has at least three links, and two residual pieces never share a vertex.

\emph{Choosing pivots.} We want to mark links so that every set-aside triangle has exactly one marked link and every residual piece has a number of marked links congruent to its number $d$ of links modulo $2$. Replace each residual piece by a clique on $d$ vertices, one for each of its links. Give every link weight $\frac13$ and every edge of such a clique weight $\frac2{3(d-1)}$. Every vertex has total weight $1$. We check that every odd vertex set $W$ has boundary weight at least $1$. If no clique is split, $\delta(W)$ contains at least three links. Each split clique contributes at least $\frac23$, which suffices if two cliques are split or one is split and a link crosses. If one clique is split into $d_1+d_2$ vertices and no link crosses, the pieces entirely on one side have exactly $d_1$, respectively $d_2$, links leaving them, so $d_1,d_2\ge3$ and $d\ge6$, and the contribution is $\frac{2d_1d_2}{3(d-1)}\ge\frac{2(d-3)}{d-1}\ge1$. By Edmonds' theorem the weights are a convex combination of perfect matchings, and since links have positive weight some perfect matching contains any given link. Choose one that contains the link at $v_0$ if there is a prescription. Its links are the marked ones. The clique vertices not matched by links are matched within the clique, which gives the parity.

\emph{Splitting.} At every vertex shared by a triangle and another piece whose link is not marked, split the vertex into two copies of degree $2$, one in each piece. Every connected component of the resulting graph has an even number of edges: a residual piece has as many edges as links modulo $2$, by summing degrees, and it keeps one triangle for each marked link; two triangles marked toward each other form a component with six edges. Every residual triangle surviving the split retains its edge-sharing neighbor, since a shared vertex with a set-aside triangle has only two residual incidences. Every set-aside triangle now has two vertices of degree $2$. If we color each component so that every vertex has equally many red and blue edges, the two edges of a set-aside triangle at an unmarked vertex have different colors, so the triangle is not monochromatic and its pivot is the marked vertex.

\emph{Balanced colorings without monochromatic triangles.} Steps (1), (3) and (4) below are adapted from Bertram and Hor\'ak~\cite{BertramHorak}. Call a triangle \emph{isolated} if it shares no edge with another triangle. We color, by induction on the number of triangles, every connected simple graph with vertex degrees $2$ and $4$, an even number of edges, the exclusions above, and the property that every isolated triangle has a vertex of~degree~$2$.
\begin{enumerate}[label=(\arabic*)]
\item If there is no triangle, alternate colors along an Eulerian circuit. If there is an isolated triangle, subdivide one of its edges twice, color, and give the edge the common color of the two end edges of the path. The vertex of degree $2$ keeps the triangle from being monochromatic.
\item Suppose a triangle $xyz$ shares exactly the edges $xz$ and $yz$ with other triangles, $xzv$ and $yzv'$. Then $v\ne v'$, as there is no $K_4$. Split $x$ and $y$ into copies of degree $2$, separating the edges of $xyz$ from the other two. The graph stays connected through $z,v,v'$. No other triangle contains $zv$ or $zv'$, by the exclusions. The new graph has fewer triangles and satisfies the hypotheses. In its coloring $zx$ and $zy$ have the same color, opposite to $xy$ and to $zv,zv'$, so neither $xzv$ nor $yzv'$ is monochromatic after rejoining.
\item Otherwise every non-isolated triangle lies in a diamond: triangles $xyv$, $xyv'$ sharing only $xy$. If for one of the tips, say $v$, splitting $v$ into the pair $\{vx,vy\}$ and the other pair (or doing nothing if $v$ has degree $2$) leaves only components with an even number of edges, do so and subdivide $xy$ twice. In the coloring $vx,vy$ have different colors, so $xyv$ is fine. If $xyv'$ were monochromatic, then $x$ or $y$ would have three edges of one color.
\item If this fails at both tips, each tip carries a separate branch with an odd number of edges, attached only there. Delete the four edges $vx,vy,v'x,v'y$. The middle part, containing $xy$, has $x,y$ of degree $2$ and an even number of edges. Color it, flip the color of $xy$, and give the four deleted edges the old color of $xy$; this balances $x$ and $y$. Attach to each branch a new $5$-cycle at its tip, color it, and exchange its two colors if necessary so that the two branch edges at the tip have the color opposite to the two deleted edges there. This is possible because the two edges of the $5$-cycle at the tip have equal colors. Delete the $5$-cycles. The edge $xy$ lies in no other triangle, and both diamond triangles contain both colors.
\end{enumerate}
Each step reduces the number of triangles and adds a bounded number of edges.
\end{proof}

\section{Atoms with \texorpdfstring{$\kappa\ge20$}{kappa at least 20}}\label{app:kappa}
This appendix proves \cref{thm:kappa20}, using the notation of \cref{sec:layer1}. A component of the first layer that is a short cycle has too few leaving edges for the count in \cref{lem:count}. We let every such cycle charge its leaving edges, and bound the expected charge on every edge by the budget that the other components leave over.

Fix $B=20$ and $L=9$, so $B=2L+2\le\kappa$ and $n\ge B+2$. A cycle is \emph{short} if it is induced and has length at most $9$. We use the following constants, where $\varepsilon=\frac2\ell$ is taken at $\kappa=20$; for larger $\kappa$ we use the coupling of \cref{thm:layer1} with the same retention probability $1-\varepsilon$. The signed-price argument at the end of its proof allows this, since the retention probability may be lowered to any smaller value, exactly and for every $N'$.
\begin{center}\small
\begin{tabular}{@{}lccccc@{}}
\toprule
demand & $\varepsilon$ & $a=\frac{1-\varepsilon}4$ & $\Lambda=\frac{1+2a}3$ & $\bar p=\frac{1-2a}3$ & $\sigma=\frac a3-\frac{2\Lambda}B$\\
\midrule
$\TT$ & $\frac2{17}$ & $\frac{15}{68}$ & $\frac{49}{102}$ & $\frac{19}{102}$ & $\frac{13}{510}$\\[2pt]
$\side$ & $\frac19$ & $\frac29$ & $\frac{13}{27}$ & $\frac5{27}$ & $\frac7{270}$\\
\bottomrule
\end{tabular}
\end{center}
Put $g_j=\frac1{2j}-\frac1B$. Let $Y=E(H)\setminus X$. We take the coupled law $(N',N)$ of \cref{thm:layer1} and verify~\eqref{eq:conn}. We may assume that the parts of $P$ are connected in $H$, because splitting a part into its components does not change $\delta P$ and does not decrease $c_P$. Let $C_1,\dots,C_c$ be the components of $J$ after contracting the parts of $P$. All of them are connected in $H$. As before, $s_i$ counts the ports of $X$ ending in $C_i$, $\pi_i$ all ports ending in $C_i$, and $E_i$ the number of inner edges leaving $C_i$; all these leaving inner edges lie in $Y$. Call $C_i$ \emph{short} if $s_i=0$ and $C_i$ is the vertex set of a short cycle, or $s_i=2$ and $C_i\cup r$ is. Otherwise $C_i$ is \emph{big}. A short cycle $Z$ is \emph{isolated} in an outcome if $Z$, or $Z\setminus r$ when $r\in Z$, is a short component. Let $m$ and $\beta$ be the numbers of short and big components, $y$ the number of edges of $U$ between different components, and $z$ the number of other inner edges between them, so $z=0$ for $\side$ and $z\le1$ for $\TT$.

\paragraph{Step 1: big components have large boundary.}
\begin{lemma}\label{lem:big}
If $\beta\ge2$, then $\sum_{C_i\text{ big}}E_i\ge\beta B-4$.
\end{lemma}
\begin{proof}
Call a set \emph{closed} if no edge of $X$ leaves it. In a closed set $W$ every vertex has $X$-degree at least $2$ inside $W$, so each component of $H[W]$ contains a cycle, and a component of cycle rank $1$ is an induced cycle.

\emph{Case A: only $C_1$ has $s_1>0$.} Put $W=C_1\cup r$. All unions of the other $C_i$ are closed, and so is $W$. Let $C_i$ be big with $s_i=0$. Another big $C_k$ lies in a component $D$ of $H-C_i$. The set $V\setminus D$ is connected, closed, and contains $C_i$. If $D$ and $V\setminus D$ are both bicyclic, $|\delta(D)|\ge\kappa\ge B$. If $V\setminus D$ has rank $1$, it is an induced cycle, so it equals $C_i$, which is big and hence longer than $L$, and $|\delta(D)|=2|C_i|\ge B$. If $D$ has rank $1$, it is $C_k$ or $C_k\cup r$, again a cycle longer than $L$. Since $\delta(D)\subseteq\delta(C_i)$, we get $E_i=|\delta(C_i)|-\pi_i\ge B-\pi_i$. If $C_1$ is big, the same argument with $W$ in place of $C_i$ gives $E_1=|\delta(W)|-(4-\pi_1)\ge B-(4-\pi_1)$. The total loss is at most $(4-\pi_1)+\sum_{i\ne1}\pi_i=2(4-\pi_1)\le4$, because $\pi_1\ge2$.

\emph{Case B: $s_1=s_2=2$.} Then all four ports are in $X$, $\pi_1=\pi_2=2$, and $W_i=C_i\cup r$ has inner $X$-degree at least $2$ at every vertex, $i=1,2$. Let $C_i$ be big with $s_i=0$, and let $D$ be the component of $H-C_i$ containing $r,C_1,C_2$. It is bicyclic, and $V\setminus D$ is connected, closed and contains $C_i$, so it is bicyclic or equal to the long cycle $C_i$. Hence $E_i\ge|\delta(D)|\ge B$. It remains to show that $|\delta(C_1)|\ge B$ if $C_1$ is big, and symmetrically for $C_2$; then $E_1\ge B-2$ and the total loss is at most $4$. Note that $|\delta(C_1)|=|\delta(W_1)|$, since $r$ has two edges to $C_1$ and two to $C_2$.
\begin{itemize}
\item If $W_1$ has rank $1$, it is an induced cycle, long because $C_1$ is big, and $|\delta(W_1)|\ge B$.
\item Otherwise let $D$ be the component of $H-W_1$ containing $C_2$. The set $V\setminus D$ is connected and bicyclic. If $D$ is bicyclic, $|\delta(W_1)|\ge|\delta(D)|\ge\kappa$.
\item Otherwise $\cyc(D)\le1$. The components of $H-C_1$ are $D\cup r$ and the other components $D'$ of $H-W_1$, which are closed. Let $A=V\setminus(D\cup r)$, the union of $C_1$ and all $D'$, which is connected.
 Suppose first $\cyc(A)\ge2$. If $D\cup r$ is bicyclic, $|\delta(C_1)|\ge|\delta(D\cup r)|\ge\kappa$. If not, $D\cup r$ has rank $1$ and is an induced cycle, so $D=C_2$. If this cycle is long, $|\delta(D\cup r)|\ge B$. If it is short, $C_2$ is a short component, so a second big component lies in some $D'$. This $D'$ is a long cycle or bicyclic, and $V\setminus D'$ is connected and contains $W_1$, so $|\delta(C_1)|\ge|\delta(D')|\ge B$.
 Suppose now $\cyc(A)\le1$. By~\eqref{eq:rank}, $|\delta(D\cup r)|=|\delta(A)|\ge2|A|$ and $|\delta(D)|\ge2|D|$. These two cuts have the same size, because $r$ has two edges to $D$ and two to $C_1$. So the size is at least $|A|+|D|=n-1\ge B$, and $|\delta(C_1)|\ge|\delta(D\cup r)|$.\qedhere
\end{itemize}
\end{proof}

\paragraph{Step 2: small sets.}
\begin{lemma}\label{lem:smallsets}
For $q\in\{2,3,4\}$, a connected set of cycle rank at least $q$ has at least $9+q$ vertices.
\end{lemma}
\begin{proof}
Let $S$ be connected of rank at least $q$ with $|S|\le8+q\le12$. Then $|\delta(S)|\le2|S|-2(q-1)\le18$. If every component of $H-S$ had rank at most $1$,~\eqref{eq:rank} would give $|\delta(S)|\ge2(n-12)\ge20$. So some component $T'$ is bicyclic. Its complement is connected and contains $S$, so $20\le\kappa\le|\delta(T')|\le|\delta(S)|\le18$, a contradiction.
\end{proof}
The following consequences for short cycles $Z\ne Z'$ of lengths $j,j'$ are obtained by counting vertices and rank of the union.
\begin{enumerate}[label=(F\arabic*)]
\item If they share an edge, $j+j'\ge13$; if they share three vertices, $j+j'\ge14$; if they share a vertex, $j+j'\ge12$.
\item If they are disjoint and joined by $i\in\{1,2,3\}$ edges, $j+j'\ge10+i$.
\item If $v\in Z$, $v'\in Z'$, and the edge $vv'$ is on neither cycle, then $j+j'\ge11$.
\item If they are linked through $r$, $u$ or both, then $j+j'$ plus the number of extra vertices used is at least $11$. No short cycle avoiding $r$ and $u$ has two edges to $r$ or two to $u$. If $Z$ contains $r$ but not $u$, then $t$ is the only edge from $u$ to $Z$, and symmetrically.
\end{enumerate}

\paragraph{Step 3: probabilities.} If $Z$ is isolated, the state at each $v\in Z\setminus r$ is the pair of edges of $Z$ at $v$, and all edges leaving $Z$ at vertices other than $r$ are in $Y$. (For demand $\side$ the other two ports may be in $X$ when $r\in Z$; they are not in $D_Z$ below.) Call a triangle \emph{special} if it contains exactly one of $r,u$ (for $\side$: contains $r$). For demand $\side$ there is no vertex $u$, and conditions on $u$ are void.

\begin{lemma}\label{lem:probs}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\Pr[e\in Y]=\Lambda$ for $e\in U$. A short cycle of length at least $4$ is isolated with probability at most $\bar p$.
\item A triangle containing neither $r$ nor $u$ is isolated with probability at most $p_3=\frac1{12}+\frac\varepsilon4$.
\item For demand $\TT$, a $5$-cycle is isolated with probability at most $p_5=\frac16+\frac{7\varepsilon}{48}$. For $\side$ put $p_5=\bar p$.
\item A special triangle is isolated with probability at most $p_0$, where $p_0=\frac16+\frac\varepsilon4$ for $\TT$ and $p_0=\frac{1-a}3$ for $\side$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) $e\in Y$ if $e\in N$, or $e\notin N$ and $M$ uses $e$: $a+\frac{1-a}3=\Lambda$. For an isolated $Z$ and $v\in Z\setminus r$ with cycle edges $z_1,z_2$: this is impossible if $N$ covers $v$ by $z_1$ or $z_2$; if $N$ covers $v$ by another edge the state is one of three equally likely pairs; and if $v$ is not covered, $M$ must contain a specified edge at $v$ outside $Z$, which has probability at most $\frac13$. So the probability is at most $\frac13(1-\Pr[z_1\in N]-\Pr[z_2\in N])$. For demand $\TT$ an isolated cycle cannot contain both $r$ and $u$, since it is induced and $t\notin X$. So if its length is at least $4$, it has a vertex $v\notin\{r,u\}$ with both cycle edges in $U$, and the bound is $\bar p$.

\emph{Filling a cut.} If $Z$ is isolated, and the demand is $\TT$ or $r\notin Z$, then $M$ contains every edge of $G_N$ that leaves the set of copies of $Z$. A vertex covered by an edge of $N$ leaving $Z$ contributes one such edge and an uncovered vertex contributes two. If the number $q$ of these edges is odd, a perfect matching uses an odd number of them, with mean $\frac q3$, so it uses all of them with probability at most $\frac{q-3}{3(q-1)}$. This is $0$ for $q=3$ and $\frac14$ for $q=9$.

(2) The argument in (1) also shows that, whatever $N$ is, $Z$ is isolated with conditional probability at most $\frac13$. The three edges of $Z$ are in $U$ and pairwise adjacent, so $N'$ contains exactly one of them with probability $\frac34$. Then this edge must be deleted, which has conditional probability $\varepsilon$. So the bound is $\frac13(\frac34\varepsilon+\frac14)=\frac1{12}+\frac\varepsilon4$.

(3) If $Z$ avoids $r$ and $u$, $N'$ contains on average $\frac54$ and at most two edges of $Z$, so it contains none with probability at most $\frac38$; every edge it contains must be deleted. This gives at most $\frac18+\frac{5\varepsilon}{24}\le p_5$. Otherwise let $Z=z_0x_1q_1q_2x_2$ with $z_0\in\{r,u\}$, so $e_0=x_1q_1$, $e_1=q_1q_2$ and $e_2=q_2x_2$ are in $U$. Let $b$ be the probability that $N'$ contains both $e_0$ and $e_2$. Then $N'$ contains exactly one of $e_0,e_2$ with probability $\frac12-2b$, $e_1$ with probability $\frac14$, and none of the three with probability $\frac14+b$. If $e_0$ and $e_2$ are both deleted, four vertices are uncovered and $z_0$ is covered by $t$, so $q=9$. The bound is $\frac\varepsilon{12}+\frac{b\varepsilon}4+(\frac12-2b)\frac\varepsilon3+\frac13(\frac14+b)$. It is increasing in $b\le\frac14$ and equals $p_5$ at $b=\frac14$.

(4) For $\side$ use the bound in (1) at a vertex $x_1\ne r$ of the triangle, whose cycle edges are $rx_1$ and one edge of $U$. For $\TT$ let $Z=\{z_0,x_1,x_2\}$. By \cref{lem:smallsets} neither $x_i$ is adjacent to both $r$ and $u$, so each has three edges in $U$ and is missed by $N'$ with probability $\frac14$. With probability $\frac14$ the edge $x_1x_2$ is in $N'$ and must be deleted. Let $\omega\le\frac12$ be the probability that $N'$ misses $x_1$ or $x_2$. If $N'$ covers both by edges leaving $Z$ and neither is deleted, then $q=3$ and $Z$ is not isolated. So the probability is at most $\frac\varepsilon{12}+\frac\omega3+(\frac34-\omega)\frac{2\varepsilon}3\le p_0$.
\end{proof}

\paragraph{Step 4: charging.} Let $D_Z$ be the set of edges of $U$ leaving $Z$. If $Z$ is isolated for $P$, all of them are in $\delta P$. In such an outcome let $Z$ send the charge $g_j$ to every edge of $D_Z$, where $j$ is its length. Let $E_Z$ be the number of inner edges leaving $Z$, not counting edges at $r$, and define the excess
\[\mathrm{exc}(Z)=1-\frac{E_Z}B-|D_Z|\,g_j .\]
If $Z$ neither contains nor is adjacent to $r$ or $u$, then $|D_Z|=E_Z=2j$ and the excess is $0$. The other positions are: one edge to $r$: $\frac1{2j}$; one edge to $u$ (demand $\TT$): $\frac1{2j}-\frac1B$; $r\in Z$: $\frac1j$; $u\in Z$ (demand $\TT$): $\frac1j-\frac1B$; one edge to each of $r$ and $u$, which forces $j=9$: the sum of the two corresponding terms. In one outcome only a few isolated cycles contain or touch $r$ or $u$. For demand $\TT$ there are four slots, in this order: contains $r$, touches $r$, contains $u$, touches $u$. Each slot is filled at most once. By (F2) and (F4) the lengths $j+j'$ of distinct cycles in two slots add up to at least $11,11,10,10,9,11$, for the six pairs of slots in lexicographic order. A single cycle that touches both $r$ and $u$ has length $9$. For demand $\side$ there are at most three such cycles. Two cycles through $r$ have $j+j'\ge12$ by (F1), a cycle through $r$ and one touching it have $j+j'\ge11$, and two cycles touching $r$ have $j+j'\ge10$. The sum of the excesses is thus the maximum of an explicit function over a small set of lengths between $3$ and $9$. It is at most $\frac{827}{1680}$ for $\TT$ and $\frac{11}{24}$ for $\side$, so it is below $0.6$.

\begin{lemma}\label{lem:outcome}
Let $y^*=|Y\cap U\cap\delta P|$. In every outcome in which no special triangle is isolated,
\[c-1\le\sum_{Z\text{ isolated}}|D_Z|g_{|Z|}+\frac{2y^*}B .\]
\end{lemma}
\begin{proof}
All sums are over isolated cycles. Put $\mathrm{slack}=\sum(1-\frac{E_Z}B)+\frac{2y}B-(c-1)$. Since $y\le y^*$, it suffices to show $\mathrm{slack}\ge\sum\mathrm{exc}(Z)$. Counting ends of edges, $2(y+z)=\sum_{\text{big}}E_i+\sum E_Z$.

If $\beta\ge2$, \cref{lem:big} gives $\beta\le\frac1B(2y+2z+4-\sum E_Z)$, so $\mathrm{slack}\ge1-\frac{2z+4}B\ge0.7$. If $\beta=0$, then $\mathrm{slack}=1-\frac{2z}B\ge0.9$. If $\beta=1$ and $m=0$ there is nothing to show.

Let $\beta=1$, $m\ge1$, and let $C$ be the big component with $E_{\mathrm{big}}$ inner edges leaving it. Then $\mathrm{slack}=\frac1B(E_{\mathrm{big}}-2z)$.

\emph{No two short components are joined by an inner edge.} Then $E_{\mathrm{big}}=\sum E_Z$. An edge counted by $z$ is incident with $u$, so one short component contains or touches $u$. The inequality $E_{\mathrm{big}}-2z\ge B\sum\mathrm{exc}(Z)$ holds cycle by cycle: $2j-1\ge\frac B{2j}$ if $Z$ touches $r$; $2j-2\ge Bg_j$ if it touches $u$; $2j-2\ge\frac Bj$ if $r\in Z$, $j\ge4$; $2j-3\ge\frac Bj-1$ if $u\in Z$, $j\ge4$; and $2j-3\ge B(\frac1{2j}+g_j)$ for one edge to each of $r,u$ and $j=9$.

\emph{Two short components are joined by an inner edge.} We show $E_{\mathrm{big}}\ge16+2z$, so that $\mathrm{slack}\ge0.8$. The union $S$ of the two cycles is connected and bicyclic.
\begin{itemize}
\item Suppose $C$ contains no end of a port of $X$, or all of them. Let $W=C$ or $W=C\cup r$ respectively. $W$ is connected and closed, and $S$ avoids it. Let $D$ be the component of $H-W$ containing $S$. Then $V\setminus D$ is connected, closed and contains $W$, so it is bicyclic or an induced cycle equal to $W$, which is big. In both cases $|\delta(W)|\ge|\delta(D)|\ge20$. At most two edges of $\delta(W)$ are ports, since at least two ports of $X$ end in another component, or inside $W$. If all four ports are in $X$ and $W=C$, no port ends in $C$. So $E_{\mathrm{big}}\ge18$.
\item Suppose the demand is $\side$, all four ports are in $X$, two end in $C$ and two in a short component $C_1$. If $S$ lies in a component $D'$ of $H-C$ not containing $r$, then $V\setminus D'$ contains cycles in $C\cup r$ and $C_1\cup r$, so it is bicyclic and $|\delta(C)|\ge20$. Otherwise let $D\ni r$ be the component of $H-C$ containing $S$. The set $V\setminus D$ is connected and contains $C$. If it is bicyclic, $|\delta(C)|\ge20$. If not, $|\delta(C)|\ge|\delta(D)|\ge2|V\setminus D|\ge2|C|$ by~\eqref{eq:rank}; as $C\cup r$ is a long cycle or bicyclic, $|C|\ge9$ and $|\delta(C)|\ge18$. So $E_{\mathrm{big}}\ge18-2=16$, and $z=0$.\qedhere
\end{itemize}
\end{proof}

\begin{lemma}\label{lem:outcomespecial}
Suppose the special triangle $Z_0$ can be isolated for $P$. Let $D_0=D_{Z_0}$, a set of four edges, let $\iota=1$ if $Z_0$ is isolated and $\iota=0$ otherwise, and let $y'=|(Y\cap U\cap\delta P)\setminus D_0|$. In every outcome
\[c-1\le\iota+\sum_{Z\text{ isolated},\,Z\ne Z_0}|D_Z|g_{|Z|}+\frac{2y'}B .\]
\end{lemma}
\begin{proof}
By \cref{lem:smallsets} there is only one special triangle. By (F1) and (F4) the other short cycles near the root have length at least $7$, and the sum of their excesses is at most $\frac{117}{560}$ for demand $\TT$ and at most $\frac{17}{72}$ for demand $\side$. Both numbers are below $\frac14$. Let $\sum'$ be the sum over isolated $Z\neq Z_0$, and let $\mathrm{slack}'$ be the right side minus the left side with $1-\frac{E_Z}B$ in place of $|D_Z|g_j$ and $y''$, the number of edges of $U\setminus D_0$ between components, in place of $y'$. We need $\mathrm{slack}'\ge\frac14$ or a cycle-by-cycle comparison.

If $\beta\ge2$, at most four edges counted by $y$ are in $D_0$, so \cref{lem:big} gives $\mathrm{slack}'\ge1-\frac1B(8+2z+4-\iota E_{Z_0})$, which is at least $0.3$ if $\iota=0$ and at least $0.5$ if $\iota=1$. If $\beta=0$, then $\mathrm{slack}'=1+\frac1B(2y''-\sum'E_Z)$, and the edges that contribute negatively are the at most four edges of $D_0$ and the edge counted by $z$, so $\mathrm{slack}'\ge1-\frac{10}B$.

Let $\beta=1$, and let $C$ be the unique big component. If no $Z\ne Z_0$ is isolated the claim is trivial. Otherwise $\mathrm{slack}'=\frac1B(2y''-\sum'E_Z)$. Every edge outside $D_0$ from $C$ to an isolated cycle $Z\neq Z_0$ contributes at least $1$ to the bracket, except that the edge counted by $z$ contributes at least $-2$ in total; an edge of $D_0$ ending in such a cycle contributes $-1$.

\emph{Some two short components are joined.} As in \cref{lem:outcome}, $E_{\mathrm{big}}\ge16+2z$. If $\iota=1$, let $b_0$ be the number of inner edges from $Z_0$ to $C$ and $f_0$ the number of edges of $D_0$ ending in other short components. Then $b_0+f_0\le5$, because at most five inner edges leave $Z_0$, and the bracket is at least $E_{\mathrm{big}}-b_0-f_0-2z\ge11$. If $\iota=0$, the four edges of $D_0$ lower the count by at most $2$ each, so it is at least $E_{\mathrm{big}}-8-2z\ge8$. Both exceed $\frac B4=5$.

\emph{No two are joined.} If $\iota=1$, no edge of $D_0$ ends in another isolated cycle, and the comparison is cycle by cycle as in \cref{lem:outcome}. If $\iota=0$, let $Z$ have length $j$ and let $i\ge1$ edges of $D_0$ end in $Z$ and leave it. It is disjoint from $Z_0$: otherwise $j=9$ and they share one vertex, so the union has at most $11$ vertices and rank at least $2+i\ge3$, against \cref{lem:smallsets}. For $i=4$ the union has at most $12$ vertices and rank at least $5$, impossible. So (F2) gives $i\le j-7\le2$ and $j\ge8$, and the contribution of $Z$ is at least $2j-2-2i-2\ge10>B\,\mathrm{exc}(Z)$. Cycles with $i=0$ are treated as before.
\end{proof}

\paragraph{Step 5: no edge is overcharged.} For $e=vv'\in U$ let $\mathrm{load}_v(e)$ be the expected charge that $e$ receives from isolated cycles, other than a special triangle, that contain $v$ but not $e$.

\begin{lemma}\label{lem:loads}
Let $l$ be the least length of a short cycle through $v$ avoiding $e$ that can be isolated for $P$. If there is no such cycle, $\mathrm{load}_v(e)=0$. Otherwise $\mathrm{load}_v(e)\le H_l$, where
\[H_3=p_3g_3,\quad H_4=\bar pg_4+(\Lambda-\bar p)g_9,\quad H_5=p_5g_5+(\Lambda-p_5)g_8,\quad H_6=\bar pg_6+(\Lambda-\bar p)g_7,\]
and $H_l=\Lambda g_l$ for $l=7,8,9$. After moving charges between edges without changing the total, every edge of $U\cap\delta P$ receives at most $\sigma$.
\end{lemma}
\begin{proof}
The events ``$Z$ is isolated'', over the cycles $Z$ through $v$ avoiding $e$, are disjoint and imply $e\in Y$, so their probabilities add up to at most $\Lambda$. Two such cycles share an edge at $v$, because their edges at $v$ are two of the three edges other than $e$. So $j+j'\ge13$ by (F1). For $l\le6$ the cycle of length $l$ is therefore unique and the others have length at least $13-l$; for $l=3$ there is no other, since $13-3>9$. Now use \cref{lem:probs}. The values are:
\begin{center}\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
$l$ & $3$&$4$&$5$&$6$&$7$&$8$&$9$\\\midrule
$H_l/\sigma$, demand $\TT$ & $\frac{161}{312}$&$\frac{191}{312}$&$\frac{421}{832}$&$\frac{134}{273}$&$\frac{21}{52}$&$\frac{49}{208}$&$\frac{49}{468}$\\[2pt]
$H_l/\sigma$, demand $\side$ & $\frac12$&$\frac{151}{252}$&$\frac12$&$\frac{71}{147}$&$\frac{39}{98}$&$\frac{13}{56}$&$\frac{13}{126}$\\
\bottomrule
\end{tabular}
\end{center}
If cycles occur at only one end of $e$, the charge is at most $\max_lH_l<\sigma$. Otherwise the least lengths $l,l'$ at the two ends satisfy $l+l'\ge11$ by (F3). The table gives $H_l+H_{l'}\le\sigma$ for all such pairs with one exception, the pair $(4,7)$ for demand $\TT$, where the sum is $\frac{317}{312}\sigma$. The largest other values are $\frac{17417}{17472}\sigma$ at $(5,6)$ for $\TT$ and $\frac{1759}{1764}\sigma$ at $(4,7)$ for $\side$. So for demand $\side$ no charge has to be moved.

\emph{The pair $(4,7)$, demand $\TT$.} Let $Q\ni v$ be the $4$-cycle, $e\notin Q$. By \cref{lem:smallsets} the vertex $v'$ is on no $4$-cycle, and $e$ is its only edge to a $4$-cycle. All short cycles through $v'$ avoiding $e$ have length at least $7$. For each isolated cycle $Z\ni v'$ avoiding $e$ whose other leaving edge $e'$ at $v'$ is in $U$, move one tenth of the charge of $Z$ on $e$ to $e'$.

If $v'$ is adjacent to neither $r$ nor $u$, all charges from $v'$ are eligible for this move, and the edge $e$ now receives at most $H_4+\frac9{10}H_7\le\frac{761}{780}\sigma$. If $v'$ is adjacent to $r$ or to $u$, the charge of the cycles that avoid both $e$ and this port cannot be moved; this event has probability at most $\bar p$, and the total is at most $\frac{2165}{2184}\sigma$. The vertex $v'$ is not adjacent to both $r$ and $u$: otherwise it would lie on the triangle with $r$ and $u$, which is joined to $Q$ by $e$, and their union would be a connected set of cycle rank at least $2$ with at most seven vertices, against \cref{lem:smallsets}.

Consider the receiving edge $e'=v'v''$. For a fixed $e'$ the two edges at $v'$ other than $e$ and $e'$ must be the edges of the cycle $Z$. So the state at $v'$ is this pair in every contributing event, which has probability at most $\frac13$. Hence $e'$ receives in transferred charge at most $\frac1{10}\cdot\frac13g_7\le0.03\sigma$ from $v'$. It does not end in a $4$-cycle, so it is not itself of type $(4,7)$. By \cref{lem:smallsets}, applied to $Q$, $v'$ and a further cycle, $v''$ is on no triangle and no $4$-cycle avoiding $e'$. Cycles through $v'$ that avoid $e'$ but use $e$ contain $v$, so they have length at least $8$ by (F1), and $\mathrm{load}_{v'}(e')\le H_7$ before the move. So $e'$ receives at most $H_7+0.03\sigma+\max(H_5,H_6,H_7+0.03\sigma)<\sigma$.
\end{proof}

\paragraph{Step 6: conclusion.}
\begin{proof}[Proof of \cref{thm:kappa20}]
Let $q=|U\cap\delta P|$. Recall $\E[y^*]=\Lambda q$ and $\sigma+\frac{2\Lambda}B=\frac a3$.

If no special triangle can be isolated for $P$, take expectations in \cref{lem:outcome}. By \cref{lem:loads} the charges add up to at most $\sigma q$, so $\E[c-1]\le(\sigma+\frac{2\Lambda}B)q=\frac a3q$.

If the special triangle $Z_0$ can be isolated, take expectations in \cref{lem:outcomespecial}. The $q-4$ edges outside $D_0$ contribute at most $\frac a3(q-4)$. An edge $x_iv'\in D_0$ receives no charge from cycles through $x_i$: such a cycle avoiding the edge would share an edge with $Z_0$ and have length at least $10$. Cycles through $v'$ avoiding it have length at least $8$ by (F3). So it receives at most $\Lambda g_8$, and no charge is moved to it, because $Z_0$, $v'$ and a $4$-cycle would span at most eight vertices. Finally
\[p_0+4\Lambda g_8\le\tfrac{4a}3:\qquad\tfrac{449}{2040}\le\tfrac5{17}\ (\TT),\qquad\tfrac{17}{60}\le\tfrac8{27}\ (\side).\]
Hence $\E[c-1]\le\frac a3q$ in all cases, and \cref{lem:connector} applies.
\end{proof}

At $\kappa=18$ the argument breaks: two hexagons may then share an edge, and eight pairs of lengths violate the bound of \cref{lem:loads}.

\section{Atoms at cyclic connectivity twelve and short cycles}\label{app:lambda12}
This appendix proves \cref{thm:lambda12-51,thm:no-adj-hex} in the notation of \cref{sec:layer1,app:kappa}.

\subsection{Atoms with \texorpdfstring{$\lambda\ge12$}{lambda at least 12} and \texorpdfstring{$n\le51$}{n at most 51}}\label{app:lambda12-51}

\begin{finitelemma}\label{fl:ex6}
No graph of girth at least $6$ on $m$ vertices with $1\le m\le13$ satisfies $2e\ge3m-2$. Consequently, in a $4$-regular graph $H$ of girth at least $6$, every nonempty subset $S\subset V(H)$ with $|\delta(S)|\le|S|+2$ satisfies $|S|\ge14$.
\end{finitelemma}
\begin{proof}[How the finite check proves this]
For $m\le3$ the edge bound is immediate. For $4\le m\le13$, \src{ex6.py} uses \src{geng} to enumerate triangle-free, square-free graphs with $2e\ge3m-2$ and rejects every candidate by finding a pentagon. Now use $|\delta(S)|=4|S|-2e(S)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:lambda12-51}]
Atoms with $n\le17$ are covered by \cref{fl:k5,thm:census}, so assume $18\le n\le51$. By the girth argument in the proof of \cref{lem:count}, $2g\ge\lambda(H)\ge12$, hence $H$ has girth at least $6$.

\emph{Step 1: terminals and middle vertices.} Start from the ideal-rate matching law $N'=N_0\cup N'^\circ$ of \cref{thm:layer1}, with $\Pr[e\in N'^\circ]=\frac14$ for all $e\in U$. Fix an outcome $N'$. Call an edge of $N'$ other than $t$ a \emph{link}; links are pairwise vertex-disjoint. Let the \emph{blocks} be the components of $\hat G-N'$ after deleting its bridges, so blocks and bridges form a forest. A \emph{terminal} is either a leaf block, or a bridgeless component of $\hat G-N'$ when $\hat G-N'$ has a bridge elsewhere (a \emph{closed} component). A vertex of $H$ is \emph{full} in a set $Q$ of copies if both its copies lie in $Q$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{At least $9$ links leave any set $Q$ of copies left by exactly one edge of $\hat G-N'$.} \Cref{lem:bridgecost} with $\lambda\ge12$ gives $|N'\cap\delta(Q)|\ge10$, and at most one edge of $N'$ is $t$.
\item \emph{Every terminal $Q$ has at least $14$ full vertices.} Let $S$ be the set of full vertices of $Q$. If $Q$ is a leaf whose bridge is not a spoke, $Q$ consists of both copies of $S$ and every edge of $\delta(S)$ except the bridge lies in $N'$, so $|\delta(S)|\le|S|+1$. If $Q$ is a leaf whose bridge is the spoke of $v$, every edge of $\delta(S)$ not incident to $v'$ lies in $N'$ and $v'$ has two $H$-edges, so $|\delta(S)|\le|S|+2$. If $Q$ is closed, $\delta(S)\subseteq N'$ and $|\delta(S)|\le|S|$. Moreover $S\ne\emptyset$: otherwise $Q$ would be a single copy $v'$ left only by its spoke in $\hat G-N'$, forcing both $H$-edges at $v'$ into the matching $N'$. \Cref{fl:ex6} gives $|S|\ge14$.
\item \emph{At least $9$ links leave every terminal.} For leaves this is (a). For a closed component $Q$, every component $S_1$ of $H[S]$ and $H-S$ satisfies $|\delta(S_1)|\le|S_1|<2|S_1|$, hence is bicyclic by~\eqref{eq:rank}, giving $|\delta(S)|\ge\kappa(H)\ge\lambda(H)\ge12$ and at least $11$ leaving links.
\item \emph{At most $3$ terminals.} Full sets of distinct terminals are pairwise disjoint, so $14k\le n\le51$ gives $k\le3$. Call vertices of $H$ that are full in no terminal \emph{middle} vertices; there are at most $n-14k$ of them. Note that a vertex $v\in V(H)$ split by a spoke bridge (either at a terminal or at an internal bridge) is not full in any terminal, hence counts as a middle vertex, and because $N'$ is a matching of $H$, the pair $\{v',v''\}$ carries at most one link end.
\end{enumerate}

\emph{Step 2: three disjoint repairs of size at most $2$.} Suppose $\hat G-N'$ has a bridge. We construct three pairwise disjoint sets $R_1,R_2,R_3$ of one or two links such that $\hat G-(N'\setminus R_i)$ is bridgeless for each $i=1,2,3$. Adding edges to a graph creates no new bridge; a link inside one tree component of the block-bridge forest puts every bridge on the tree path between its ends (and itself) on a cycle, and two links from a closed component to blocks $B,B'$ of one tree do the same for the $B$--$B'$ path. Since a bridge exists, some tree has at least two leaves, so the $k\le3$ terminals are: two leaves of a path; two leaves of a path and one closed component; or three leaves of one tree (which has a unique branch block $B_0$ of degree $3$).

\emph{Case 1: two terminals $L,L'$.} The forest is one path of bridges $b_1,\dots,b_m$ from $L$ to $L'$. If at least three direct links join $L$ and $L'$, take three as singletons. Otherwise there are $d\le2$ direct links. Order the links at $L$ by decreasing reach along the path, and those at $L'$ likewise, placing the $d$ direct links first in the same order. Let $\ell_i,\ell'_i$ be the $i$-th links ($i=1,2,3$). If $\ell_3$ and $\ell'_3$ together cover every bridge, so do $R_i=\{\ell_i,\ell'_i\}$ for $i=1,2,3$ (singletons for $i\le d$), which are pairwise disjoint. Otherwise some bridge $b_s$ is crossed by neither $\ell_3$ nor $\ell'_3$. Then at most two links at $L$ and two at $L'$ cross $b_s$, so at least $7$ links from $L$ end at middle vertices before $b_s$, at least $7$ from $L'$ end at middle vertices after $b_s$, and by (a) at least $9-4=5$ middle-to-middle links cross $b_s$. This requires $7+7+10=24$ distinct middle vertices and $n\ge28+24=52>51$, a contradiction.

\emph{Case 2: three terminals $T_1,T_2,T_3$.} There are at most $51-42=9$ middle vertices. Let $x_{ij}$ be the number of links between $T_i$ and $T_j$, $o_i=x_{ij}+x_{ik}$, and $m_i$ the number of links from $T_i$ to middle vertices. By (c) and (d), $o_i+m_i\ge9$ and $m_1+m_2+m_3\le9$.
\begin{itemize}
\item If all $o_i\ge3$, then $x=x_{12}+x_{13}+x_{23}$ satisfies $2x\ge27-9=18$, so $x\ge9$, and $\max x_{ij}=x-\min o_k\le x-3$. Hence the links between terminals contain three disjoint pairs of two links of different types. For three leaves, each pair covers all bridges of the tree; if $T_3$ is closed and $T_1,T_2$ are leaves, a $\{13,23\}$ pair covers the path via $T_3$, and any pair containing a $12$-link reduces to that singleton link.
\item If some $o_i\le2$, then $m_i\ge7$, so $T_j,T_k$ have together at most $2$ links to middle vertices and at most $2$ to $T_i$, giving $x_{jk}\ge9-4=5$. If $T_i$ is closed, take three $jk$-links as singletons. If $T_k$ is closed and $T_i,T_j$ are leaves, $Q=T_j\cup T_k$ is left by one edge of $\hat G-N'$ but by at most $4$ links, contradicting (a). If all three are leaves, let $b$ be the bridge nearest $B_0$ on the $T_i$-leg and $Q$ the $T_i$-side of $b$. By (a), at least $9$ links leave $Q$. At most $9-7=2$ middle link ends do not touch $T_i$, so at least $7$ of these $9$ links start in $T_i$; at most $o_i\le2$ end in $T_j\cup T_k$, leaving at least $5$ links from $T_i$ across $b$ to middle vertices on the $T_j$--$T_k$ path. Pairing three of them with three of the $x_{jk}\ge5$ links between $T_j$ and $T_k$ gives three disjoint $2$-link repairs.
\end{itemize}

\emph{Step 3: non-uniform law and constant slack.} Put $N=N'$ if $N'$ is good, and otherwise $N=N'\setminus R_\alpha$ with $\alpha\in\{1,2,3\}$ uniform. Draw $M$ from Edmonds' law on $G_N$ and form $X$ as in \cref{sec:layer1}. Put $l_e=\Pr[e\in N'\setminus N]$ and $a_e=\Pr[e\in N]=\frac14-l_e\ge0$ for $e\in U$. The proof of \cref{lem:states} conditions on $N$ and uses only convexity, so all state laws remain valid, with $\Pr[e\in X]=\frac23(1-a_e)$ on $U$ and $\frac23$ on inner edges outside $U$. The separation proof of \cref{lem:connector} holds verbatim with edge-dependent budgets $\frac{a_e}3$ on $U$, so a node law exists provided
\begin{equation}\label{eq:nonunif}
\E[c_P(J)-1]\le\sum_{e\in U\cap\delta P}\frac{a_e}3\qquad\text{for every partition }P\text{ of }V(H)\setminus r.
\end{equation}

Fix $P$ and let $y^*=|\{e\in U\cap\delta P:e\notin X\}|$. When $c=c_P(J)\ge2$, \cref{lem:count} with $\lambda\ge12$ and $z\le1$ gives $c-1\le\frac{2y^*+2z+4}{12}-1\le\frac{y^*}6-\frac12$; for $c=1$ the left side is $0$. Thus deterministically $c-1\le\frac{y^*}6-\frac16\min(y^*,3)$. Using $\Pr[e\notin X]=\frac{1+2a_e}3$,
\[\sum_{e\in U\cap\delta P}\frac{a_e}3-\frac{\E[y^*]}6=\sum_{e\in U\cap\delta P}\frac{4a_e-1}{18}=-\frac29\,\E[k],\qquad k=|(N'\setminus N)\cap\delta P|.\]
Hence~\eqref{eq:nonunif} follows if $\E[\min(y^*,3)\mid N']\ge\frac43\E[k\mid N']$ for every $N'$. If $N'$ is good, $k=0$. Otherwise put $i=|(R_1\cup R_2\cup R_3)\cap\delta P|$. Every edge of $N$ avoids $X$, so $y^*\ge i-k$; each link is deleted with probability $\frac13$, so $\E[k\mid N']=\frac i3$, and $k\le2$. If $i\ge5$, then $y^*\ge3$ and $\frac43k\le\frac83<3$; if $i=4$, then $\min(y^*,3)\ge2>\frac{16}9=\frac43\E[k\mid N']$; if $i\le3$, then $\E[\min(y^*,3)\mid N']\ge i-\E[k\mid N']=\frac{2i}3\ge\frac{4i}9=\frac43\E[k\mid N']$. This proves~\eqref{eq:nonunif} and hence \cref{thm:lambda12-51}.
\end{proof}

\subsection{No adjacent hexagons below \texorpdfstring{$\kappa=20$}{kappa equal to 20}}\label{app:no-adj-hex}

\begin{lemma}[Path-repair matching law]\label{lem:pathrepair}
Let $H$ be a $4$-edge-colorable atom and $6\le b\le\kappa(H)$ a finite integer. Put $\ell=b-3$ for $\TT$ and $\ell=b-2$ for $\side$. A rate-$a$ matching law exists for every $0<a\le(\ell-2)/(4(\ell-1))$.
\end{lemma}
\begin{proof}
Choose one of the four color classes $M$ uniformly. Deleting $M$ from the split graph leaves a subdivision of $H-M$, bridgeless since any two remaining colors form cycles. Put $N'=N_0\cup(M\cap U)$. In passing to $\hat G-N'$, a side demand restores one edge, creating at most one bridge. For $\TT$ nothing changes if $t\in M$. Otherwise pair $t$ with the edge of $M$ at each of its ends. This choice is immaterial after deletion of $t$, since suppressing the degree-two half recovers the same cubic vertex. Removing $t$ creates bridges only between its ends, hence on a path of blocks. Restoring the two matching edges at these ends shortens the path or attaches a component at an end. The remaining bridges therefore form one path after contraction of the bridgeless blocks.

Retain every block as a node, including isolated nodes. If the path is nonempty, number it $0,\ldots,h$, direct its edges backwards with capacity $\ell$, and bidirect each link in $M\cap U$ with unit capacity. A cut from $0$ to $h$ with no outgoing path edge consists of a prefix and any set of isolated nodes. It has at least $\ell$ outgoing links by \cref{lem:bridgecost}. Integral flow, after cancellation of opposite uses, supplies $\ell$ paths with disjoint link sets. Restoring the links of any one path removes all bridges, since it closes a directed walk with the backwards path. If there are no bridges restore nothing.

For signed prices on $U$ write $P,Q$ for the sums of positive prices and absolute negative prices respectively. Restoring a cheapest path for positive costs and averaging over $M$ retains free weight at least $((1-1/\ell)P-Q)/4$. Repairing only the positive part as in \cref{thm:layer1} gives $(1-2/\ell)P/4$. Mixing with weights $(\ell-2)/(\ell-1)$ and $1/(\ell-1)$ gives $(\ell-2)(P-Q)/(4(\ell-1))$. Separation proves the endpoint, and mixing with $N_0$ gives all smaller rates.
\end{proof}
Note that \cref{lem:probs}(1) ($\Pr[Z\text{ isolated}]\le\bar p=\frac{1-2a}3$ for cycles of length at least $4$) uses only the unconditional marginal $a$ and needs no coupling $(N',N)$.

\begin{proof}[Proof of \cref{thm:no-adj-hex}]
We use the triangle-free part of \cref{app:kappa} with $B\in\{14,16,18\}$, $L=B/2-1$, $n\ge B+2$ and $\kappa\ge B$. Here are the changes to the counts. In \cref{lem:smallsets} the bound is $L+q$ by the same rank calculation. For (F1) sharing an edge or vertex requires length sum at least $B/2+3$ or $B/2+2$, respectively. In (F2) and (F3) use $B/2+i$ and $B/2+1$. The six slot bounds of Step~4 are $B/2+(1,1,0,0,-1,1)$ in the same order, and a cycle touching both ends of $t$ has length $L$. The three side bounds are $B/2+(2,1,0)$. For $\beta\ge2$ or $\beta=0$ the slack bounds are $1-(2z+4)/B$ and $1-2z/B$. For one big component and adjacent short components the proof gives $E_{\rm big}\ge B-4+2z$ (use $|C|\ge L$ in the split-port case), hence slack at least $(B-4)/B$. Otherwise the cycle-by-cycle inequalities hold for $j\ge4$, with $j=L$ in the last one. The exact comparisons below are checked in \src{check\_noadjhex.py}. Put $g_j=1/(2j)-1/B$, $\Lambda=(1+2a)/3$, $\bar p=(1-2a)/3$ and $\sigma=a/3-2\Lambda/B$.

\emph{Part (a) (bipartite, $\kappa\ge16$).} Atoms with $n\le16$ are covered by \cref{thm:census}; since $H$ is bipartite and $4$-regular, $n$ is even, so assume $n\ge18=B+2$ with $B=16$, $L=7$. All cycles are even, so the only short cycles have lengths $4$ and $6$ (no special triangles). Apply \cref{lem:pathrepair} with $\ell=13$ ($\TT$) and $\ell=14$ ($\side$). Because $H$ is bipartite and no two hexagons share an edge, no two short cycles share an edge: a square sharing an edge with either would give a bicyclic set on at most eight vertices, contrary to the bound $L+2=9$. Thus $H_4=\bar p g_4$ and $H_6=\bar p g_6$. By (F3), $l+l'\ge9$, leaving $(4,6)$ and $(6,6)$.
\begin{itemize}
\item Demand $\TT$: $\varepsilon=\frac1{12}$, $a=\frac{11}{48}$, $\Lambda=\frac{35}{72}$, $\bar p=\frac{13}{72}$, $\sigma=\frac1{64}$. Then $H_4/\sigma=\frac{13}{18}$, $H_6/\sigma=\frac{13}{54}$, so $(H_4+H_6)/\sigma=\frac{26}{27}<1$ and $2H_6/\sigma=\frac{13}{27}<1$, with root excess at most $\frac12\le\frac58$.
\item Demand $\side$: $\varepsilon=\frac1{13}$, $a=\frac3{13}$, $\Lambda=\frac{19}{39}$, $\bar p=\frac7{39}$, $\sigma=\frac5{312}$. Then $H_4/\sigma=\frac7{10}$, $H_6/\sigma=\frac7{30}$, so $(H_4+H_6)/\sigma=\frac{14}{15}<1$ and $2H_6/\sigma=\frac7{15}<1$, with root excess at most $\frac5{12}\le\frac34$.
\end{itemize}

\emph{Part (b) ($4$-edge-colorable, $\lambda\ge12$, $\kappa\ge14$).} For $n\le16$ use \cref{thm:census}; for $n\ge17$, $\lambda\ge12$ gives girth at least $6$ and $n\ge26\ge B+2$ with $B=14$, $L=6$. The only short cycles are hexagons, and no two share an edge, so $H_6=\bar pg_6$ with $g_6=\frac1{12}-\frac1{14}=\frac1{84}$. Apply \cref{lem:pathrepair} with $\ell=11$ ($\TT$) and $\ell=12$ ($\side$):
\begin{itemize}
\item Demand $\TT$: $\varepsilon=\frac1{10}$, $a=\frac9{40}$, $\Lambda=\frac{29}{60}$, $\bar p=\frac{11}{60}$, $\sigma=\frac1{168}$, giving $2H_6/\sigma=\frac{11}{15}<1$ and root excess at most $\frac5{14}\le\frac47$.
\item Demand $\side$: $\varepsilon=\frac1{11}$, $a=\frac5{22}$, $\Lambda=\frac{16}{33}$, $\bar p=\frac2{11}$, $\sigma=\frac1{154}$, giving $2H_6/\sigma=\frac23<1$ and root excess at most $\frac13\le\frac57$.
\end{itemize}

\emph{Part (c) (general, $\lambda\ge12$, $\kappa\ge18$, no $C_6$ sharing an edge with $C_6$ or $C_7$).} After the census cases, the girth bound again gives $n\ge26\ge B+2$ with $B=18$, $L=8$, so girth is at least $6$ (no triangles, squares, or pentagons). Apply \cref{thm:layer1} directly.
\begin{itemize}
\item Demand $\side$ ($\ell=16$, $\varepsilon=\frac18$, $a=\frac7{32}$, $\Lambda=\frac{23}{48}$, $\bar p=\frac3{16}$, $\sigma=\frac{17}{864}$): even if a $6$-cycle shares an edge with a $7$-cycle, $H_6=\bar pg_6+(\Lambda-\bar p)g_7=\frac{17}{1728}=\frac12\sigma$ and $H_7=\Lambda g_7<\frac12\sigma$, so every pair in $\{6,7,8\}^2$ has sum at most $\sigma$, with root excess at most $\frac13\le\frac79$.
\item Demand $\TT$ ($\ell=15$, $\varepsilon=\frac2{15}$, $a=\frac{13}{60}$, $\Lambda=\frac{43}{90}$, $\bar p=\frac{17}{90}$, $\sigma=\frac{31}{1620}$): since no $6$-cycle shares an edge with a $6$- or $7$-cycle, any second short cycle through $v$ avoiding $e$ alongside a $6$-cycle has length $8$, giving $H_6=\bar pg_6+(\Lambda-\bar p)g_8=\frac{47}{6480}$, while $\sigma=\frac{124}{6480}$ and $H_7=\Lambda g_7=\frac{86}{217}\sigma$. Thus $2H_6/\sigma=\frac{47}{62}<1$, $(H_6+H_7)/\sigma=\frac{673}{868}<1$, and $2H_7/\sigma=\frac{172}{217}<1$, with root excess at most $\frac7{18}\le\frac23$.
\end{itemize}
In all three parts no charge is moved, and \cref{lem:connector} yields property $\PP$.
\end{proof}

\section{Line graphs}\label{app:line}
This appendix proves \cref{thm:line}. We first determine which line graphs are atoms and construct the four triangle laws. The two thirds laws need more care, because the root then couples the choices at two matching edges.

\subsection{Which line graphs are atoms, and the tools}
\begin{lemma}\label{lem:lineatom}
Let $H=L(B)$ be connected and $4$-regular, where $B$ is a simple graph, and let $B^+$ be obtained from $B$ by deleting its isolated vertices. Then $H$ is an atom if and only if $B^+=K_{1,5}$, in which case $H=K_5$, or $B^+$ is a $3$-connected cubic graph.
\end{lemma}
For cubic $B$ this is also shown in~\cite[Section~2]{WuPengB}.
\begin{proof}
Replace $B$ by $B^+$, which is connected. An edge $uv$ of $B$ has $\deg u+\deg v-2=4$ neighbors in $H$, and edges with a common end have the same pair of end degrees, so all edges do: $\{1,5\}$, $\{2,4\}$ or $\{3,3\}$. In the first case $B=K_{1,5}$ and $H=K_5$ is an atom. In the second case the four edges at a vertex of degree $4$ form a $K_4$ in $H$ with exactly four leaving edges, and there are at least four other vertices, so $H$ is not an atom.

Let $B$ be cubic. Color $E(B)$ with two colors, each used at least twice. A vertex of $B$ is \emph{mixed} if it sees both colors. The cut of $H$ between the color classes has exactly two edges for each mixed vertex. So all nontrivial cuts of $H$ have at least six edges if and only if every such coloring has at least three mixed vertices, and then $H$ is an atom, since it is connected and all its cuts are even: a cut $\delta(\{e\})$ has four edges. If $B$ is $3$-connected and the set $X$ of mixed vertices has at most two elements, then $B-X$ is connected and nonempty and all its vertices see the same single color. An edge of the other color has both ends in $X$, so there is at most one, a contradiction. If $B$ is not $3$-connected, then, as connectivity and edge-connectivity agree for cubic graphs, it has an edge cut with at most two edges. Let $S$ be one side, and give the edges inside $S$ one color and all others the second color. At most two vertices are mixed. Since $3|S|=2|E(S)|+j$ with $j\in\{1,2\}$ and $B$ is simple, $|E(S)|\ge2$, and the same holds for the other side.
\end{proof}

From now on $B$ is a simple $3$-connected cubic graph and $H=L(B)$. A vertex of $H$ is an edge $e$ of $B$. An edge of $H$ is a triple $(b;e,e')$, where $e,e'$ are two edges of $B$ at the vertex $b$. The \emph{clique pairing} $\clp(e)$ at $e=bb'$ has as blocks the two edges of $H$ at $b$ and the two at $b'$. For a set $X$ of vertices of $B$ let $\delta(X)$ be the set of edges of $B$ that leave $X$.
\begin{itemize}
\item[(E)] By Edmonds' theorem~\cite{EdmondsPM} there is a random perfect matching $M$ of $B$ with $\Pr[e\in M]=\third$ for every $e$, because $|\delta(X)|$ is odd, hence at least $3$, for every odd set $X$. We call this an \emph{Edmonds law}.
\item[(C)] If $X$ is nonempty and proper and $|\delta(X)|=3$, then $|X|$ is odd, so $|M\cap\delta(X)|\ge1$ always; its mean is $1$, so $|M\cap\delta(X)|=1$ for every $M$ in the support. Hence \emph{if $M$ is in the support, $X$ is nonempty and proper, and $\delta(X)\subseteq M$, then $|\delta(X)|\ge4$}.
\item[(NW)] By the theorem of Nash-Williams and Tutte~\cite{NashWilliams,Tutte} a multigraph has two edge-disjoint spanning trees if and only if for every partition of its vertices into $k$ classes at least $2(k-1)$ edges join different classes.
\end{itemize}
The combination of (E), (C) and (NW) on line graphs is used in~\cite{WuPengB,KurzHalf}. What is new here is the control of the pairing at every vertex.

\paragraph{The even set of an oriented matching.} Fix $M$ in the support. For every $e\in M$ choose a nonempty set of its ends, its \emph{detour ends}. If an end $b$ of $e$ is not a detour end, then $e$ is \emph{direct} at $b$. At each vertex $b$ of $B$, let $e$ be the edge of $M$ and $a,c$ the other two edges. We put into a set $J^+$
\[(b;e,a)\text{ and }(b;e,c)\ \text{ if $e$ detours at $b$,}\qquad (b;a,c)\ \text{ if $e$ is direct at $b$.}\]
This defines an even set $J^+\subseteq E(H)$. The state at the root is $s=J^+\cap\delta_H(r)$, and $J=J^+\setminus s$. The following is immediate.

\begin{lemma}\label{lem:J}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The state at $e\in M$ is the block of $\clp(e)$ at its detour end, or the full state if both ends are detour ends.
\item If $e=bb'\notin M$, then $J^+$ has exactly one edge at $e$ at each of $b$ and $b'$, so the state crosses $\clp(e)$. Its neighbor at $b$ is the edge $m_b\in M$ at $b$ if $m_b$ detours at $b$, and the third edge at $b$ otherwise. Moreover $m_b\ne m_{b'}$.
\item For each cycle $Z$ of the $2$-factor $B-M$, the edges of $Z$ and the edges of $M$ that detour at a vertex of $Z$ lie in one component of $J^+$. If none of the latter is in the full state, this component is a cycle.
\end{enumerate}
\end{lemma}

We always choose $M$ from an Edmonds law and then the detour ends at random, such that $y_e^b=\Pr[e\text{ is direct at }b\mid M]$ is the same for all $M\ni e$. An edge $e$ of $B$ is \emph{fair} if, whenever it belongs to $M$, it has exactly one detour end, and $y=\frac12$ at both ends. All other edges of $B$ are called \emph{special}. Fairness only concerns the conditional rule for a single edge, so the choices of two fair edges may be coupled. Different coupled pairs are always chosen independently given $M$.

\begin{lemma}\label{lem:trans}
Let $e=bb'$, and suppose that, conditional on each supported $M\not\ni e$, the detour choices for the two matching edges $m_b$ and $m_{b'}$ are independent and at least one of $m_b,m_{b'}$ is fair. Then the state at $e$ is a block of each of the two crossing pairings with probability $\third$. If moreover $e$ is never in the full state, then the state at $e$ is universal.
\end{lemma}
\begin{proof}
Given $M\not\ni e$, the neighbor of $e$ at the fair end is uniform and independent of the neighbor at the other end, so each crossing pairing has conditional probability $\frac12$. If $e\in M$ and the state is not full, it is a block of $\clp(e)$.
\end{proof}

\paragraph{Doubled edges.} Let $Q_M$ be a multigraph whose vertices are the cycles of $B-M$ (in one case below, the pieces of these cycles after two vertices have been removed) and whose edges are some of the edges of $M$. We choose a random spanning tree $T$ of $Q_M$, independently of the detour choices given $M$. For every $e\in T$ that is not in the full state we double one edge of $H$ at the end $b$ where $e$ is direct, namely $(b;e,a)$ or $(b;e,c)$. This joins $e$, which lies in the component of its detour end, to the component of the cycle through $b$. So $J^+\cup D$ is connected. In each application we check that the vertices of $Q_M$ correspond to connected parts of $J$; then $J\cup D$ is connected on $V(H)-r$. The rule for the choice is as follows. Suppose that at most one of the other two edges at $b$ is special. If $h$ is this special edge and $k$ is the third edge, double $(b;e,h)$ with probability $y_h^b$ and $(b;e,k)$ with probability $1-y_h^b$. If both are fair, double each with probability $\frac12$.

\begin{lemma}\label{lem:lineloads}
Let $b$ be a vertex of $B$ with edges $h,k,k'$, where $k,k'$ are fair, and let $y=y_h^b$. Let $\omega_e$ be an upper bound for $\Pr[e\in T\mid M]$ for all $M\ni e$. All three edges of $H$ at $b$ have load at most $\twothirds$ if
(a) $\omega_k,\omega_{k'},\omega_h\le\frac12$, or if (b) $\omega_k=\omega_{k'}=0$ and $\omega_h\le1$.
\end{lemma}
\begin{proof}
Exactly one of $h,k,k'$ is in $M$, each with probability $\third$. So $\Pr[(b;k,k')\in J^+]=\third(1+y)$ and $\Pr[(b;h,k)\in J^+]=\third(2-y)$. An edge $k\in T$ that is direct at $b$ occurs with probability at most $\omega_k/6$, and $h\in T$ direct at $b$ with probability at most $\omega_hy/3$. By the rule,
\[\Pr[(b;k,k')\in D]\le\tfrac16(\omega_k+\omega_{k'})(1-y),\qquad \Pr[(b;h,k)\in D]\le\tfrac16(\omega_k+\omega_h)y .\]
In case (a) the loads are at most $\third(1+y)+\third(1-y)=\twothirds$ and $\third(2-y)+\third y=\twothirds$. In case (b) they are at most $\third(1+y)\le\twothirds$ and $\third(2-y)+\third y=\twothirds$. If $h$ is fair too, the same computation applies with $y=\frac12$.
\end{proof}

\subsection{The triangle laws}

\begin{proposition}\label{prop:lineT}
For every root $r$ of $H=L(B)$ and every port $t$ there is a node law with root law $\TT_t$ that is universal at every $v\ne r$.
\end{proposition}
\begin{proof}
Let $r=xy$ and $t=(x;r,f)$, let $f=xw$ and $g=xz$ be the other edges at $x$, and let $f',g'$ be the other edges at $y$. The vertices $w,z,x,y$ are distinct. Take $M$ from an Edmonds law. All edges are fair and chosen independently, except that
\begin{center}
$r$ is direct at $x$ and detours at $y$;\quad $f$ is direct at $x$ and detours at $w$;\quad $g$ detours at $x$ and is direct at $z$.
\end{center}
The special edges $r,f,g$ meet at $x$, so $M$ contains exactly one of them.

\emph{Root.} If $r\in M$, the state at $r$ consists of $(y;r,f')$ and $(y;r,g')$. If $f\in M$, then $J^+$ contains $(x;r,g)$, and if $g\in M$, then $J^+$ contains $(x;g,r)$ and $(x;g,f)$. So for $r\notin M$ the root uses the port $(x;r,g)$ and one of its two ports at $y$. The edge of $M$ at $y$ is $f'$ or $g'$, which is fair, so each has probability $\frac12$. Thus the root law is $\TT_t$.

\emph{Universality.} For $e\notin M$, $e\ne r$, at most one of $m_b,m_{b'}$ is special, and the choices are independent, so \cref{lem:trans} applies. No full state occurs.

\emph{Connectivity on $V(H)-r$.} The set $J^+$ is a disjoint union of cycles, one for each cycle of $B-M$, and removing $r$ turns the cycle through $r$ into a nonempty path. So the components of $J$ on $V(H)-r$ correspond to the cycles of $B-M$. Let $Q_M$ have the cycles of $B-M$ as vertices and $M\setminus\{r,f\}$ as edges. Consider a partition of its vertices into $k\ge2$ classes, with vertex sets $X_1,\dots,X_k$ in $B$. Then $\delta(X_i)\subseteq M$, so $|\delta(X_i)|\ge4$ by (C), and at least $2k$ edges of $M$ join different classes. At most one of them is $r$ or $f$. By (NW), $Q_M$ has two edge-disjoint spanning trees. Let $T$ be one of them, each with probability $\frac12$. So $\Pr[e\in T\mid M]\le\frac12$ for all $e$, and it is $0$ for $e=r,f$.

\emph{Doubled edges.} No edge of $T$ is direct at $x$, since $g$ detours there; so nothing is doubled at $x$. At $y$ the special edge is $h=r$ with $y_r^y=0$, so ports are not doubled.

\emph{Loads.} The only inner edge at $x$ is $(x;f,g)$, which is in $J$ if and only if $r$ or $g$ is in $M$, so its load is $\twothirds$. Each of $y,w,z$ has exactly one special edge, and all other vertices have none. So \cref{lem:lineloads}(a) applies at every vertex other than $x$.
\end{proof}

\subsection{The thirds laws}\label{sec:thirds}
Let $r=xy$, $f=xw$, $g=xz$, $f'=yw'$ and $g'=yz'$, and write $\clp=\clp(r)$ when the root is meant. We name the ports by the edges $f,g,f',g'$. The two pairings $p\ne\clp$ at $r$ are $\pr{ff'}{gg'}$ and $\pr{fg'}{gf'}$. \emph{We assume that $B$ is neither $K_4$ nor $K_{3,3}$.} This is no loss, since $L(K_4)=C_6(1,2)$ and $L(K_{3,3})=C_3\bx C_3$ are covered by \cref{thm:cayley}.

\paragraph{Basic choices for $\ZZ_p$.} Take $M$ from an Edmonds law. If $r\in M$, then $r$ detours at both ends. If $r\notin M$, let $m_x,m_y$ be the edges of $M$ at $x$ and $y$. By \cref{lem:J}(ii) the state of $r$ is determined by whether $m_x$ detours at $x$ and whether $m_y$ detours at $y$, bijectively at each end. We \emph{couple} $m_x$ and $m_y$ so that the state of $r$ is each block of $p$ with probability $\frac12$; each of the two edges remains fair. All other edges are fair and independent, except as changed below. The root law is $\ZZ_p$. The edge $r$ is special with $y=0$ at both ends.

An edge $m$ of $B$ is \emph{weak} if there is a set $X\subseteq V(B)\setminus\{x,y\}$ with $\delta(X)=\{a,a',m\}$, $a\in\{f,g\}$, $a'\in\{f',g'\}$.

\begin{lemma}\label{lem:weak}
There is at most one weak edge. If $m$ is weak, then $m$ has no end in $\{x,y\}$, and for every $M$ in the support $m\in M$ if and only if $r\in M$.
\end{lemma}
\begin{proof}
Let $m$ be weak with $X$ as above. First, $m\notin\{f,g,f',g'\}$: if, say, $\delta(X)=\{f,f',g\}$, then $\delta(X\cup\{x\})=\{r,f'\}$, but $B$ has no $2$-edge cut; the other cases are symmetric. Let $X^*=V(B)\setminus(\{x,y\}\cup X)$. It is nonempty, since otherwise $\delta(X)=\{f,g,f',g'\}$ would have four edges. As the edges at $x$ and $y$ are $r,f,g,f',g'$, the edge $m$ joins $X$ to $X^*$, and $\delta(X^*)$ consists of $m$ and the other two of $f,g,f',g'$. Replacing $X$ by $X^*$ if necessary, we may assume $a=f$.

If $r\in M$, then $a,a'\notin M$, and (C) for $X$ gives $m\in M$. If $m\in M$, then (C) for $X$ and $X^*$ shows that none of $f,g,f',g'$ is in $M$, so $r\in M$.

Suppose that $X\neq Y$ satisfy $\delta(X)=\{f,a',m\}$ and $\delta(Y)=\{f,a'',m_2\}$. Both contain $w$ and miss $x$, so $X\cap Y$ and $X\cup Y$ are nonempty and proper, and by submodularity both have exactly three leaving edges. If $a'=a''$, then $f$ and $a'$ leave $X\cap Y$; let $c$ be its third edge. If $S=X\setminus Y$ is nonempty, then an edge leaving $S$ goes to $X\cap Y$ and is $c$, or it leaves $X$ and is $m$. So $|\delta(S)|\le2$, a contradiction. Hence $X\subseteq Y$, and by symmetry $X=Y$. If $\{a',a''\}=\{f',g'\}$, then $f,f',g'$ all leave $X\cup Y$, so $\delta(X\cup Y)=\{f,f',g'\}$ and $\delta(X\cup Y\cup\{y\})=\{f,r\}$, a $2$-edge cut, a contradiction.
\end{proof}

\begin{lemma}\label{lem:trees}
There is a random edge set $T$, determined solely by $M$ and additional coins, not containing $r$, such that doubling one edge of $H$ for each $e\in T$ not in the full state, as above, makes $J\cup D$ connected and spanning on $V(H)-r$. If there is no weak edge, then $\Pr[e\in T\mid M]\le\frac12$ for all $e$. If $m$ is weak, then this holds for all $e\ne m$, and $\Pr[e\in T\mid M]=0$ for every $e\neq m$ that meets an end of $m$.
\end{lemma}
\begin{proof}
In both cases we first describe pieces of the $2$-factor $B-M$ and use them as vertices of $Q_M$. All edges and detoured ends at one piece lie in one component of $J$. If a nonroot matching edge is in the full state, it belongs to the components at both of its ends, so the components of $J$ are unions of what belongs to several pieces, and it links these pieces without being doubled. We always choose the tree on the original pieces.

\emph{Case $r\notin M$.} As in \cref{prop:lineT}, the pieces are the cycles of $B-M$. Let $Q_M$ have the edge set $M$, without the edges of $M$ at the ends of $m$ if $m$ is weak. In that case $m\notin M$ by \cref{lem:weak}, and we have removed at most two edges. At least $2k$ edges of $M$ join different classes of a partition into $k\ge2$ classes, so at least $2k-2$ edges of $Q_M$ do. Apply (NW) and choose one of two edge-disjoint spanning trees with probability $\frac12$ each.

\emph{Case $r\in M$.} Now $J^+$ contains the paths $f,r,g$ at $x$ and $f',r,g'$ at $y$, and removing $r$ cuts them. So the pieces are the components of $(B-M)-\{x,y\}$, where $f$ belongs to the component of $w$, and so on. All of these are nonempty, because $x$ and $y$ are not adjacent in $B-M$ and every cycle has at least three vertices. A piece may be a single vertex. Take them as the vertices of $Q_M$, and $M\setminus\{r\}$ as the edges, with $m$ taken twice if it is weak (then $m\in M$).

Let $X_1,\dots,X_k$, $k\ge2$, be the vertex sets of the classes of a partition, and let $c$ be the number of edges of $M$ between different classes. Then $\sum_i|\delta(X_i)|=2c+4$, where $4$ counts $f,g,f',g'$. We bound $|\delta(X_i)|$ from below.
\begin{itemize}
\item If $X_i$ contains none of $w,z,w',z'$, then $\delta(X_i)\subseteq M$ and $|\delta(X_i)|\ge4$ by (C).
\item If $\delta(X_i)$ contains all of $f,g,f',g'$, then $\delta(X_i\cup\{x,y\})=\delta(X_i)\setminus\{f,g,f',g'\}$ is contained in $M$ and nonempty, so $|\delta(X_i)|\ge8$.
\item Let $x,y$ lie on different cycles of $B-M$. Then the class containing $w$ contains $z$, and the class containing $w'$ contains $z'$. If these are different classes and $X_i$ is the first one, then $\delta(X_i\cup\{x\})=(\delta(X_i)\setminus\{f,g\})\cup\{r\}\subseteq M$, so $|\delta(X_i)|\ge5$. The same holds for the other class.
\item Let $x,y$ lie on the same cycle. It is cut into two paths, each of which joins an end of $f$ or $g$ to an end of $f'$ or $g'$. If they are in different classes $X_1,X_2$, then $\delta(X_1)$ consists of some $a\in\{f,g\}$, some $a'\in\{f',g'\}$ and edges of $M$. So $|\delta(X_1)|\ge3$, with equality only if $\delta(X_1)=\{a,a',m_1\}$ with $m_1$ weak. The same holds for $X_2$.
\end{itemize}
If there is no weak edge, then $2c+4\ge4k$, that is $c\ge2(k-1)$. If $m$ is weak, at most two classes have only three leaving edges, so $2c+4\ge4k-2$ and $c\ge2k-3$; if there is such a class, then $m$ runs between classes and counts twice in $Q_M$, and otherwise $c\ge2(k-1)$ as before. In all cases at least $2(k-1)$ edges of $Q_M$ join different classes. Apply (NW) and choose one of the two trees with probability $\frac12$ each. As $m\in M$, no other edge of $M$ meets an end of $m$.
\end{proof}

\paragraph{Loads.} At $x$ and $y$ the special edge is $r$ with $y=0$, so ports are never doubled, and the ends of a weak edge are not $x$ or $y$. If every vertex has at most one special edge, then \cref{lem:lineloads}(a) applies at every vertex that is not an end of a weak edge. At an end of a weak edge $m$ we apply \cref{lem:lineloads}(b) with $h=m$, provided the other two edges there are fair. So \emph{all loads are at most $\twothirds$}, and it remains to choose the detours so that the vertices $e\ne r$ of $H$ are universal.

\begin{proposition}\label{prop:caseI}
If $r$ lies on a triangle of $B$, then for both pairings $p\ne\clp$ there is a node law with root law $\ZZ_p$ that is universal at every $e\ne r$.
\end{proposition}
\begin{proof}
Let $v$ be the third vertex of the triangle, and name the edges so that $g=xv$ and $g'=yv$. Let $h=vu$ be the third edge at $v$. If $w=w'$ or $u\in\{w,w'\}$, then $x,y,v$ and this vertex form a set with at most two leaving edges, so $B=K_4$, which is excluded. So $u,w,w'$ are distinct, and $r$ lies on only one triangle. By (C) for the triangle, $M$ contains exactly one of $f,f',h$. So $M$ meets $\{r,f,g,f',g',h\}$ in $\{r,h\}$, $\{f,g'\}$ or $\{f',g\}$, each with probability $\third$. The edge $h$ is weak, with $X=\{v\}$.

We make $h$ special: \emph{if $p=\pr{fg'}{gf'}$, then $h$ detours at $v$ and is direct at $u$; if $p=\pr{ff'}{gg'}$, then $h$ is direct at $v$ and detours at $u$.} Every vertex still has at most one special edge.

\emph{The edges $e\notin\{r,g,g'\}$.} The coupled pairs are $f,g'$ and $f',g$. The only edges of $B$ that join an end of $f$ to an end of $g'$, that is $\{x,w\}$ to $\{y,v\}$, are $r$ and $g$, and similarly $r$ and $g'$ for the other pair. Two special edges are in $M$ together only for $r,h$, and the edges joining $\{x,y\}$ to $\{v,u\}$ are $g,g'$. So \cref{lem:trans} applies to $e$.

\emph{The edge $g$,} with neighbors $r,f$ at $x$ and $g',h$ at $v$. First let $f,g'\in M$. At $x$ the neighbor of $g$ is $f$ if $f$ detours at $x$ and $r$ otherwise. At $v$ it is $g'$ if $g'$ detours at $v$, that is if $g'$ is direct at $y$, and $h$ otherwise. If $p=\pr{fg'}{gf'}$, the root state is $\{f,g'\}$ (then $f$ detours at $x$ and $g'$ detours at $y$) or $\{g,f'\}$ (then both are direct), so the state of $g$ is $\{f,h\}$ or $\{r,g'\}$. If $p=\pr{ff'}{gg'}$, the root state is $\{f,f'\}$ (then $f$ detours at $x$ and $g'$ is direct at $y$) or $\{g,g'\}$, so the state of $g$ is $\{f,g'\}$ or $\{r,h\}$. Now let $r,h\in M$. The neighbor at $x$ is $r$, and at $v$ it is $h$ if $h$ detours at $v$ and $g'$ otherwise. With our choice the state of $g$ is $\{r,h\}$ if $p=\pr{fg'}{gf'}$ and $\{r,g'\}$ if $p=\pr{ff'}{gg'}$. In both cases one crossing pairing of $g$ has probability $\third$ from $f,g'\in M$, and the other one has probability $\third$ from $r,h\in M$. The remaining probability $\third$ is that of $g\in M$. So $g$ is universal. The edge $g'$ is treated in the same way after exchanging $x$ with $y$.
\end{proof}

A \emph{Möbius ladder} with $k$ rungs is the cycle $C_{2k}$ together with its $k$ long diagonals, and a \emph{prism} with $k$ rungs is $C_k\bx K_2$. The \emph{rungs} are the long diagonals, respectively the edges of the $K_2$-factors, and the other edges are the \emph{rails}.

\begin{proposition}\label{prop:caseII}
If $r$ lies on no triangle of $B$, and $B$ is not a Möbius ladder with an even number $k\ge4$ of rungs in which $r$ is a rung, then for both pairings $p\ne\clp$ there is a node law with root law $\ZZ_p$ that is universal at every $e\ne r$.

If $B$ is a Möbius ladder with an even number $k\ge4$ of rungs and $r$ is a rung, then there are a vertex $e_*\ne r$ of $H$ and two different pairings $\sigma_1,\sigma_2$ at $e_*$, both different from $\clp(e_*)$, such that for the two pairings $p_1,p_2\ne\clp$ there are node laws with root laws $\ZZ_{p_1},\ZZ_{p_2}$ that are universal at every $e\neq r,e_*$ and at $e_*$ avoid all pairings except $\sigma_1$, respectively $\sigma_2$. Moreover, there is a node law with root law $\ZZ_{\clp}$ that is universal at every $e\ne r$.
\end{proposition}

If $r$ lies on no cycle of length at most $4$, the basic choices already prove \cref{prop:caseII}: no edge $e\ne r$ joins an end of $m_x$ to an end of $m_y$, so \cref{lem:trans} applies to every $e\neq r$. Squares through $r$ create a correlation at the opposite edge, which can propagate along a ladder. The proof has to compensate~for~it.

\begin{proof}[Proof of \cref{thm:line}]
By \cref{lem:lineatom} we have to treat $K_5=C_5(1,2)$ and $L(B)$ for a simple $3$-connected cubic graph $B$. The graphs $K_5$, $L(K_4)$ and $L(K_{3,3})$ are covered by \cref{thm:cayley}. For all other $B$ fix a root $r$ and a marking $\mu$. \Cref{prop:lineT} gives the four triangle laws. We need two different thirds laws that avoid $\mu$ and apply~\eqref{eq:six}. If we are not in the exceptional case of \cref{prop:caseII}, take $\ZZ_p$ for the two pairings $p\ne\clp$; these laws exist and are universal off $r$. In the exceptional case the same choice works if $\mu(e_*)\notin\{\sigma_1,\sigma_2\}$. If $\mu(e_*)=\sigma_1$ use $\ZZ_{p_2}$ and $\ZZ_{\clp}$, and if $\mu(e_*)=\sigma_2$ use $\ZZ_{p_1}$ and $\ZZ_{\clp}$.
\end{proof}

\subsection{Squares and ladders: proof of \texorpdfstring{\cref{prop:caseII}}{the ladder proposition}}\label{app:ladders}
Here $B$ is a simple $3$-connected cubic graph other than $K_4$ and $K_{3,3}$, $r=xy$ lies on no triangle, and we modify the basic choices for a pairing $p\ne\clp$ at $r$.

Let $\Gamma$ be the set of edges of $B$ between $\{w,z\}$ and $\{w',z'\}$. For each $e_1=a_1b_1\in\Gamma$ with $a_1\in\{w,z\}$ and $b_1\in\{w',z'\}$ define its \emph{ladder}: put $a_0=x$, $b_0=y$, let $a_{i+1}$ be the neighbor of $a_i$ other than $a_{i-1}$ and $b_i$, and define $b_{i+1}$ similarly. Let $U\ge1$ be maximal such that $a_ib_i$ is an edge for $1\le i\le U$ and the vertices $a_0,\dots,a_U,b_0,\dots,b_U$ are distinct. The \emph{rungs} are $e_i=a_ib_i$, $0\le i\le U$, with $e_0=r$, and the \emph{rail pairs} are $R_i=\{a_ia_{i+1},b_ib_{i+1}\}$, $0\le i\le U$.

\begin{lemma}\label{lem:ladderends}
Let $W=\{a_0,\dots,a_U,b_0,\dots,b_U\}$. Either $a_{U+1}$ and $b_{U+1}$ are outside $W$ and are equal or not adjacent, or $B$ is a prism or a Möbius ladder with $k=U+1$ rungs, $r$ among them, and $\{a_{U+1},b_{U+1}\}=\{x,y\}$.
\end{lemma}
\begin{proof}
At most four edges leave $W$: the third edges at $x$ and at $y$, and $a_Ua_{U+1}$, $b_Ub_{U+1}$. All other vertices of $W$ have their three neighbors in $W$. If $a_{U+1}\in W$, then it is $x$ or $y$, so at most two edges leave $W$ and $W=V(B)$. The remaining two half-edges join $b_U$ to the other one of $x,y$. The same holds for $b_{U+1}$. If both are outside $W$, distinct and adjacent, then $U$ was not maximal.
\end{proof}
We call the second alternative \emph{circular}. It does not depend on the choice of $e_1\in\Gamma$: if $B$ is a prism or a Möbius ladder in which $r$ is a rung, then $\Gamma$ consists of the two neighboring rungs, because $B$ is not $K_{3,3}$ and $r$ is on no triangle, and the ladder from either one is all of $B$.

\begin{lemma}[Rail identity]\label{lem:rail}
Let $B$ have a $4$-cycle with edges $e,l,e^*,l^*$ in cyclic order, where $e=ab$, $l=aa^*$, $l^*=bb^*$, $e^*=a^*b^*$, and let $n,n^*$ be the third edges at $a^*,b^*$. For an Edmonds law, $\Pr[l,l^*\in M]=\Pr[n,n^*\in M]$. So in a ladder $\Pr[R_i\subseteq M]=:q$ does not depend on $i$.
\end{lemma}
\begin{proof}
Let $\pi_S$ be the probability that $M$ meets the $4$-cycle exactly in $S$. From $\pi_e+\pi_{ee^*}=\pi_{e^*}+\pi_{ee^*}=\third=\pi_l+\pi_{ll^*}=\pi_{l^*}+\pi_{ll^*}$ and $\sum_S\pi_S=1$ we get $\pi_\emptyset=\pi_{ee^*}+\pi_{ll^*}-\third$. Now $M$ contains $n$ and $n^*$ if and only if it meets the $4$-cycle in $\emptyset$ or $\{e\}$, and this has probability $\pi_\emptyset+\third-\pi_{ee^*}=\pi_{ll^*}$.
\end{proof}

\paragraph{Types.} Let $R_i\subseteq M$. We may couple the two edges of $R_i$ in one of two ways: \emph{parallel}, that is both detour at level $i$ or both are direct there, and then the same is true at level $i+1$; or \emph{anti}, that is exactly one of them detours at level $i$. Consider a rung $e_j\notin M$ with $j\in\{i,i+1\}$ and $R_i\subseteq M$. Its four neighbors in $H$ are the two rails below and the two rails above. By \cref{lem:J}(ii), under parallel coupling the state at $e_j$ consists of the two rails below or of the two rails above, which are the blocks of a pairing we call $\mathrm{Par}$. Under anti coupling the state is a block of the pairing $\mathrm{Anti}$, whose blocks contain one rail below and one above, on different sides. In each case both blocks have probability $\frac12$. For $r=e_0$ and a ladder starting with $e_1$, the condition that the root state is a block of $p$ means, when $R_0\subseteq M$, that $R_0$ is coupled with the type $\tau_0=\mathrm{Par}$ if $p$ joins the two edges of $R_0$ and $\tau_0=\mathrm{Anti}$ otherwise.

\paragraph{Plan in the non-circular case.} For every $e_1\in\Gamma$ and $i=1,\dots,U$ couple $R_i$, whenever it is contained in $M$, with the type $\tau_i$ that equals $\tau_0$ for even $i$ and is the opposite type for odd $i$.

\begin{lemma}\label{lem:noncirc}
In the non-circular case the plan is consistent and every $e\ne r$ is universal.
\end{lemma}
\begin{proof}
\emph{1. Structure of $\Gamma$.} Suppose that two edges of $\Gamma$ share an end, say $w$ is adjacent to $w'$ and $z'$. Then $\Gamma=\{ww',wz'\}$. Indeed, only $g$ and the third edges at $w'$ and $z'$ leave $\{x,y,w,w',z'\}$. If $w'z'$ were an edge, only $g$ would leave. If $z$ were adjacent to $w'$, then adding $z$ would leave at most two leaving edges, so $V(B)=\{x,y,w,z,w',z'\}$ and $B=K_{3,3}$, which is excluded; the same holds for $z'$. In this case the ladder of $ww'$ has $a_2=z'$ and $b_2=s'$, the third neighbor of $w'$. These are different, and they are not adjacent, since otherwise $\{x,y,w,w',z',s'\}$ would have at most two leaving edges, so $g$ would end at $s'$ and $B=K_{3,3}$. So $U=1$, and likewise for $wz'$. If no two edges of $\Gamma$ share an end, $\Gamma$ is a matching with at most two edges.

\emph{2. The coupled pairs that occur for the same $M$ are disjoint.} These pairs are $\{m_x,m_y\}$ (if $r\notin M$) and the $R_i$ with $i\ge1$. Different rail pairs of one ladder have no common edge, and no $R_i$ with $i\ge1$ has an edge at $x$ or $y$, as $a_{U+1},b_{U+1}\notin W$. Now consider two ladders, for $\Gamma=\{ww',zz'\}$ after renaming, with vertex sets $W_1,W_2$. Suppose first that $W_1\cap W_2=\{x,y\}$. The only edges that can leave $W_1\cup W_2$ are the four outer edges $a_Ua_{U+1}$, $b_Ub_{U+1}$ of the two ladders. A common edge of their rail pairs would be an outer edge of both and would join $W_1$ to $W_2$. Then at most two edges would leave the union, so it would be $V(B)$ and the other two outer edges would coincide as well. Then $a_{U+1},b_{U+1}$ for the first ladder would be the ends of the last rung of the second, hence adjacent, against the maximality of $U$. Suppose now that $W_1\cap W_2$ is larger, and let $j\ge1$ be the first level of the second ladder that meets $W_1$. If $j=1$, then, say, $z\in W_1$. All vertices of $W_1$ other than $x,y,a_U,b_U$ have their three neighbors along the first ladder, so the edge $xz$ is one of its outer edges. Then $a_{U+1}$ or $b_{U+1}$ is in $W_1$, and by \cref{lem:ladderends} we are in the circular case, a contradiction. If $j\ge2$, the edge by which the second ladder enters $W_1$ is an outer edge of the first. Then $W_1$ together with the levels $1,\dots,j-1$ of the second ladder has at most two leaving edges, so it is $V(B)$, and $a_{U+1},b_{U+1}$ are the two ends of rung $j-1$ of the second ladder. They are adjacent, distinct and outside $W_1$, against the maximality of $U$. In the case where $\Gamma$ has two edges with a common end, the rail pairs are $\{wz',w's'\}$ and $\{ww',z's''\}$, where $s''$ is the third neighbor of $z'$, and they are disjoint.

\emph{3. Which edges feel a coupling?} Only an edge $e\ne r$, $e\notin M$, that joins an end of one edge of a coupled pair to an end of the other. For $\{m_x,m_y\}$ the ends are $\{x,a\}$ and $\{y,b\}$ with $a\in\{w,z\}$, $b\in\{w',z'\}$. As $r$ is on no triangle, $xb$ and $ya$ are not edges, so $e=ab\in\Gamma$ is the first rung of its ladder and $R_0\subseteq M$. For $R_i$ with $i\ge1$ the candidates are $e_i=a_ib_i$; $a_{i+1}b_{i+1}$, which is $e_{i+1}$ if $i<U$ and not an edge if $i=U$ (and if $a_{U+1}=b_{U+1}$, then $R_U$ is never contained in $M$); and $a_ib_{i+1}$, $b_ia_{i+1}$. The last two are not edges: the neighbors of $a_i$ are $a_{i-1},b_i,a_{i+1}$, and $b_{i+1}$ is not one of them, since $b_{i+1}=a_{i+1}$ is the case just excluded; the same holds for $b_i$. So only the rungs $e_1,\dots,e_U$ are affected.

\emph{4. Edges other than $r$ and the rungs $e_1,\dots,e_U$} are universal by \cref{lem:trans}, since by step 3 the choices at their two ends are independent, and $r$ is the only special edge.

\emph{5. The rung $e_i$, $1\le i\le U$.} If $e_i\notin M$, then at $a_i$ the matching contains the rail below or the rail above, and the same at $b_i$. The events $R_{i-1}\subseteq M$ (both below) and $R_i\subseteq M$ (both above) each have unconditional probability $q$ by \cref{lem:rail}, and each implies $e_i\notin M$. In the first event the state is a block of the pairing given by the type $\tau_{i-1}$, and in the second one a block of the pairing given by $\tau_i$, which is the other one. In the remaining mixed case the two edges of $M$ are fair and not coupled with each other, so each crossing pairing has conditional probability $\frac12$. In total each crossing pairing has probability $q+\frac12(\twothirds-2q)=\third$. Finally $e_i\in M$ has probability $\third$, and $e_i$ is never in the full state.
\end{proof}

\paragraph{The circular case.} Now $B$ is a prism or a Möbius ladder with rungs $e_0=r,e_1,\dots,e_{k-1}$. Here $k\ge4$, or $k=3$ and $B$ is the prism: $k=2$ gives $K_4$, and the Möbius ladder with $k=3$ is $K_{3,3}$. The rail pairs $R_i$, $0\le i\le k-1$, run between the levels $i$ and $i+1$ modulo $k$, and $R_0,R_{k-1}$ are the two rail pairs at $r$. The type of a coupling makes sense regardless of the twist: it is parallel if both rails detour at level $i$ or both at level $i+1$. When $M$ contains $R_0$ or $R_{k-1}$, the root condition couples this pair with a type $\tau_0$, respectively $\tau_{k-1}$. We have $\tau_0=\tau_{k-1}$, since $p$ joins the two edges of $R_0$ if and only if it joins those of $R_{k-1}$.

Steps 2 to 5 of \cref{lem:noncirc} hold with the following change. The pairs $R_i$ with $1\le i\le k-2$ are disjoint from $\{m_x,m_y\}$. If $\{m_x,m_y\}$ is not a rail pair, then it consists, up to exchanging $x$ and $y$, of the edge $xa_1$ of $R_0$ and an edge $yc$ of $R_{k-1}$ with $c$ on level $k-1$. The edges of $B$ joining $\{x,a_1\}$ to $\{y,c\}$ are $r$ and possibly $a_1c$, as $r$ is on no triangle. If $a_1c$ is an edge, then $k=3$ and $a_1$ is adjacent to a neighbor of $y$ by a rail, so $B$ is the Möbius ladder with three rungs, which is excluded. So such a pair affects no $e\ne r$. Hence every $e_i$, $1\le i\le k-1$, is universal provided that $R_{i-1}$ and $R_i$ have opposite types.

\emph{$k$ odd.} Let $\tau_i=\tau_0$ for even $i$ and the opposite type for odd $i$. Then $\tau_{k-1}=\tau_0$ as required, and all $e\ne r$ are universal.

\emph{$k$ even, prism.} Instead of an arbitrary Edmonds law use the uniform law on the following three perfect matchings: all rungs; the rails $a_ia_{i+1}$ with $i$ even together with $b_ib_{i+1}$ with $i$ odd; and the rails $a_ia_{i+1}$ with $i$ odd together with $b_ib_{i+1}$ with $i$ even. Its marginals are $\third$, and no $R_i$ is ever contained in $M$, so there is nothing to compensate and all $e\ne r$ are universal.

\emph{$k\geq 4$ even, Möbius ladder.} There is no weak edge. To see this, let $|\delta(X)|=3$. The rails form a cycle of length $2k$, which crosses $\delta(X)$ in exactly two edges, so $X$ or its complement is an arc of at most $k$ vertices. All rungs at this arc leave it, so it is a single vertex. If $X$ came from a weak edge, this vertex would be in $X$, since the complement of $X$ contains $x$ and $y$, and it would be adjacent to both $x$ and $y$; but $r$ lies on no triangle. Let $j=2$, so $2\le j\le k-2$. Let the types alternate for $0\le i\le j-1$, and let them alternate for $j\le i\le k-1$ with $\tau_{k-1}=\tau_0$. Then $\tau_j=\tau_{j-1}=:\sigma$, because $\tau_j=\tau_0$ if and only if $k-1-j$ is even, that is if and only if $j$ is odd. All $e_i$ with $i\ne0,j$ are universal as before.

For $e_*=e_j$ we proceed as follows. When $e_j\in M$, let it be in the full state with conditional probability $3q$ and otherwise detour at a uniformly random end; note $q\le\third$. This choice is independent of all other choices given $M$. So $e_j$ is special with $y=\frac12(1-3q)$ at both ends. No edge of $B$ joins an end of $e_j$ to an end of $r$, because $j\notin\{1,k-1\}$. So for an edge $e\notin M$ the edges of $M$ at its two ends are never both special, and \cref{lem:trans} still applies to all rails. No vertex has two special edges, and \cref{lem:lineloads}(a) applies everywhere. \cref{lem:trees} is not affected, since an edge in the full state joins the components at its two ends without being doubled. For the law of the state at $e_j$ we obtain, from the three contributions in step 5 and from $e_j\in M$,
\[P_\sigma=2q+\bigl(\third-q\bigr)=\third+q,\qquad P_{\sigma'}=\third-q,\qquad P_{\clp(e_j)}=\third-q,\qquad \Pr[F]=q,\]
where $\sigma'$ is the other crossing pairing and we identify types with pairings at $e_j$. By definition this law avoids $\clp(e_j)$ and $\sigma'$. It does not avoid $\sigma$, since $q>0$. Otherwise no supported matching contains a rail pair. A matching containing a rung must then contain the next rung, since otherwise both rails to the following level are forced. So it contains all rungs. A matching without rungs is alternating on the rail cycle and contains a rail pair since $k$ is even. So every supported matching would consist of all rungs, against the marginals of the rails. For the two pairings $p\ne\clp$ at $r$ the types $\tau_0$ are opposite, so the exceptional pairings $\sigma$ are different. This proves the second paragraph of \cref{prop:caseII} except for the law $\ZZ_{\clp}$.

\begin{lemma}\label{lem:Zkappa}
Let $B$ be the Möbius ladder with an even number $k\ge4$ of rungs and let $r$ be a rung. There is a node law with root law $\ZZ_{\clp}$ that is universal at every $e\ne r$.
\end{lemma}
\begin{proof}
The rails form the cycle $x\,a_1\cdots a_{k-1}\,y\,b_1\cdots b_{k-1}\,x$ of length $2k$. Delete $r$ and suppress $x$ and $y$. This gives the Möbius ladder $B'$ with the $k-1\ge3$ rungs $e_1,\dots,e_{k-1}$ and the rail cycle $a_1\cdots a_{k-1}b_1\cdots b_{k-1}$ of length $2(k-1)$, in which $\varphi=b_{k-1}a_1$ replaces the path through $x$ and $\psi=a_{k-1}b_1$ the path through $y$. The edges $\varphi$ and $\psi$ are at distance $k-1$ on this cycle, which is odd, so its two alternating perfect matchings $A,A'$ satisfy $\varphi\in A$ and $\psi\in A'$. The graph $B'$ is $3$-edge-connected: the rail cycle crosses every cut at least twice, so a two-cut would bound a proper arc closed under the antipodal map, which is impossible.

There are three equiprobable cases, with further conditional randomness. In each of them a selection $N$ of edges plays the role of the matching. (It need not be a matching, since two edges at $x$ occur in case $(A)$.) All fair choices below are independent, and the spanning trees are chosen on the quotient by the pieces of the $2$-factor before the fair choices are made.
\begin{itemize}
\item[$(R)$] $N=\{e_1,\dots,e_{k-1}\}$, each with one uniformly random detour end, and $r$ is in the full state.
\item[$(A)$] $N=(A\setminus\{\varphi\})\cup\{xa_1,xb_{k-1}\}$. Here $xa_1$ detours at $a_1$ and $xb_{k-1}$ detours at $b_{k-1}$, and the other edges of $N$ are fair. There is no edge of $J^+$ at $x$. At $y$ the set $J^+$ contains $(y;r,ya_{k-1})$ and $(y;r,yb_1)$, so the state of $r$ is its block at $y$.
\item[$(A')$] The same with the roles of $x$ and $y$ exchanged: $N=(A'\setminus\{\psi\})\cup\{ya_{k-1},yb_1\}$, and the state of $r$ is its block at $x$.
\end{itemize}
At every vertex other than $x,y$ exactly one edge is in $N$, and $J^+$ is defined there as before. In case $(R)$ the edge $r$ detours at both ends. The root law is $\ZZ_{\clp}$.

\emph{Universality.} Every $e\ne r$ is in $N$ in exactly one case: the rungs in $(R)$; the rails of $A$ and the two edges at $x$ in $(A)$; the others in $(A')$. In this case its state is a block of $\clp(e)$. In the other two cases it has one edge of $J^+$ at each end. At an end in $\{x,y\}$ this edge leads to $r$. At every other end it is decided by the edge of $N$ there, independently for different edges of $N$. In case $(A)$ the edges of $N$ that are not fair cover, among the vertices other than $x,y$, only $a_1$ and $b_{k-1}$, which are not adjacent in $B$. An edge with an end in $\{x,y\}$ that is not in $N$ is, in case $(A)$, one of $ya_{k-1},yb_1$, and its other end is covered by a fair edge because $k-1\ge3$; in case $(R)$ all edges of $N$ are fair. So the argument of \cref{lem:trans} applies.

\emph{Connectivity on $V(H)-r$.} In case $(R)$ the set $J$ has two components, containing the rails through $a_1,\dots,a_{k-1}$ and those through $b_1,\dots,b_{k-1}$. They are joined by $k-1\ge3$ rungs, which gives two edge-disjoint spanning trees. In case $(A)$ the components of $J$ correspond to the cycles of $B'-A$; the one through $\psi$ only loses $r$. The edges of the quotient are those of $A$, and if $\varphi$ is in the tree we double $(x;xa_1,xb_{k-1})$. The uniform law on $\{e_1,\dots,e_{k-1}\}$, $A$, $A'$ is an Edmonds law on $B'$, so (C) and (NW) give two edge-disjoint spanning trees as in \cref{prop:lineT}. Case $(A')$ is symmetric. As always we use each of the two trees with probability $\frac12$.

\emph{Loads.} The edge $(x;xa_1,xb_{k-1})$ is never in $J^+$ and is doubled with probability at most $\frac16$, and similarly at $y$. At every other vertex exactly one edge is in $N$ in each case, and each of the three edges there is in $N$ with probability $\third$. So \cref{lem:lineloads}(a) applies, at $a_1$ with $h=xa_1$ and $y=0$, and similarly at $b_{k-1},a_{k-1},b_1$.
\end{proof}

This completes the proof of \cref{prop:caseII}, and with it the proof of \cref{thm:line}.

\section{Cayley graphs of abelian groups}\label{app:cayley}
This appendix proves \cref{thm:cayley}. We first define the coloring certificates that are also used for the census, and derive them from Hamilton decompositions. Then we construct decompositions by local switches and control the pairings that they induce at two vertices.

\subsection{Coloring certificates}
Let $H$ be a simple $4$-regular graph with root $r$. We color $E(H)$ with the colors $1,2,3,4$; color $4$ is called \emph{spare}.

\begin{definition}\label{def:cert}
Let $L\subseteq V(H)-r$, let $p_v$ be a pairing at $v$ for each $v\in L$, and let $q$ be $\TT_t$ or $\ZZ_p$ for a port $t$ or a pairing $p$ of the ports. A \emph{certificate} for $(H,r,q)$ with \emph{lifted set} $L$ and \emph{lifts} $p_v$ consists of a map $E(H)\to\{1,2,3,4\}$ and disjoint sets $D_{12},D_{13},D_{23}$ of spare edges not at $r$ such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item every vertex outside $L\cup\{r\}$ sees four different colors;
\item at every $v\in L$ each block of $p_v$ is monochromatic, and the two blocks have different colors, neither of them spare;
\item if $q=\TT_t$, then $r$ sees four different colors and $t$ is spare; if $q=\ZZ_p$, then (b) holds at $r$ with $p$ in place of $p_v$;
\item for each $ij\in\{12,13,23\}$, the edges of colors $i$ and $j$ not at $r$, together with $D_{ij}$, form a connected spanning graph on $V(H)-r$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:cert}
A certificate gives a node law with root law $q$ that is universal at every $v\notin L\cup\{r\}$ and has the law $\ZZ_{p_v}$ at every $v\in L$. It avoids every marking $\mu$ with $\mu(v)\ne p_v$ for all $v\in L$.
\end{lemma}
\begin{proof}
Choose $ij\in\{12,13,23\}$ uniformly, let $J\cup s$ be the set of edges of colors $i$ and $j$, and let $D=D_{ij}$. A vertex that sees four colors has degree $2$ in $J\cup s$, and its three states are the pairs of colors $12,13,23$. These are blocks of three different pairings, so the state is universal, and at the root it is $\TT_t$. A vertex colored along $p_v$ with the colors $k,l$ has the full state if $ij=kl$ and a block of $p_v$ in the other two cases, each block once. This is $\ZZ_{p_v}$. An edge of color $1$, $2$ or $3$ has load $\twothirds$. A spare edge lies in at most one of the sets $D_{ij}$, so its load is at most $\twothirds$. Condition (d) gives connectivity. Finally, universal laws avoid every pairing, and $\ZZ_{p_v}$ avoids the two pairings other than $p_v$.
\end{proof}

So a root law $q$ is available for \emph{every} marking once there is a certificate with $L=\emptyset$, or two certificates with the same $L=\{v_0\}$ and different lifts at $v_0$. The connectivity condition can often be checked for only two color pairs.

\begin{lemma}\label{lem:twostructures}
Let a coloring satisfy (a), (b) and (c). Suppose that the edges of colors $1,2$ not at $r$ form a connected spanning graph on $V(H)-r$, and that the same holds for colors $3,4$. Then there are $D_{12}=\emptyset$ and disjoint $D_{13},D_{23}$ that complete it to a certificate.
\end{lemma}
\begin{proof}
Let $F_c^{\circ}$ be the set of edges of color $c$ not at $r$, and let $N=F_4^{\circ}$. For $i=1,2$ and $S\subseteq N$ let $c_i(S)$ be the number of components of $(V(H)-r,F_i^{\circ}\cup F_3^{\circ}\cup S)$. Since $F_3^{\circ}\cup N$ is connected and spanning, $c_i(N)=1$. The minimal sets $D\subseteq N$ with $c_i(D)=1$ are the bases of a graphic matroid on $N$ in which $S$ has rank $c_i(\emptyset)-c_i(S)$. For $i=1,2$ let $r_i$ be the rank function of this matroid. By the matroid union theorem~\cite{EF}, the largest union of an independent set of the first and one of the second matroid has $\min_{S\subseteq N}(|N\setminus S|+r_1(S)+r_2(S))$ elements. So disjoint bases $D_{13},D_{23}$ exist if and only if this minimum is $r_1(N)+r_2(N)$, that is,
\[(c_1(S)-1)+(c_2(S)-1)\le|N\setminus S|\qquad\text{for all }S\subseteq N.\]
Let $m$ be the number of components of $(V(H)-r,F_3^{\circ}\cup S)$, and let $\rho_i$ be the rank of $F_i^{\circ}$ in the graph obtained by contracting them. Then $c_i(S)=m-\rho_i$, and $\rho_1+\rho_2\ge m-1$ because $F_1^{\circ}\cup F_2^{\circ}$ is connected and spanning. So the left side is at most $2m-2-(m-1)=m-1$. And $m-1\le|N\setminus S|$, because adding $N\setminus S$ to $F_3^{\circ}\cup S$ connects everything.
\end{proof}

\subsection{Hamilton decompositions}
Let $H$ be a simple $4$-regular graph on $n$ vertices whose edge set is the union of two Hamiltonian cycles $C,C'$. For a vertex $v$ let $k(v)$ be the pairing at $v$ whose blocks are the two $C$-edges and the two $C'$-edges.

\begin{proposition}\label{prop:hamdec}
Let $r$ be a root.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $n$ is even, every $\TT_t$ has a certificate with $L=\emptyset$.
\item If $n$ is odd, $\ZZ_{k(r)}$ has a certificate with $L=\emptyset$.
\item Let $n$ be odd, $t$ a port that lies in $C$, and $v_0\ne r$ a vertex such that $t$ is an even-numbered edge when $C$ is numbered $1,\dots,n$ starting from $v_0$. Then $\TT_t$ has a certificate with $L=\{v_0\}$ and lift $k(v_0)$.
\item Let $n$ be even and $v_0\neq r$ at odd distance from $r$ along $C$. Then $\ZZ_{k(r)}$ has a certificate with $L=\{v_0\}$ and lift $k(v_0)$.
\end{enumerate}
\end{proposition}
\begin{proof}
In all cases we color one cycle with $3,4$ and the other with $1,2$. Then the hypothesis of \cref{lem:twostructures} holds, because $C-r$ and $C'-r$ are Hamiltonian paths of $H-r$.

(a) Name the cycles so that $t\in C$, color $C$ alternately with $4,3$ such that $t$ gets $4$, and color $C'$ alternately with $1,2$.
(b) Starting from $r$, color $C$ with $3,4,3,\dots,3$ and $C'$ with $1,2,1,\dots,1$. Then $r$ is colored along $k(r)$ with the colors $3,1$, and every other vertex sees four colors.
(c) Do the same starting from $v_0$. The parity of the number of $t$ does not depend on the direction, as $i$ and $n+1-i$ have the same parity. So $t$ gets color $4$, and $t$ is not at $v_0$.
(d) Both arcs of $C$ between $r$ and $v_0$ are odd. Color each of them alternately, beginning and ending with $3$. Color the two arcs of $C'$ alternately, both beginning with $1$ at $r$; they have the same parity, so both edges of $C'$ at $v_0$ have the same color, $1$ or $2$.
\end{proof}

\begin{corollary}\label{cor:criterion}
All demands of property $\PP$ at the root $r$ can be met for every marking if one of the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $n$ is even, and for each of two pairings $p$ at $r$ there are a vertex $v_0\ne r$ and two Hamilton decompositions of $H$ with $k(r)=p$ and with different $k(v_0)$, such that in both of them $v_0$ is at odd distance from $r$ along one of the cycles.
\item $n$ is odd, there are two Hamilton decompositions with different $k(r)$, and for each port $t$ there are a vertex $v_0\ne r$ and two Hamilton decompositions with different $k(v_0)$, both as in \cref{prop:hamdec}(c).
\end{enumerate}
\end{corollary}
\begin{proof}
Every mark $\mu(v_0)$ differs from $k(v_0)$ for at least one of the two decompositions. So the four triangle laws and two thirds laws are available, and~\eqref{eq:six} applies.
\end{proof}
\subsection{Two inverse pairs of generators}
We begin with the atoms among the Cayley graphs.

\begin{lemma}\label{lem:cayatom}
A connected simple $4$-regular Cayley graph $H$ of a finite abelian group is an atom unless $H=K_4\bx K_2$.
\end{lemma}
\begin{proof}
Let $d(X)=|\delta(X)|$, which is always even, let $n=|V(H)|$, and let $S$ be the connection set. The translations act transitively on $V(H)$.

(i) \emph{$H$ is $4$-edge-connected.} Otherwise let $X$ be a smallest nonempty set with $d(X)=2$, so $|X|\le n/2$. If a translate $Y\ne X$ meets $X$, then $|X\cup Y|\le2|X|-1<n$, and $d(X\cap Y)+d(X\cup Y)\le4$ gives $d(X\cap Y)=2$ for a smaller set, a contradiction. So the translates of $X$ are equal or disjoint, $X$ is a coset of a subgroup, and it induces a $k$-regular graph with $|X|(4-k)=2$ and $k\le|X|-1$. This is impossible.

(ii) Let $X$ be a smallest set with $d(X)=4$ such that $X$ and its complement have at least two vertices; so $|X|\le n/2$. Suppose a translate $Y\neq X$ meets $X$. Then $d(X\cap Y)=d(X\cup Y)=4$ by submodularity and (i), and the minimality of $X$ gives $|X\cap Y|=1$. Also $d(X\setminus Y)+d(Y\setminus X)\le8$, so $d(X\setminus Y)=4$ and $|X\setminus Y|=1$. Hence $|X|=2$ and $d(X)\ge6$, a contradiction. So $X$ is a coset of a subgroup $K$ and induces a $k$-regular graph with $|K|(4-k)=4$ and $2\le |K|$, $k\le|K|-1$. The only solution is $|K|=4$, $k=3$. Thus $K\setminus\{0\}\subset S$, and the fourth element of $S$ is its own inverse. So the group has order $8$ and $H=K_4\bx K_2$.
\end{proof}

\paragraph{Set-up.} Let the connection set be $\{\pm a,\pm b\}$ with $a,b$ of order at least $3$ and $a\neq\pm b$, and let $A=\langle a,b\rangle$. Put $m=\mathrm{ord}(a)$ and $s=[A:\langle a\rangle]$, so that $sb=ca$ for some $c$ modulo $m$ and $n=ms$. Then $s'=[A:\langle b\rangle]=\gcd(m,c)$, where $\gcd(m,0)=m$. Exchanging $a$ and $b$ exchanges $s$ and $s'$, so we assume $s\ge s'$. Write the vertices as $(i,j)=ib+ja$ with $0\le i<s$ and $j$ modulo $m$. We call $i$ the \emph{column} and $j$ the \emph{row}. \emph{Band} $i$ consists of the $b$-edges from column $i$ to column $i+1$; band $s-1$ joins $(s-1,j)$ to $(0,j+c)$. The $b$-cycles meet each column in the residue classes of rows modulo $s'$.

Start with the $2$-factors $F$ of all $a$-edges and $F'$ of all $b$-edges. The \emph{switch} $E_{i,j}$ in band $i$ concerns the $4$-cycle $x,x+a,x+a+b,x+b$ with $x=(i,j)$: its two $a$-edges move from $F$ to $F'$ and its two $b$-edges from $F'$ to $F$. When the band is clear, in particular in a word whose $i$-th letter belongs to band $i$, we write $E_j$ for $E_{i,j}$. We use two facts.
\begin{itemize}
\item[(SW)] Exchange two opposite edges of a $4$-cycle that lie in a $2$-factor for the other two. If they are on different cycles, these merge, and the merged cycle runs along the two old cycles in opposite senses, relative to the parallel directions of the $4$-cycle. If they are on one cycle and are traversed in parallel directions, it stays one cycle; if in opposite directions, it splits.
\item[(TL)] If three consecutive bands have the switches $E_j,E_{j'},E_j$ with $j'=j\pm1$, then $F'$ joins the rows entering and leaving these bands exactly as a single switch $E_j$ does, and all vertices in between are covered.
\end{itemize}
For (TL) with $j'=j+1$, follow the strand that enters in row $j+2$. It goes to row $j+2$ of the second column, by the $a$-edge of the second switch to row $j+1$, by the $a$-edge of the first switch to row $j$, along the $b$-edge in row $j$ to the third column, by the $a$-edge of the third switch to row $j+1$, by the other $a$-edge of the second switch to row $j+2$, and leaves in row $j+2$. Rows $j$ and $j+1$ are joined to each other on both outer sides, and other rows are not touched. The case $j'=j-1$ is the mirror image.

\begin{proposition}\label{prop:switches}
The following switches turn $F,F'$ into a Hamilton decomposition. They are given as words, where the $i$-th letter, counted from $0$, is the switch in band $i$. Consecutive letters differ by $\pm1$ modulo $m$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $s=s'=1$: no switch, or one switch at any translate of the $4$-cycle $0,a,a+b,b$.
\item $s\ge2$, and not ($s$ odd and $s'$ even): one switch in each of the bands $0,\dots,s-2$ and none in band $s-1$, namely
 \begin{itemize}
 \item if $s\equiv s'\pmod2$ and $s'\ge2$: $E_0E_1\cdots E_{s'-2}$, then $(s-s')/2$ times the pair $E_{s'-3}E_{s'-2}$ (the pair $E_1E_0$ if $s'=2$);
 \item if $s$ is odd and $s'=1$: $(s-1)/2$ times the pair $E_0E_e$, where $u=c^{-1}$ modulo $m$ with $0<u<m$, and $e=1$ if $2u<m$, $e=-1$ if $2u>m$;
 \item if $s$ is even and $s'$ is odd: $E_0E_1\cdots E_{s'-1}$, then $(s-1-s')/2$ times the pair $E_{s'-2}E_{s'-1}$.
 \end{itemize}
\item $s$ odd and $s'$ even: one switch in each band $0,\dots,s-1$, namely $E_0\cdots E_{s'-2}$, then $(s-s'+1)/2$ pairs as in the first item of (2).
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Both $F$ and $F'$ are Hamiltonian cycles, and every $4$-cycle $x,x+a,x+a+b,x+b$ is traversed in parallel by both. Use (SW). (Other $4$-cycles need not alternate between $F$ and $F'$ and are not used.)

\emph{$F$ in case (2).} The switch in band $i$ uses the $a$-edges in row $j_i$ of columns $i$ and $i+1$. Since $j_{i-1}\ne j_i$, all these edges are available. Each switch merges column $i+1$ into the cycle through columns $0,\dots,i$, so $F$ becomes a Hamiltonian cycle, and by (SW) it runs through column $i$ in direction $(-1)^i$.

\emph{$F$ in case (3).} Here $s>s'$. After the bands $0,\dots,s-2$, columns $s-1$ and $0$ are traversed in the same direction, because $s-1$ is even. The last switch uses row $j_{s-1}=s'-2\neq j_{s-2}$ of column $s-1$ and row $s'-2+c$ of column $0$. This row is not $j_0=0$: as $s'$ divides $c$ and $m$, $s'-2+c\equiv0\pmod m$ would give $s'\mid2$, so $s'=2$, $c\equiv0$ and $m=\gcd(m,c)=2$, but $m\ge3$. By (SW) $F$ stays one cycle.

\emph{$F'$.} By (TL) a last triple $E_jE_{j\pm1}E_j$ of a word can be replaced by $E_j$ and two unswitched bands with the same outer identification, without changing how $F'$ joins things up. Repeat this until no such last triple remains. If $s'\ge2$, this removes all the pairs at the end of the word. At first $F'$ consists of $s'$ cycles $B_0,\dots,B_{s'-1}$, where $B_i$ contains the rows congruent to $i$ modulo $s'$. For the word $E_0\cdots E_{s'-2}$, the switch $E_i$ joins $B_{i+1}$ to the cycle formed by $B_0,\dots,B_i$, and $F'$ becomes one cycle that runs through $B_i$ in the sense $(-1)^i$. For $s$ even and $s'$ odd, the further letter $E_{s'-1}$, in a band that contains no other switch, involves rows $s'-1$ and $s'$, which are in $B_{s'-1}$ and $B_0$. Both have the same sense since $s'-1$ is even, so $F'$ stays one cycle. For $s'=1$ and $s$ even the reduced word is just $E_0$, a parallel switch on the single $b$-cycle, and $F'$ stays one cycle. Finally let $s\geq 3$ be odd and $s'=1$. Then the two switches $E_0E_e$ remain, and $F'$ starts as one $b$-cycle. It meets column $0$ in the rows $0,c,2c,\dots$, so row $j$ has position $ju$ modulo $m$. The switch $E_0$ in band $0$ uses rows $0$ and $1$ of this cycle in parallel, so $F'$ stays one cycle, and in the bands after band $0$ the strands of rows with positions $0,\dots,u-1$ are now reversed relative to the others. If $2u<m$, rows $1$ and $2$ have positions $u$ and $2u$ and both are not reversed, so $E_1$ keeps one cycle. If $2u>m$, row $-1$ has position $m-u<u$ and row $0$ has position $0$; both are reversed, so $E_{-1}$ keeps one cycle. ($2u\neq m$ since $\gcd(u,m)=1$ and $m\ge3$.)
\end{proof}

\paragraph{Pairings.} Regard pairings as partitions of the connection set; translations preserve them. Let
\[\mathrm S=\pr{a,-a}{b,-b},\qquad \mathrm C^+=\pr{a,b}{-a,-b},\qquad \mathrm C^-=\pr{a,-b}{-a,b}.\]
For a decomposition $\mathcal D$ from \cref{prop:switches} let $\mathcal D(v)$ be the pairing $k(v)$. It is $\mathrm S$ at every unswitched vertex, that is, at every vertex that is not a corner of a switched $4$-cycle. A corner of exactly one switched $4$-cycle $x,x+a,x+a+b,x+b$ has pairing $\mathrm C^-$ if it is $x$ or $x+a+b$, and $\mathrm C^+$ if it is $x+a$ or $x+b$. If two switched $4$-cycles share a corner, in bands to the left and to the right of a column, then both $a$-edges and both $b$-edges at that vertex have been exchanged, and its pairing is $\mathrm S$. So in a column with two switches in rows that differ by $1$, exactly two vertices are not of type $\mathrm S$.

\paragraph{Translation principle.} If $\mathcal D(y)=p$, then the translate of $\mathcal D$ that moves $y$ to $r$ has $k(r)=p$, and at $r+u$ it has the pairing $\mathcal D(y+u)$. So \cref{cor:criterion} can be checked by finding two vertices $y_1,y_2$ and one displacement $u\ne0$, with different pairings at $y_1+u$ and $y_2+u$. For even order we use the two root pairings $\mathrm C^+,\mathrm C^-$.

\begin{lemma}\label{lem:ceven}
If $n$ is even, the criterion of \cref{cor:criterion}(a) holds with $v_0=r+a$ and $p\in\{\mathrm C^+,\mathrm C^-\}$.
\end{lemma}
\begin{proof}
The vertex $r+a$ is adjacent to $r$, so its distance along one of the cycles is $1$. For each of the two pairings $p$ we need two vertices $y$ with $\mathcal D(y)=p$ and different $\mathcal D(y+a)$.

\emph{Case (2) of \cref{prop:switches}.} Column $0$ has only the switch $E_0$, on its right. So $(0,0)$ is $\mathrm C^-$, $(0,1)$ is $\mathrm C^+$, and the rest of the column is $\mathrm S$. Column $s-1$ has only the switch on its left, in some row $j$. So $(s-1,j)$ is $\mathrm C^+$, $(s-1,j+1)$ is $\mathrm C^-$, and the rest is $\mathrm S$. As $m\ge3$, for $\mathrm C^-$ take $y=(0,0)$ and $y=(s-1,j+1)$, where $y+a$ is $\mathrm C^+$ and $\mathrm S$. For $\mathrm C^+$ take $y=(0,1)$ and $y=(s-1,j)$, where $y+a$ is $\mathrm S$ and $\mathrm C^-$.

\emph{Case (3).} Column $0$ has $E_0$ on its right, and on its left the wrap switch in row $\ell=s'-2+c$, where $\ell\equiv-2$ modulo $s'$. The rows $0,1,\ell,\ell+1$ are distinct: this is clear if $s'\ge4$; if $s'=2$, then $m$ and $\ell=c$ are even and $c\not\equiv0$ modulo $m$, as before. Their pairings are $\mathrm C^-,\mathrm C^+,\mathrm C^+,\mathrm C^-$. For $\mathrm C^-$ take rows $0$ and $\ell+1$: the next rows are $\mathrm C^+$, and $\mathrm S$ or (if $\ell+2\equiv0$) $\mathrm C^-$. For $\mathrm C^+$ take rows $\ell$ and $1$: the next rows are $\mathrm C^-$, and $\mathrm S$ or (if $\ell=2$) $\mathrm C^+$.

\emph{Case (1).} Use one switch, at $x$. Then $x,x+a+b$ are $\mathrm C^-$ and $x+a,x+b$ are $\mathrm C^+$. For $\mathrm C^-$, $x+a$ is $\mathrm C^+$, and $x+2a+b$ is $\mathrm S$, or it equals $x$ and is $\mathrm C^-$; it is neither $x+a$ nor $x+b$, because $a\ne-b$ and $2a\ne0$. For $\mathrm C^+$, $x+b+a$ is $\mathrm C^-$, and $x+2a$ is $\mathrm S$, or it equals $x+b$ and is $\mathrm C^+$.
\end{proof}

\begin{lemma}\label{lem:codd}
If $n$ is odd and $(m,s)\neq(3,3)$, the criterion of \cref{cor:criterion}(b) holds.
\end{lemma}
\begin{proof}
Now $m,s,s'$ are odd, so we are in case (1) or (2). Some vertices have pairing $\mathrm C^+$ and some $\mathrm C^-$, which gives two decompositions with different $k(r)$.

Consider a port, moved by translation to an edge $t=yq$ with $q=y+l$, $l\in\{\pm a,\pm b\}$. If $v_0$ is the vertex after $q$, or the vertex before $y$, on the cycle that contains $t$, then $t$ is the second edge from $v_0$. If $\mathcal D(q)=\mathrm S$, the cycle goes straight on and $v_0=y+2l$; if $\mathcal D(y)=\mathrm S$, we may take $v_0=y-l$. We need, for each $l$, two choices with the same displacement $u=v_0-y$ and different $\mathcal D(v_0)$. Note $2l\ne0$.

\emph{$s=s'=1$.} Without a switch, $\mathcal D(y+2l)=\mathrm S$ for all $y$. With one switch, only four of the $n\ge5$ vertices are not of type $\mathrm S$, and $l$ generates $A$. So there is $q$ of type $\mathrm S$ with $q+l$ not of type $\mathrm S$, and $u=2l$ works.

\emph{$s\ge3$, $l=\pm a$, $m\ge5$.} In column $0$ exactly the rows $0,1$ are not of type $\mathrm S$. For $l=a$ take $q$ in row $2$, with $v_0$ in row $3$ of type $\mathrm S$, and $q$ in row $m-1$, with $v_0$ in row $0$ of type $\mathrm C^-$. For $l=-a$ take $q$ in row $3$, $v_0$ in row $2$, and $q$ in row $2$, $v_0$ in row $1$. Again $u=2l$.

\emph{$s\ge3$, $l=\pm a$, $m=3$.} Rows $0,1,2$ of column $0$ have types $\mathrm C^-,\mathrm C^+,\mathrm S$. For $l=a$ take $y=(0,1)$, where $q=(0,2)$ is $\mathrm S$ and $v_0=y+2a=(0,0)$ is $\mathrm C^-$, and $y=(0,2)$, which is $\mathrm S$ and has $v_0=y-a=(0,1)$ of type $\mathrm C^+$. Both displacements are $2a=-a$. The case $l=-a$ is the same with $y=(0,0)$, $v_0=(0,1)$ and $y=(0,2)$, $v_0=(0,0)$, both with displacement $a$.

\emph{$s\ge3$, $l=\pm b$.} It suffices to find two vertices of type $\mathrm S$ that are consecutive on a $b$-cycle, and a $b$-cycle that contains a vertex of type $\mathrm S$ and one of another type: then in each direction some vertex $q$ of type $\mathrm S$ is followed by one of type $\mathrm S$ and some by one of another type, and $u=2l$ works. Column $1$ has left letter $0$ and right letter $1$ or $-1$. If the right letter is $1$, then $(1,1)$ is $\mathrm S$ and $(0,1)$ is $\mathrm C^+$; if it is $-1$, then $(1,0)$ is $\mathrm S$ and $(0,0)$ is $\mathrm C^-$. This is a mixed $b$-cycle. For two consecutive vertices of type $\mathrm S$ and $m\ge5$ take columns $0,1$ in row $3$ if the right letter is $1$ (then rows $0,2$ of column $1$ are not $\mathrm S$) and in row $2$ if it is $-1$ (then these are rows $-1,1$). If $m=3$, then $s'\in\{1,3\}$ and $s\ge5$, and the word alternates between two letters $0$ and $e=\pm1$. In the columns $1,\dots,s-2$ the only vertex of type $\mathrm S$ is the common row of the two switches, which is row $1$ for $e=1$ and row $0$ for $e=-1$. It is the same row in all these columns, and there are at least three of them.
\end{proof}

\begin{lemma}\label{lem:nine}
The graphs $C_9(1,3)$ and $C_3\bx C_3$ satisfy the criterion of \cref{cor:criterion}(b). These are the graphs with $(m,s)=(3,3)$.
\end{lemma}
\begin{proof}
If $(m,s)=(3,3)$, the group has order $9$ and $3b=ca$. If $c=0$, then $H=C_3\bx C_3$. Otherwise $b$ generates the group, $a=\pm3b$ and $H=C_9(1,3)$. Label the vertices of $C_9(1,3)$ modulo $9$ and those of $C_3\bx C_3$ by $3i+j$ for $(i,j)\in\{0,1,2\}^2$. By vertex-transitivity we may take $r=0$. Each row of the following table gives two complementary Hamiltonian cycles, written in cyclic order, and their pairing at $0$. We denote an edge at a vertex by its other end.
\[
\begin{array}{@{}c|cc|c@{}}
 & C & C' & k(0)\\ \hline
 C_9(1,3)&0\,1\,2\,3\,4\,7\,8\,5\,6&0\,3\,6\,7\,1\,4\,5\,2\,8&\pr{1,6}{3,8}\\
          &0\,1\,2\,5\,6\,3\,4\,7\,8&0\,3\,2\,8\,5\,4\,1\,7\,6&\pr{1,8}{3,6}\\ \hline
 C_3\bx C_3&0\,1\,2\,5\,3\,4\,7\,8\,6&0\,2\,8\,5\,4\,1\,7\,6\,3&\pr{1,6}{2,3}\\
            &0\,1\,2\,5\,8\,6\,7\,4\,3&0\,2\,8\,7\,1\,4\,5\,3\,6&\pr{1,3}{2,6}
\end{array}
\]
In both graphs the two pairings $k(0)$ are different. For the ports of $C_9(1,3)$ take $v_0=2$ for the port $01$ and $v_0=5$ for the port $03$. Starting at $v_0$ in the written direction, the port $01$ is the edge number $8$ in both cycles $C$, and the pairings at $2$ are $\pr{1,3}{5,8}$ and $\pr{1,5}{3,8}$. The port $03$ has the numbers $4$ and $6$ in the two cycles $C'$, and the pairings at $5$ are $\pr{2,4}{6,8}$ and $\pr{2,6}{4,8}$. The automorphism $v\mapsto-v$ gives the other two ports. For $C_3\bx C_3$ take $v_0=3$ for the port $01$. It has the numbers $6$ and $2$ in the two cycles $C$, and the pairings at $3$ are $\pr{0,6}{4,5}$ and $\pr{0,4}{5,6}$. The stabilizer of $0$ is transitive on its four neighbors, by exchanging the coordinates and changing their signs. All the numbers are even, so the conditions of \cref{prop:hamdec}(c) hold.
\end{proof}

\paragraph{Connection sets with involutions.} It remains to treat connection sets that contain an involution. In this paragraph all groups are abelian, and $A$ denotes the group generated by the connection set displayed next, not the one of the set-up. Such a set has the form $\{\pm a,b,b'\}$ with $m=\mathrm{ord}(a)\ge3$ and involutions $b,b'$, or it consists of four involutions.
\begin{itemize}
\item If $[A:\langle a\rangle]=4$, then $H=C_m\bx C_4$ is also the Cayley graph of $\mathbb Z_m\times\mathbb Z_4$ with connection set $\{\pm(1,0),\pm(0,1)\}$, which is covered above.
\item If $[A:\langle a\rangle]=2$ and neither $b$ nor $b'$ lies in $\langle a\rangle$, then $b+b'$ is an involution in $\langle a\rangle$, so $m=2h$ and $b'=b+ha$. Let $A^*$ be the abelian group $\mathbb Z^2/\langle(m,0),(-h,2)\rangle$, and let $a,\beta$ be the images of $(1,0)$ and $(0,1)$, so that $ma=0$ and $2\beta=ha$. The map $ib+ja\mapsto i\beta+ja$, $i\in\{0,1\}$, identifies $H$ with the Cayley graph of $A^*$ with connection set $\{\pm a,\pm\beta\}$, where $-\beta=\beta+ha$. As $\beta$ has order $4$, this is covered above.
\item If $[A:\langle a\rangle]=2$ and $b\in\langle a\rangle$, say, then $m=2h$, $b=ha$, and $H=M_m\bx K_2$, where $M_m$ is the Möbius ladder on $m$ vertices, that is, the cycle $C_m$ with its $m/2$ long diagonals. This is treated below; for $m=4$ it is $K_4\bx K_2$.
\item If $[A:\langle a\rangle]=1$, then $A$ is cyclic and has only one involution, a contradiction.
\item If all four elements are involutions, then $A=\mathbb Z_2^d$ with $d\in\{3,4\}$. For $d=4$, $H=C_4\bx C_4$. For $d=3$ choose three independent elements of the set first. The fourth one is the sum of these three, and $H=K_{4,4}=C_8(1,3)$, or it is the sum of two of them, and $H=K_4\bx K_2$.
\end{itemize}

\begin{lemma}\label{lem:mobk2}
For $h\ge3$ the graph $M_{2h}\bx K_2$ satisfies the criterion of \cref{cor:criterion}(a).
\end{lemma}
\begin{proof}
For $0\le j<h$ let \emph{layer} $j$ be the $4$-cycle $(0,j),(0,j+h),(1,j+h),(1,j)$ of $b$- and $b'$-edges, where the first coordinate is the $K_2$-coordinate, and number its sides $0,1,2,3$ in this order; side indices are taken modulo $4$. Four $a$-edges join layer $j$ to layer $j+1$, and layer $h-1$ to layer $0$ with a twist. Let $F$ start as the set of all $a$-edges and $F'$ as the union of all layers. The switch of side $i$ in band $j$, $0\le j\le h-2$, uses side $i$ of the layers $j$ and $j+1$ and the two $a$-edges between them. A word $w_0\cdots w_{h-2}$ with different consecutive letters merges the $h$ layers along a path, so $F'$ becomes a Hamiltonian cycle. For $F$, the argument for (TL) applies with four strands in cyclic order. So if a word with last letter $i$ gives a Hamilton decomposition for $h$, then the word with $E_{i+1}E_i$ appended gives one for $h+2$.

For $h=3$ the word $01$ and for $h=4$ the word $012$ give Hamilton decompositions. Writing $j$ for $(0,j)$ and $\bar\jmath$ for $(1,j)$, the cycles $F$ and $F'$ are
\begin{align*}
h=3:\quad&0\,5\,\bar5\,\bar0\,\bar1\,\bar2\,\bar3\,\bar4\,4\,1\,2\,3 &&\text{and}&&0\,1\,\bar1\,\bar4\,\bar5\,\bar2\,2\,5\,4\,3\,\bar3\,\bar0,\\
h=4:\quad&0\,4\,3\,2\,1\,5\,\bar5\,\bar4\,\bar3\,\bar7\,\bar0\,\bar1\,\bar2\,\bar6\,6\,7 &&\text{and}&&0\,1\,\bar1\,\bar5\,\bar6\,\bar7\,7\,3\,\bar3\,\bar2\,2\,6\,5\,4\,\bar4\,\bar0.
\end{align*}
Let $\mathrm S=\pr{a,-a}{b,b'}$ and $\mathrm C=\pr{a,b'}{-a,b}$. For $h=3$ the vertices $2$ and $\bar0$ have pairing $\mathrm S$, and adding $b$ leads to $5$ and $\bar3$ with pairings $\mathrm C$ and $\mathrm S$; the vertices $0$ and $5$ have pairing $\mathrm C$, and adding $b$ leads to $3$ and $2$ with pairings $\mathrm C$ and $\mathrm S$. For $h=4$ the same holds for $2,3$ of pairing $\mathrm S$, which lead to $6,7$ with pairings $\mathrm C,\mathrm S$, and for $0,6$ of pairing $\mathrm C$, which lead to $4,2$ with pairings $\mathrm C,\mathrm S$. So for each $p\in\{\mathrm S,\mathrm C\}$ there are two vertices $y$ of pairing $p$ with different pairings at $y+b$. Adding $E_{i+1}E_i$ does not change the switched sides at the layers $0,\dots,h-2$, and the old last layer, with side $i$ switched on its left only, becomes the last layer of the longer graph. So all pairings that occur in the short graph at $y$ and $y+b$ occur in the long one. Since $y+b$ is adjacent to $y$, \cref{cor:criterion}(a) applies for all $h\geq 3$.
\end{proof}

\begin{proof}[Proof of \cref{thm:cayley}]
Combine \cref{lem:cayatom,lem:ceven,lem:codd,lem:nine,lem:mobk2} with \cref{cor:criterion}, using that $H$ is vertex-transitive.
\end{proof}

\section{Chains of six-sums}\label{app:chains}
This appendix proves \cref{thm:chains}, using the matching laws of \cref{sec:layer1}.

A \emph{quasi-atom} is a loopless multigraph $Q$ with \emph{plain} vertices of degree $4$ and \emph{blobs} of degree $6$, in which every cut has at least four edges, and at least six unless one side is a single plain vertex. Contracting disjoint triangles of an atom gives a quasi-atom. A \emph{$6$-sum} deletes a blob from each of two quasi-atoms and joins the six loose ends in pairs by a bijection.

\paragraph{Laws with a fixed configuration.} The rate matching laws of \cref{sec:layer1} have a random matching $N$. Here $N$ is fixed, and only $M$ and the connectors are random. On a quasi-atom $Q$ with a marking of its plain vertices, a \emph{configuration} consists of a set $N\subseteq E(Q)$, called the \emph{incidence set}, with zero or one edge at each plain vertex, and a split of every uncovered plain vertex, that is, every plain vertex without an edge of $N$. Such a vertex is split along its mark into two copies joined by a spoke, or, if it is the root, along the demanded pairing. At a blob $N$ is not a matching in general; it may have three edges there or one. Given the configuration, $M$ is a random set of edges and spokes with $M\cap N=\emptyset$. In each outcome $M$ covers each split copy exactly once, where the spoke is allowed, and it contains exactly one of the three remaining edges at each covered plain vertex. Every original edge outside $N$ and every spoke belongs to $M$ with probability exactly $\frac13$. On original edges put $X=E(Q)\setminus(N\cup M)$.

A blob is an unresolved boundary, at which $M$ follows a code. A \emph{code} at $b$ is one of $80$ objects: a triple of $N$-edges, with the other three edges as three classes of size $1$ ($20$ codes); or a single $N$-edge, with the other five edges partitioned into classes of sizes $3,1,1$ ($60$ codes). A law \emph{has code $k$} at $b$ if $N$ meets $\delta(b)$ in the $N$-part of $k$ and $M\cap\delta(b)$ is always exactly one class of $k$, each with probability $\frac13$.

There are two kinds of laws, according to the vertex that is distinguished.
\begin{itemize}
\item A \emph{rooted law} distinguishes a plain vertex $r$, with one of the seven demands. For demand $\TT_t$ the incidence set $N$ contains precisely the edge $t$ at $r$. For a demand $\side(\alpha)$ it contains no edge at $r$, and $r$ is split along $\alpha$. The law has a code at every blob.
\item A \emph{pole law} distinguishes a blob $b$, which is left unfilled. The law has a code at every blob, also~at~$b$.
\end{itemize}
In both cases let $J$ be $X$ without the edges at the distinguished vertex. We require a random set $D\subseteq N$ of connectors that contains no edge at the distinguished vertex, with $\Pr[e\in D]\le\frac13$ for every $e$, such that $J\cup D$ is always connected and spanning on the other vertices.

\begin{lemma}\label{lem:sixsum}
Let $Q$ be the $6$-sum of $Q_1,Q_2$ at $b_1,b_2$ with bijection $\beta$. Suppose that $Q_1$ has a rooted law, or a pole law distinguished at a blob other than $b_1$, with code $k$ at $b_1$, and that $Q_2$ has a pole law distinguished at $b_2$ with code $\beta(k)$. Then $Q$ has a law of the same kind and with the same distinguished vertex as the one on $Q_1$. It has the same law of states, or the same code, at that vertex and the codes of the two parts at all remaining blobs.
\end{lemma}
\begin{proof}
Sample the outcome on $Q_1$, and then the outcome on $Q_2$ given that $M$ uses the same class of the cut. Each class has probability $\frac13$ on both sides, so both marginal laws are preserved. The two sets $N$ agree on the cut because the codes do, and the two sets $M$ agree on it by the coupling. The connectors on $Q_2$ avoid the cut, and those on $Q_1$ use each of its edges with probability at most $\frac13$. In every outcome $J\cup D$ is connected on $V(Q_2)\setminus b_2$. Contracting this set gives the connected graph $J_1\cup D_1$ on $Q_1$ minus the distinguished vertex, with the set in the role of $b_1$. Every plain vertex has all its edges in one part, so its configuration and its state law are unchanged.
\end{proof}

A \emph{pole} is $X=Q-b$ for a blob $b$, with its six labeled loose edges. A \emph{type} is a pair $(\mathcal C,\mathcal S)$ of a set of codes and a set of pairs of loose edges. The pole \emph{dominates} the type if, after one relabeling of the loose edges that does not depend on the marking, it has a pole law with code $k$ for every $k\in\mathcal C$ and every marking, and the two edges of each pair in $\mathcal S$ have a common \emph{plain} end in $X$. A filling by poles dominating given types can \emph{answer} a code if the code lies in the corresponding relabeled set $\mathcal C$. The pairs in $\mathcal S$ record which gluings would create parallel edges between plain vertices. An edge between two plain vertices survives every later sum, so such a gluing can never lead to a simple graph. Parallel edges at a blob are allowed.

\begin{finitelemma}\label{fl:chains}
There is an explicit list of $1{,}670$ quasi-atoms arising from atoms on at most $12$ vertices, $1{,}383$ with one blob and $287$ with two, each with at least four plain vertices, and a list $\mathcal T$ of $13$ types of $6$-poles, with the following two properties. Fillings are by arbitrary poles that dominate types in $\mathcal T$, such that no parallel edges between plain vertices arise.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let all blobs be filled. Then every plain root has, for all seven demands and every marking, a rooted law whose codes the fillings can answer.
\item Let $b$ be a blob, and let only the other blobs be filled. Then the pole obtained from $Q-b$ again dominates a type in $\mathcal T$. This type and its labeling may depend on the types and labelings of the fillings, but not on the marking.
\end{enumerate}
\end{finitelemma}
\begin{proof}[How the finite check proves this]
The verifier expands every law and tests the definitions above in integer arithmetic: the incidence set, the codes, the coverage of split and of covered vertices, all marginals $\frac13$, the bounds on the connectors, and connectivity off the distinguished vertex. A covered plain vertex has the same state law for every mark, so a law serves all marks there. At the uncovered vertices a law is checked for the pairings it names, and a demand counts as met only if the list contains laws for all $3^m$ assignments of marks to its $m$ uncovered vertices other than the root. The conditions (a) and (b) are then tested for every tuple of relabeled types that does not force parallel edges between plain vertices.
\end{proof}

\begin{proof}[Proof of \cref{thm:chains}]
\emph{$H$ is an atom.} We show that a $6$-sum of two quasi-atoms with at least four plain vertices each is a quasi-atom, provided that no parallel edges between plain vertices arise. The number of plain vertices grows, so this applies repeatedly along the chain. In such a quasi-atom a plain vertex $v$ has at most two edges to a blob $b$, because the cut around $\{v,b\}$ has at least six edges.

A cut that does not divide both parts is a cut of one of them. Suppose that it divides both. Let $c_i$ be the number of the six new edges that end in the chosen side of part $i$, and $d_i$ the number of crossing edges inside part $i$. If neither side of part $i$ is a single plain vertex, the cut condition in $Q_i$, applied with the blob on either side, gives $d_i\ge\max(c_i,6-c_i)\ge3$. If one side is a single plain vertex, it has at most two edges to the blob and $d_i\ge2$. All cuts are even, so a cut with fewer than six edges has $d_1=d_2=2$ and no crossing new edge. Then in each part one side is a single plain vertex with exactly two edges to the blob, so $c_i\in\{2,4\}$. Since no new edge crosses, $c_1=c_2$. So the two single vertices lie on the same side of the cut, and their two new edges join them to each other. These are parallel edges between plain vertices, which are excluded. When all blobs have been filled, the quasi-atom $H$ is simple and has only plain vertices, so it is an atom.

\emph{$H$ has property $\PP$.} Given a root, a marking and a demand, regard the chain as rooted at the node containing the root. By (b) and induction from the two ends, the rest of the chain at each blob of the root node dominates a type in $\mathcal T$; here \cref{lem:sixsum} is used for pole laws. By (a) the root node has a rooted law whose codes can be answered, and \cref{lem:sixsum} glues outward from the root. The resulting law has a single configuration, in which $N$ is a matching of $H$. The calculation for covered and uncovered vertices in the proof of \cref{lem:states} uses only the conditional marginals $\frac13$ of $M$. It shows that the state at every $v\ne r$ avoids $\mu(v)$ and that the root law is $\TT_t$, respectively a law in $\side(\alpha)$. The loads are as required: for an inner edge $e$ not in $N$ the load is $\frac23$, and for $e\in N$ it is $2\Pr[e\in D]\le\frac23$.
\end{proof}

\section{The induction for pentagons}\label{app:pent}
\begin{proof}[Proof of \cref{lem:pentlaw}]
If there is no pentagon and at most one mark, take \cref{lem:trilaw} with an independent bit. Otherwise we induct on the size of $J$.

\emph{Two-corner cuts.} Close both shores by virtual corners. A cut of a child lifts to a cut of $K$ of the same value, so the children satisfy the subtour inequalities. In particular no corner of a child joins two adjacent vertices of a polygon, since such a pair would have boundary $1$. Couple the two child laws on the bit \emph{and} the virtual multiplicity; for each value of the bit the joint probabilities are $\frac13$ and $\frac16$ for multiplicity $1$ and $2$ in both children. Call pentagons and internal marks \emph{obligations}.

If one shore has no obligation, give it the law of \cref{lem:trilaw} marked at its virtual corner, with an independent bit. The other shore keeps its internal marks; if one of the two cut corners is marked, the virtual corner of that other shore receives its label. If both cut corners are marked, neither shore has an obligation, and both get the strong law. The replacement argument of \cref{lem:trilaw} applies: a shore with the strong law stays connected when its doubled virtual corner is deleted, so it supplies the missing connection. For a doubled marked cut corner whose label equals $B$ the other cut corner joins the two remainders.

Otherwise each shore has exactly one obligation and no cut corner is marked. Give the two virtual corners opposite labels, each different from the label of an internal mark on its shore; this is possible since two internal marks have different labels. If the virtual corners are doubled, exactly one of them has label $B$, and its shore stays connected after deletion. If an internal doubled mark with label $B$ is to be deleted, the virtual corner of the \emph{other} shore has label $B$, so the other shore supplies the connection. If the virtual corners are single, parity gives connectivity on both sides. After removing a doubled internal mark whose label equals $B$, the connected remainder is still even, so a single virtual edge is still deletable.

\emph{No two-corner cut.} If $J$ is a single band with both corners marked, the general construction below applies; the band is active or neutral, $W$ is a single node, and a missed vertex is repaired by the label rule. In general choose $P$, the forest $\Phi$, now of neutral bands \emph{and} chosen arms, and $W$ as in Step 3 of \cref{lem:trilaw}. Again all nontrivial cuts of $W$ consist of at least four D corners, so \emph{any} two D corners can be forbidden and two edge-disjoint spanning trees of $W$ remain.

\emph{Which corners to forbid.} Call a D corner at an active end of a pentagon a \emph{risk}; there are at most two per pentagon. A \emph{collision} is a D corner that is missed at both ends. Active bands and D corners form cycles and paths, whose ends lie at triangles and pentagons. We use two orientations of these cycles and paths, reversed to each other, each with probability $\frac12$. Without further intervention a band head can collide only with a risk. A path with two risks at its ends has at most one possible collision, and a path with one risk and at least one band can collide in at most one of its two directions; we balance these paths between the two orientations. So with $a$ risks each orientation has at most $\lceil a/2\rceil$ collisions.
\begin{itemize}
\item \emph{Two pentagons, no marks:} at most two collisions; forbid them.
\item \emph{No pentagon, two marks:} no collisions; forbid the marks that are D.
\item \emph{One pentagon, at most one mark, the mark not joining a pentagon end to a square:} at most one collision, and possibly the mark. The mark itself cannot collide: both its ends would be missed only if it joined ports $2$ and $3$ of the same pentagon, which are adjacent vertices.
\item \emph{One pentagon, one mark joining a pentagon end to a square:} direct the marked band, when active, permanently away from the mark, so the mark never collides. If the mark is S, this override adds at most one collision to at most one. If it is D, the path starting at the mark contains at most one other risk. If that risk is on the same path, a direction initially pointing to the mark has no head at the other risk, so the override creates at most one collision, and the opposite direction needs no override. If it is on a different path, we pair the direction in which it collides with the orientation that is not overridden. So there is at most one collision besides the mark.
\end{itemize}
In all cases at most two D corners are forbidden.

\emph{Repairs.} Let $Y$ be one of the two spanning trees of the rest of $W$, chosen by a fair coin. If a D corner in $Y$ has a missed end vertex, double the end edge there. At a collision double exactly one of the two missed end edges, chosen by a fair coin. At a doubled mark with a missed end vertex, double the end edge there exactly when the label of the mark equals $B$, where $B$ is an independent fair bit. All other missed end edges stay unused. So, averaged over the tree bit, the tie bits and the independent label bit, each omitted end edge is used with conditional mean at most $1$.

\emph{Connectivity and deletion.} The links in \cref{tab:pent} make the swaps of $\Phi$ join circuits in pairs, as for bands. The tree corners join the resulting circuits, whose nodes are those of $W$. Every other D corner has at least one attached end: it is not a collision, or it was repaired there. If a doubled mark has label $B$, both its ends are attached without it, and it is not in $Y$, so deleting it is harmless.

\emph{Prices.} Corners, triangles and squares are as before; the marked band has a fixed tail end, also when the mark is single, so its side means are still $\frac13+q_s$. At a pentagon the expected price given $P$ and the orientation is at most the last column of \cref{tab:pent}. By~\eqref{eq:pentrot} the bounds for the left and the right arm are at most $R+b+z$ and $L+b+y$. Together with $L+R+y+z$ they add up to twice the price of the pentagon, and the three cases have probability $\frac13$ each.
\end{proof}

\section{Polygon routes and module tables}\label{app:modules}
The labels, colors and row indices refer to the local order at each polygon in \cref{sec:poly}.
\begin{table}[!ht]
\centering\small
\caption{Routes in a pentagon. The case of the right arm is the mirror image ($L\leftrightarrow R$, $y\leftrightarrow z$).}\label{tab:pent}
\begin{tabular}{@{}l l p{5.3cm} l@{}}
\toprule
Edge of $P$ & Edges used once & End edge at an active end & Price bound\\
\midrule
center corner & $y,z$ & once if the D corner is at $1$ or $4$, otherwise omitted & $L+R+y+z$\\
left arm, not in $\Phi$ & $L,y$ & $R$ once if the D corner is at $4$ & $R+(L+y)$\\
left arm, in $\Phi$ & $b,z$ & $R$ once if the D corner is at $3$ & $R+(b+z)$\\
\bottomrule
\end{tabular}
\end{table}
\begin{table}[!ht]
\centering\small
\caption{Boundary multiplicities for a consecutive polygon in \cref{sec:rings}.}\label{tab:boundary}
\begin{tabular}{@{}lccc@{}}
\toprule
Boundary choice & Row 0 & Row 1 & Row 2\\\midrule
normal $01$ & $1,0$ & $0,1$ & $1,1$\\
normal $10$ & $0,1$ & $1,0$ & $1,1$\\
gap & $1,0$ & $1,0$ & $0,0$\\
\bottomrule
\end{tabular}
\end{table}
\begin{table}[!ht]
\centering\small
\caption{Hexagon rows for \cref{thm:class1-c4c6}. Simultaneously rotate the bits, the rows and the port pairs to recover all eight cases.}\label{tab:seams}
\begin{tabular}{@{}ccccc@{}}
\toprule
$(b_0,b_1,b_2)$ & Row $0$ ($01\dots50$) & Row $1$ & Row $2$ & Row $0$ components\\\midrule
$(1,1,1)$ & $(0,1,1,0,1,1)$ & $(1,1,0,1,1,0)$ & $(1,0,1,1,0,1)$ & $\{1,2,3\},\{4,5,0\}$\\
$(0,1,1)$ & $(2,1,1,0,1,1)$ & $(0,1,0,1,1,0)$ & $(0,0,1,1,0,1)$ & $\{0,1,2,3,4,5\}$\\
$(1,0,0)$ & $(0,1,0,0,0,1)$ & $(1,1,2,1,0,0)$ & $(1,0,0,1,2,1)$ & $\{1,2\},\{0,5\},\{3\},\{4\}$\\
$(0,0,0)$ & $(2,1,0,0,0,1)$ & $(0,1,2,1,0,0)$ & $(0,0,0,1,2,1)$ & $\{0,1,2,5\},\{3\},\{4\}$\\
\bottomrule
\end{tabular}
\end{table}
\begin{table}[!ht]
\centering\small
\caption{Four-terminal fillings in \cref{fl:modules,thm:hex-modules}. A triple gives all three rows for a fixed terminal coloring and designation.}\label{tab:modules}
\begin{tabular}{@{}lrr@{}}
\toprule
Module & Configurations & Triples\\\midrule
Equal polygons & 249 & 2,408\\
Opposite chord in a hexagon & 1 & 8\\
Square and hexagon, terminals $0\mid4,6,8$ & 6 & 72\\
Square and hexagon, terminals $0\mid4,5,7$ & 6 & 48\\
Two terminals on each, cross colors & 44 & 352\\
\quad Additional same-polygon colors & 12 of 44 & 48\\\bottomrule
\end{tabular}
\end{table}
\par In the mixed modules the square ports are $0,\ldots,3$ and the hexagon ports $4,\ldots,9$. For two terminals on each, normalize their sets to $\{0,i\}$ and $\{4,j\}$ with $i=1,2$ and $j=5,6,7$. The exact list of chords and bijections is in \src{hex\_4term\_modules\_cert.json}. For the $1+3$ case with adjacent ports, group $4,5$ together and $0,7$ together. The adjacent pair precludes a bridge. With alternating ports all three color pairings are available.

}
\begingroup\footnotesize
\bibliographystyle{monograph}
\bibliography{references}
\endgroup
\end{document}